\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{785fd2402137cf77e69a31384bd3001df83bef430f2bf25cf268b10fc7552f7e}
\newcommand{\revB}{c053ef5a82eabc4f25d37416011621cae937b25cbd806b23e9aaf2d30682ecf6}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\RR}{\mathbb R}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\idx}[2]{[#1:#2]}
\newcommand{\cg}[2]{#1[\![#2]\!]}
\newcommand{\Lam}[1]{\Lambda_{#1}}
\newcommand{\Ser}[2]{#1\langle\!\langle #2\rangle\!\rangle}
\newcommand{\Mat}[3]{M_{#2,#3}(#1)}
\newcommand{\cst}[1]{\mathrm C_{#1}}
\newcommand{\cf}[2]{[#1]#2}
\newcommand{\Dx}[1]{D_{#1}}
\newcommand{\Net}{\mathsf N}
\newcommand{\Chn}{\mathsf C}
\newcommand{\Bnd}{\mathsf B}
\newcommand{\Hyp}{\mathsf H}
\newcommand{\Lim}{\mathsf L}
\newcommand{\Rpk}{\mathcal R}
\newcommand{\Ext}{\mathcal E}
\newcommand{\Vir}{\mathcal V}
\newcommand{\Fam}{\mathcal F}
\newcommand{\Famc}{\mathcal F^{\mathrm c}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\expC}[2]{C_{#1}(#2)}
\newcommand{\expT}[2]{T_{#1}(#2)}
\newcommand{\expL}[2]{L_{#1}(#2)}
\newcommand{\mult}[2]{#1(#2)}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\irk}{rk}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\lub}{lub}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Cos}{C}
\DeclareMathOperator{\blk}{blk}
\DeclareMathOperator{\toNat}{toNat}

\title{Rank approximation and limiting elementary divisors for free-by-$\Zp$ pro-$p$ groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rank approximation and limiting elementary divisors}

\hypersetup{
  pdftitle={Rank approximation and limiting elementary divisors for free-by-Z\_p pro-p groups},
  pdfauthor={Yifeng Li},
  pdfsubject={Sylvester matrix ranks, inner rank and limiting elementary divisors over completed group algebras of compact Hausdorff groups with an open free or free-by-Z\_p pro-p subgroup},
  pdfkeywords={completed group algebras, pro-p groups, free-by-Z\_p groups, Sylvester matrix rank functions, inner rank, Sylvester domains, elementary divisors, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We prove rank approximation for completed group algebras of compact Hausdorff groups $G$ with an open pro-$p$
subgroup $H$ that is free, free-by-$\Zp$ with a countable free basis of the kernel, or topologically
finitely generated and torsion-free with an open subgroup of the second kind. For a commutative
Noetherian domain $R$ in which $p$ is not a unit, and for every domain $R$ of characteristic $p$, the
normalized regular ranks of matrices over $\Frac R\otimes_R\cg RG$ converge along the net of open
normal subgroups to a Sylvester matrix rank with values in $\idx GH^{-1}\N$. For Noetherian $R$ this
gives parts (1) and (2) of Jaikin-Zapirain's approximation conjecture for these groups, including free
pro-$p$ groups in characteristic zero. Over a field $k$ of characteristic $p$, $\cg kG$ is a Sylvester
domain and the limit is the inner rank, invariant under field extension, when $G$ is pro-$p$ and
free-by-$\Zp$ with a free kernel of arbitrary rank, or of the third kind above. Over a discrete
valuation ring of residue characteristic $p$, with a countable basis in the free case, the counting
measures of the valuations of the nonzero Smith entries of the regular matrices, divided by the order
of the quotient, converge in total variation to a finite measure with integral multiplicities divided
by $\idx GH$, and the congruence ranks and image lengths at every fixed precision converge. The results
are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $p$ be a prime, $G$ a compact group and $R$ a commutative domain with field of fractions $K$. Every
open normal subgroup $U$ of $G$ gives the regular matrix over $K$ of the image of a matrix $A$ over the
scalar localization $\Lam R=K\otimes_R\cg RG$ in $K[G/U]$, and its rank divided by $\idx GU$ is the
normalized rank $\rho_U(A)$; the same regular matrices give the normalized homology $\beta_U(A,B)$ of
matrices with $AB=0$ (\cref{def:completed,def:regular}). Jaikin-Zapirain
\cite[\S11, pp.~41--43]{JZ2019} takes $R$ complete local with finite residue field of characteristic
$p$ and $G$ countably based and virtually pro-$p$, and states as Conjecture~11.1 that along every
chain of open normal subgroups with trivial intersection these ranks converge in the space of Sylvester
matrix rank functions on $\Lam R$, that the limit does not depend on the chain, and that its values lie
in $l^{-1}\Z$ when the orders of the finite subgroups of $G$ have a finite least common multiple $l$.
Proposition~11.2 states the first two parts when $K$ has characteristic $p$, Corollary~11.6 the third
over such $K$ for inverse limits of torsion-free $p$-adic analytic pro-$p$ groups; the survey asks for
the third part over fields of characteristic $p$ for virtually free and free-by-cyclic pro-$p$ groups
and notes that for free pro-$p$ groups and coefficients of characteristic zero none of the three parts
was known \cite[p.~43]{JZ2019}.

The classes $\Fam$ and $\Famc$ of pro-$p$ groups (free on a convergent basis, free-by-$\Zp$ with a countable
convergent free basis of the kernel, or topologically finitely generated, torsion-free and with an open
subgroup of the second kind) and the predicates $\Ext$ and $\Vir$ are defined in
\cref{def:groups}.

\begin{theorem}\label{thm:A}
Let $p$ be a prime and $R$ a domain that is Noetherian or of characteristic $p$, in which $p1_R$ is not a
unit, and let $G$ be a compact Hausdorff group.
\begin{enumerate}[label=(\arabic*)]
\item If $G$ is pro-$p$ and $\Fam(G)$ holds, put $H=G$ and $q=1$.
\item If $H$ is a compact open subgroup of $G$ that is pro-$p$ and satisfies $\Fam(H)$, put
$q=\idx GH$.
\end{enumerate}
In each of the cases \textup{(1)} and \textup{(2)} there is a Sylvester matrix rank $\sigma$ on $\Lam R$
with the following properties. For all $a,c$ and every $A\in\Mat{\Lam R}ac$, $\sigma(A)\in q^{-1}\N$,
$\rho_U(A)\to\sigma(A)$ along the net, $\rho_U(A)\le\sigma(A)$ for every $U\subseteq H$,
$\sigma(A)\le\irk_{\Lam R}A$, and $\sigma(A)\ge1/q$ if $A\ne0$. For all $a,b,c$, $A\in\Mat{\Lam R}ab$ and
$B\in\Mat{\Lam R}bc$ with $AB=0$, $\beta_U(A,B)\to b-\sigma(A)-\sigma(B)$ along the net, and this limit
lies in $q^{-1}\N$. For every ring $T$ in the fourth universe, every $d>0$, every homomorphism
$\phi\colon T\to\Mat{\Lam R}dd$, all $a,b$ and every $P\in\Mat Tab$ there is $j\in\N$ with
$\rho_U(\blk_\phi P)/d\to j/(dq)$ along the net. If $q=1$, then $\Lam R$ has no zero divisors and
$\sigma(A)=\irk_{\Lam R}A$ for every matrix $A$ over $\Lam R$ with $\irk_{\Lam R}A\le1$.
\begin{enumerate}[label=(\arabic*),start=3]
\item If $R$ has characteristic $p$ and $G$ is pro-$p$, then for all $a,b,c$, $A\in\Mat{\Lam R}ab$ and
$B\in\Mat{\Lam R}bc$ with $AB=0$ one has $\beta_U(A,B)\le\beta_V(A,B)$ whenever $U\subseteq V$, and
$\beta_U(A,B)\to b-\sup_U\rho_U(A)-\sup_U\rho_U(B)$ along the net.
\end{enumerate}
\end{theorem}

In case (1) the limit $\sigma$ is integer valued, and a limit along the net is also the limit along
every separating chain (\cref{sec:finite}). When $R$ is Noetherian and $G$ has an open pro-$p$
subgroup $H$ with $\Fam(H)$, this answers parts (1) and (2) of Conjecture~11.1 in both
characteristics, including the characteristic-zero free case singled out on \cite[p.~43]{JZ2019},
where \cref{thm:E} identifies the limit. For part (3) we obtain the denominator $\idx GH$. The order
of every finite subgroup of $G$ divides $\idx GH$ and every common denominator of the limits
(\cref{cor:denominators} in \cref{sec:rank}).

The direct predecessors in characteristic $p$ are the following. Over $\Fp$ and for pro-$p$ $G$,
Jaikin-Zapirain proves the monotonicity of the normalized ranks under refinement
\cite[Lemma~2.1]{JZ2017}; for matrices over $\Fp[[G]]$ the normalized kernel dimensions converge along
every chain of open normal subgroups with trivial intersection, with a limit independent of the chain
\cite[Corollary~2.2]{JZ2017}, and the limit is an integer when $G$ is free pro-$p$ and finitely
generated \cite[Theorem~2.3]{JZ2017}. Souza \cite[Example~3.1.7, p.~96]{Souza2026} proves the
monotonicity over finite fields for countably based $G$. Bergeron, Linnell, L\"uck and Sauer prove the
coinvariant inequality \cite[Lemma~4.1, pp.~9--10]{BLLS2014} and, for a compact connected CW-complex and
a residual $p$-chain of its fundamental group, the monotone convergence of the normalized Betti numbers
in characteristic $p$ \cite[Theorem~1.6, p.~3]{BLLS2014}. Yin \cite[Statement~(1) at $z=1$,
lines~27--39 and 153--157]{YinA0660} states that for pro-$p$ groups over fields of characteristic $p$
the supremum of the normalized ranks is a limit along the directed set of finite quotients and a
Sylvester rank, positive on nonzero matrices.

In mixed characteristic, Farkas and Linnell \cite[Corollary~6.5 and Lemma~7.1, p.~11]{FL2006} take a
complete discrete valuation ring with finite residue field of characteristic $p$ and a torsion-free
profinite group with a normal subgroup of finite index isomorphic to the congruence subgroup
$\{A\in M_d(\Zp):A\equiv I_d\bmod p^i\}$, with $i\ge2$ if $p=2$, and prove that the normalized kernel dimension of a nonzero
element tends to $0$ and that the normalized kernel dimensions of a square matrix have an integer limit
along the congruence filtration. Along the towers $G_i=\ker(G\to\mathrm{GL}_n(\Z/p^i\Z))$ of a
$p$-adic analytic group $G$ of dimension $d$, Bergeron, Linnell, L\"uck and Sauer state
$\dim_R(R\otimes_{\cg R{G_i}}M)=\rank_{\cg RG}(M)\idx G{G_i}+O(\idx G{G_i}^{1-1/d})$ for $R=\Zp,\Fp$
and finitely generated $M$ \cite[Theorem~2.1, p.~4]{BLLS2014}, attributing it to Harris, and the same
form for the Betti numbers of the corresponding covers \cite[(2.10), p.~7]{BLLS2014}. The corrected
statement of Harris \cite[Theorem~1.10, p.~106]{Harris2000} gives $d_i=r\idx H{H_i}+O(p^{(n-1)i})$ for
the $\Zp$-ranks $d_i$ of the free parts of the coinvariants $M/I_{H_i}M$ along the filtration $(H_i)$ of $H$ used there, of a finitely generated module
$M$ of rank $r$ over the Iwasawa algebra of a compact $p$-adic Lie group $H$ of dimension $n$.

For the pro-$p$ groups in the next theorem we identify the limiting rank over a field $k$ of
characteristic $p$ with inner rank; here $\rho_U(iM)$ is the integral rank of a matrix $M$ over
$\cg kG$ (\cref{def:regular}).

\begin{theorem}\label{thm:B}
Let $p$ be a prime and $G$ a pro-$p$ group. Assume that there is a continuous surjective homomorphism
$f\colon G\to\Zp$ whose kernel has a convergent free basis indexed by some set in the third universe,
or that $\Vir(G)$ holds. Let $k$ be a field of characteristic $p$. Then $\cg kG$ is a Sylvester domain;
for all $a,c$ and every $M\in\Mat{\cg kG}ac$ one has $\rho_U(iM)\to\irk_{\cg kG}M$ along the net and
$\rho_U(iM)\le\irk_{\cg kG}M$ for every $U$; and for every field $L$ of characteristic $p$ in the fourth
universe, every homomorphism $\phi\colon k\to L$ and every such $M$,
$\irk_{\cg LG}\phi_*M=\irk_{\cg kG}M$.
\end{theorem}

Jaikin-Zapirain and Souza \cite[Theorem~1.1 and Corollary~1.2, p.~454]{JZS2026} prove that $\Fp[[G]]$
is a Sylvester domain whose inner rank is the limit rank, which takes integer values, for finitely
generated torsion-free pro-$p$ groups with an open free-by-$\Zp$ subgroup, and Souza
\cite[Theorem~4.6.6, p.~162]{Souza2026} proves the Sylvester property and the rank identity over
finite fields of characteristic $p$. \Cref{thm:B} concerns every field of characteristic $p$, and its
first alternative assumes no finite generation and allows a kernel basis of any cardinality. For
$k=\Fp$ and the groups of \cref{thm:B}, \cref{thm:B} gives the equality of the limit rank and the inner rank asked in
\cite[Question~1, p.~454]{JZS2026}. For a closed subgroup $H$ of a countably based pro-$p$ group $G$
and a finite extension $\mathbb F'$ of a finite field $\mathbb F$, Souza notes that the normalized dimension of
$\mathbb F'[[G]]$ pulls back along $\mathbb F[[H]]\to\mathbb F'[[G]]$ to that of
$\mathbb F[[H]]$ \cite[end of Example~3.1.7, p.~96]{Souza2026}. For free-by-$\Zp$ groups with a
countable kernel basis, \cref{thm:A}\textup{(1)} gives integer values over every admissible $R$, in
particular over fields of characteristic $p$, which answers part (3) for these groups, a case
Jaikin-Zapirain asks for \cite[p.~43]{JZ2019}, and \cref{thm:B} identifies the value over fields. The
comparison of an open subgroup with the whole group, which in \cref{thm:A}\textup{(2)} and in the
descent of \cref{sec:tensor,sec:split} restricts a matrix along the cosets, is that of the proof of
Corollary~3.6 of \cite[p.~468]{JZS2026} over $\Fp$ for finitely generated torsion-free groups; for
such groups Souza shows that the equality of limit rank and inner rank over $\Fp$ for $G$ is equivalent
to the same equality over some finite field of characteristic $p$ for some open subgroup
\cite[Corollary~4.3.8, pp.~136--137]{Souza2026}.

Over a discrete valuation ring $R$ with uniformizer $\pi$ the integral regular matrices carry finer
data. For a matrix $M$ over $\cg RG$, let $c_h(M,U)$ be its congruence rank and $\ell_h(M,U)$ the length
of the image of $\reg(M_U)$ modulo $\pi^h$, and call a finite multiset of natural numbers an elementary
exponent multiset of $\reg(M_U)$ if it lists, with multiplicity, the valuations of the nonzero entries
of a Smith form of $\reg(M_U)$ (\cref{def:congruence} in \cref{sec:smith}). Its counting measure,
divided by $q_U=\idx GU$, is the distribution of the Smith exponents at $U$. For a finite multiset $e$ of
natural numbers and $h\in\N$ let $\mult eh$ be the multiplicity of $h$ in $e$, $\expC eh=\#\{i\in e:i<h\}$,
$\expT eh=\#\{i\in e:i\ge h\}$ and $\expL eh=\sum_{i\in e}(h-i)$, with truncated subtraction.

\begin{theorem}\label{thm:C}
Let $p$ be a prime, $R$ a discrete valuation ring whose residue field $\kappa$ has characteristic $p$,
$\pi\in R$ irreducible, and $G$ a compact Hausdorff group. For a matrix $M$ over $\cg RG$ let $\bar M$
be its image under the residue map $R\to\kappa$.
\begin{enumerate}[label=(\arabic*)]
\item Let $G$ be pro-$p$ with $\Famc(G)$, and put $q=1$. For all $a,c$ and every
$M\in\Mat{\cg RG}ac$ there is exactly one finite multiset $e$ of natural numbers such that, along the
net, $\rho_U(iM)\to\card e/q$ and $c_h(M,U)\to\expC eh/q$ for every $h\in\N$, and such that there is a
family $(E_U)_U$ of elementary exponent multisets $E_U$ of $\reg(M_U)$ with
\[
\frac{\toNat\ell_h(M,U)}{q_U}\to\frac{\expL eh}q,\qquad
\frac{\mult{E_U}h}{q_U}\to\frac{\mult eh}q,\qquad
\frac{\expT{E_U}h}{q_U}\to\frac{\expT eh}q
\]
along the net for every $h\in\N$. Every such family satisfies, along the net,
\[
\sum_{i\in\N}\Bigl\lvert\frac{\mult{E_U}i}{q_U}-\frac{\mult ei}q\Bigr\rvert\to0
\qquad\text{and}\qquad
\frac1{q_U}\sum_{i\in E_U}f(i)\to\frac1q\sum_{i\in e}f(i)
\]
for every bounded $f\colon\N\to\RR$, the sums over $E_U$ and $e$ taken with multiplicity. Moreover
$c_1(M,U)\to\irk_{\cg\kappa G}\bar M$ along the net, and $\mult e0=\irk_{\cg\kappa G}\bar M$.
\item If $G$ is pro-$p$ with a convergent free basis indexed by a countable set in the third universe,
and $R$ is complete and separated for its maximal ideal, then $\rho_U(iM)\to\irk_{\cg RG}M$ along the
net for all $a,c$ and every $M\in\Mat{\cg RG}ac$, and the multiset $e$ of \textup{(1)} for $M$ has
$\card e=\irk_{\cg RG}M$.
\item If $H$ is a compact open subgroup of $G$ that is pro-$p$ and satisfies $\Famc(H)$, then the
assertions of \textup{(1)} before the word ``Moreover'' hold with $q=\idx GH$.
\end{enumerate}
\end{theorem}

For $h=0$ the convergence of $c_h(M,U)$ in \cref{thm:C} is the assertion $c_0(M,U)\to0$, since
$\expC e0=0$.

For torsion-free pro-$p$ $p$-adic Lie groups $G$ and the integers $\mathcal O$ of a finite extension of
$\Qp$ with uniformizer $\pi$, Lim \cite[Lemma~2.4.1, p.~9]{Lim2017} expresses $\mu(M/\pi^hM)$ by the rank
and the exponents $\min(h,\alpha_i)$ when the $\pi$-primary submodule of $M$ is pseudo-isomorphic to a
sum of cyclic modules $\mathcal O[[G]]/\pi^{\alpha_i}$, and \cite[Theorem~2.5.1, p.~15]{Lim2017} gives
the growth $p^{rm}$, $r=\dim G$, of the coinvariants of a $\pi$-primary module, with error
$O(p^{(r-1)m})$. For $\Zp[[\Zp]]$, Souza proves that the fixed-precision length ranks converge, for
fixed $h$, to the rank at the prime $(p)$ modulo $p^h$ \cite[Lemma~3.1, p.~10]{SouzaExtensions}, and
that the length rank at level $n$ modulo $p^h$ is at most the rank at $(p)$ modulo $p^h$, which is at
most the rank over $\Zp[[\Zp]]$, stated as an equality of distances in a triangle of rank functions \cite[Theorem~3.2, p.~12]{SouzaExtensions}.

Kleine and M\"uller consider a uniform $p$-adic Lie group $G$ of dimension $d$, $G_n=G^{p^n}$, and a
finitely generated $\mathcal O[[G]]$-module $M$ of rank $r$ with primary exponents $e_i$, where
$\mathcal O$ has residue degree $f$; for $\mathcal O=\Zp$ and $G$ the Galois group of a $p$-adic Lie
extension \cite[Theorem~5.5, p.~13]{KM2023} and in general \cite[Theorem~3.1, pp.~14--15]{KM2025}, they
show that the $p$-adic valuation of the cardinality of $M_{G_n}/\pi^hM_{G_n}$, which is $f$ times its
$\mathcal O$-length, is $f(rh+\sum_i\min(h,e_i))p^{nd}+O(hp^{n(d-1)})$ with a constant independent of
$h$. \Cref{thm:C} applies to every discrete valuation ring of residue characteristic $p$, including
incomplete ones, for the groups in its hypotheses; it requires no analytic structure and gives convergence over
the full net. The analytic results cited above give quantitative estimates along their towers.

\Cref{thm:D} in \cref{sec:defs} transfers the convergence of normalized ranks to inner ranks over a
field along separating chains to the conclusions stated in \cref{thm:A} for its cases \textup{(1)} and
\textup{(2)}, with $H=G$ and $q=1$, and, over a discrete valuation ring, to those of
\cref{thm:C}\textup{(1)}. \Cref{thm:E} gives the Magnus isomorphism for every convergent basis and
coefficients complete and separated for an ideal containing $p1_R$, which Lazard
\cite[Chapter~II, Proposition~3.1.4, p.~63]{Lazard1965} proves in finite rank over $\Zp$ and Souza
\cite[Theorem~4.1.7, p.~118]{Souza2026} over finite fields; Souza records that for finitely generated
free $G$ and the integers $\mathcal O_K$ of a finite extension $K$ of $\Qp$ the isomorphism extends to
$\cg{\mathcal O_K}G\cong\Ser{\mathcal O_K}X$ \cite[pp.~83--84]{Souza2026}. For a complete Noetherian
local domain $R$ of residue characteristic $p$, \cref{thm:E} identifies the limit with the inner rank
of the expanded clearing over $\Ser{\Frac R}X$; if $R$ is principal, the limit is also the inner rank
over $\cg RG$ for integral matrices and over $\Lam R$ for localized matrices, and $\cg RG$ is a
Sylvester domain. For a field $k$ and $R=k[[x,y,z]]$, the matrix
$\left(\begin{smallmatrix}0&-z&y\\z&0&-x\\-y&x&0\end{smallmatrix}\right)$ has rank $2$ over every field
of fractions of $R$ and inner rank $3$ over $R$.
Clause (5) of \cref{thm:E} identifies the limit over every Noetherian domain $R$ in which $p$ is
not a unit with the inner rank of a clearing over $\cg OG$, for every principal ideal domain $O$ that is
local, complete and separated for its maximal ideal, with residue field of characteristic $p$, and contains $R$.

Whether a free power series algebra over a principal ideal domain is a Sylvester domain is part of
Problem~3 of Dicks and Sontag \cite[\S7, p.~268]{DS1978}, and Souza records as open whether
$\Ser{\mathcal O_K}X$ is a Sylvester domain \cite[pp.~83--84 and 122]{Souza2026}, referring to Ara and
Dicks \cite[\S3.9]{AD2007}. The result \texttt{R0450} of batch \texttt{B0176} \cite{B0176}, which the
proofs here use, states that $\Ser BX$ is a Sylvester domain for every principal ideal domain $B$ and
every set $X$, and \cref{cor:coefficients} states that $\cg{\mathcal O_K}G$ is a Sylvester domain for
the valuation ring $\mathcal O_K$ of a nonarchimedean local field with residue field of
characteristic $p$ and every pro-$p$ group $G$ with a convergent free basis.

\Cref{thm:F} in \cref{sec:tests} approximates inner rank over $\Ser kX$ by truncated
finite-dimensional tests over $k$.

\paragraph{Outline.} \Cref{sec:defs} fixes the conventions and states \cref{thm:D,thm:E},
\cref{sec:finite} compares finite quotients and \cref{sec:tests} proves \cref{thm:F}.
\Cref{sec:magnus} proves \cref{thm:E}(1). \Cref{sec:direct} proves the direct alternative of
\cref{thm:B} and \cref{sec:tensor,sec:split} the virtual one. \Cref{sec:lift} proves the rank clauses of
\cref{thm:D}, \cref{sec:models} completes the proof of \cref{thm:E}, including clause (5),
\cref{sec:smith} proves \cref{thm:C} and the remaining clause of \cref{thm:D}, and \cref{sec:rank}
proves \cref{thm:A} and its consequences for restriction and denominators.

\paragraph{Formal verification.} Every numbered statement is proved in Lean~4 with Mathlib, in batches
\texttt{B0183} and \texttt{B0188} of the repository \cite{clarelab2026math}, published by the author,
and in the Lake projects \texttt{papers/P0065/lean} (library \texttt{P0065}, on batch \texttt{B0183})
and \texttt{papers/P0065/lean-elementary} (library \texttt{P0065Elementary}, on batch \texttt{B0188}) of
\cite{li2026math}. \Cref{thm:A,thm:B,thm:C}, clauses (1) to (3) of \cref{thm:D} and every other
statement whose proof uses batch \texttt{B0188} or the second project but not the first rest on the
second project, clause (4) of \cref{thm:D}, \cref{prop:monotone} and \cref{cor:denominators} rest on
both, and the remaining statements on the first. \Cref{thm:A,thm:B,thm:C} and clauses (1) to (3) of \cref{thm:D} contain the results
\texttt{R0496} to \texttt{R0499}, clause (4) of \cref{thm:D} contains \texttt{R0475}, \cref{thm:E}
contains \texttt{R0472} and, in clause (5), \texttt{R0471}, and \cref{thm:F} contains \texttt{R0474};
\cref{app:lean} gives the commits and the declarations of every numbered statement.

\section{Coefficients, ranks and transfer}\label{sec:defs}


\subsection{Conventions}

Rings are associative with identity, homomorphisms preserve the identity, coefficient rings are
commutative, and a domain is a nonzero commutative ring without zero divisors. For a ring $S$, $\Mat Sac$
is the set of $a\times c$ matrices over $S$, rows and columns numbered from $0$; sizes $0$ are allowed,
and maps act on matrices entrywise. Write $\nset n=\{i\in\N:i<n\}$, including $\nset0=\varnothing$.
Subtraction of natural numbers is truncated at zero. All normalized ranks and their limits are real,
and in the definitions involving an arbitrary natural denominator we put $x/0=0$. A discrete
valuation ring is required to have nonzero maximal ideal. Statements quantify over four universes,
listed in \cref{app:lean}.

A compact group is a topological group with compact space; Hausdorffness is assumed where stated. For
such $G$, the letters $U,V,W$ denote open normal subgroups, $Q_U=G/U$ and $q_U=\idx GU<\infty$. Open
normal subgroups are ordered by inclusion; a property holds \emph{eventually} if it holds for all $U$
inside some fixed $U_0$, and convergence \emph{along the net} is convergence along this directed family.

\begin{definition}\label{def:prop}
Let $p\in\N$ and let $G$ be a topological group. If $G$ is compact and Hausdorff, it is a
\emph{pro-$p$ group} if every neighbourhood of $1$ contains an open normal subgroup and every open
normal subgroup has index $p^j$ for some $j\in\N$. A \emph{convergent free basis} of $G$ indexed by a
set $X$ is a map $g\colon X\to G$, $x\mapsto g_x$, such that $\{x:g_x\notin U\}$ is finite for every $U$,
and such that for every $n=p^j$ with $j\in\N$, every group structure on $\nset n$ and every map
$f$ from $X$ to this group with $f(x)=1$ for all but finitely many $x$, there is exactly one
homomorphism $h$ from $G$ to this group with open kernel and $h(g_x)=f(x)$ for all $x$. A
\emph{separating chain} of $G$ is a sequence $(U_n)_{n\in\N}$ of open normal subgroups with
$U_{n+1}\subseteq U_n$ and $\bigcap_nU_n=\{1\}$, and $G$ is \emph{countably based} if there are open
normal subgroups $N_0,N_1,\dots$ such that every open normal subgroup contains some $N_n$.
\end{definition}

\begin{definition}\label{def:groups}
Let $p$ be a prime and $G$ a topological group, and write $\Zp$ for the additive group of $p$-adic
integers. The group $G$ is \emph{topologically finitely generated} if a finite subset generates a dense
subgroup, and \emph{torsion-free} if $g^n=1$ with $n>0$ implies $g=1$. Let $\Ext(G)$ be the assertion
that there is a continuous surjective homomorphism $f\colon G\to\Zp$ whose kernel, with the subspace
topology, has a convergent free basis indexed by a countable set. Let $\Vir(G)$ be the assertion that
$G$ is topologically finitely generated and torsion-free and has an open subgroup $L$ with $\Ext(L)$.
Let $\Fam(G)$ be the disjunction of three assertions: $G$ has a convergent free basis indexed by some
set, $\Ext(G)$, and $\Vir(G)$; and let $\Famc(G)$ be the same disjunction with the index set of the
first alternative required to be countable.
\end{definition}

\begin{definition}\label{def:completed}
Let $R$ be a commutative ring and $G$ a compact group. For $U\subseteq V$ let
$R[Q_U]\to R[Q_V]$ be the homomorphism of group algebras induced by $Q_U\to Q_V$. The
\emph{completed group algebra} $\cg RG$ is the subring of $\prod_UR[Q_U]$ of the families $x=(x_U)$
with $x_U\mapsto x_V$ for all $U\subseteq V$; $x_U$ is the \emph{evaluation} of $x$ at $U$, and an
element $g\in G$ gives $[g]=([gU])_U$. For a homomorphism $f\colon R\to O$, $f_*\colon\cg RG\to\cg OG$
applies $f$ to every coefficient of every coordinate. If $R$ is a domain with field of fractions
$K=\Frac R$, then $\Lam R=K\otimes_R\cg RG$ is the \emph{scalar localization}, $i\colon\cg RG\to\Lam R$
is $x\mapsto1\otimes x$, and the \emph{fraction evaluation} at $U$ is the $K$-algebra homomorphism
$\Lam R\to K[Q_U]$ with $c\otimes x\mapsto c\,x_U$, the coefficients of $x_U$ taken in $K$. For a matrix
$D$ over $\cg RG$, $D_U$ is its entrywise evaluation, and for $A$ over $\Lam R$, $A_U$ is its entrywise
fraction evaluation. For a finite group $F$ and a homomorphism
$f\colon F\to G$, the \emph{subgroup sum} $Z_f\in\Mat{\Lam R}11$ has the entry
$\sum_{x\in F}i[f(x)]$.
\end{definition}

\begin{definition}\label{def:regular}
For a commutative ring $K$, a finite group $C$ and $Y\in\Mat{K[C]}ab$, the \emph{regular matrix}
$\reg Y$ has rows indexed by the pairs $(i,x)$ with $i<a$, $x\in C$, columns by the pairs $(j,y)$ with
$j<b$, $y\in C$, and the entry $\cf{xy^{-1}}{Y_{ij}}$, the coefficient of $xy^{-1}$ in $Y_{ij}$. Let $R$
be a domain, $K=\Frac R$, $G$ a compact group and $A\in\Mat{\Lam R}ab$. The \emph{normalized rank} of $A$
at $U$ is $\rho_U(A)=\rank_K\reg(A_U)/q_U$; for $D$ over $\cg RG$ the number $\rho_U(iD)$ is its
\emph{integral rank}. For $A\in\Mat{\Lam R}ab$ and $B\in\Mat{\Lam R}bc$, let
$Z=\ker\reg(A_U)\subseteq K^{bq_U}$ and
\[
\beta_U(A,B)=q_U^{-1}\dim_K\bigl(Z/(Z\cap\im\reg(B_U))\bigr).
\]
For rings $T,S$, $d\in\N$, a homomorphism $\phi\colon T\to\Mat Sdd$ and $P\in\Mat Tab$, the \emph{block
matrix} $\blk_\phi P\in\Mat S{ad}{bd}$ has the entry $\phi(P_{ij})_{st}$ at row $di+s$ and column
$dj+t$, for $s,t<d$.
\end{definition}

\begin{definition}\label{def:limits}
Let $R$ be a domain, $G$ a compact group, $A$ a matrix over $\Lam R$ and $t\in\RR$. Then $\Net(A,t)$
means that $\rho_U(A)\to t$ along the net, $\Chn(A,t)$ that $\rho_{U_n}(A)\to t$ as $n\to\infty$ for
every separating chain $(U_n)$ of $G$, and $\Bnd(A,t)$ that $\rho_U(A)\le t$ for every $U$. Further,
$\Hyp(G,R)$ means that $\Chn(iD,\irk_{\cg RG}D)$ holds for all $m,n\in\N$ and every
$D\in\Mat{\cg RG}mn$, and $\Lim(G,R)$ that for all $a,c$ and every $A\in\Mat{\Lam R}ac$ there is
$d\in\N$ with $\Chn(A,d)$ and $\Bnd(A,d)$.
\end{definition}

\begin{definition}\label{def:inner}
Let $S$ be a ring. The \emph{inner rank} $\irk_SA$ of $A\in\Mat Sac$ is the least $r\in\N$ with
$A=PQ$ for some $P\in\Mat Sar$ and $Q\in\Mat Src$. The ring $S$ is a \emph{Sylvester domain} if it is
nonzero and $\irk_SP+\irk_SQ\le b$ whenever $P\in\Mat Sab$, $Q\in\Mat Sbc$ and $PQ=0$. For a ring $B$
and a set $X$, $\Ser BX$ is the ring of all functions $f\colon w\mapsto\cf wf$ from the finite words on
$X$ to $B$, with coefficientwise addition and the product
$\cf w{(fg)}=\sum_{w=uv}\cf uf\,\cf vg$ over the $\card w+1$ factorizations of $w$; $\cst b$ is the
series with $\cf\varnothing{\cst b}=b$ and all other coefficients $0$. A map $\phi\colon B\to B'$ acts
on series coefficientwise, and for a finite $J\subseteq X$ the restriction $f|_J\in\Ser BJ$ has
$\cf w{(f|_J)}=\cf wf$ for the words $w$ on $J$. For a field $K$ and $P\in\Mat{\Ser KX}ab$, the inner
rank of $P$ is \emph{attained on finite subalphabets} at $r\in\N$ if $\irk P=r$,
$\irk(P|_J)\le r$ for every finite $J\subseteq X$ and $\irk(P|_J)=r$ for some finite $J$.
\end{definition}

\begin{definition}\label{def:sylvester-rank}
For a ring $S$, matrices $A\in\Mat Sab$, $B\in\Mat Sad$, $D\in\Mat Scd$ give the block matrix
$\left(\begin{smallmatrix}A&B\\0&D\end{smallmatrix}\right)\in\Mat S{a+c}{b+d}$, with the indices of $A$
first. A \emph{Sylvester matrix rank} on $S$ is a family of functions $\sigma\colon\Mat Sab\to\RR$, one
for all $a,b\in\N$, such that $\sigma(A)\ge0$, $\sigma(0)=0$, $\sigma(I_a)=a$,
$\sigma(AB)\le\min(\sigma(A),\sigma(B))$,
$\sigma\left(\begin{smallmatrix}A&0\\0&D\end{smallmatrix}\right)=\sigma(A)+\sigma(D)$ and
$\sigma(A)+\sigma(D)\le\sigma\left(\begin{smallmatrix}A&B\\0&D\end{smallmatrix}\right)$ for all
matrices of compatible sizes.
\end{definition}

\subsection{Elementary facts}

The following standard facts are used throughout.

\begin{lemma}\label{lem:facts}
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be a compact group and $(U_n)$ a separating chain. Every neighbourhood of $1$ contains
some $U_n$; in particular every $U$ contains some $U_n$, so that eventually $U_n\subseteq U$, and $G$ is
countably based. A countably based pro-$p$ group has a separating chain.
\item Let $R$ be a domain, $G$ a compact group and $A\in\Mat{\Lam R}ab$. Then
$\rho_U(A)\le\irk_{\Lam R}A$ for every $U$, and there are $s\in R\setminus\{0\}$ and
$D\in\Mat{\cg RG}ab$ with $sA=iD$. For $s\in R\setminus\{0\}$ and $t\in\RR$ one has
$\rho_U(sA)=\rho_U(A)$ for every $U$, and each of $\Chn(sA,t)$, $\Net(sA,t)$, $\Bnd(sA,t)$ is
equivalent to the same assertion for $A$.
\item Let $R$ be a domain, $G$ a compact group and $D\in\Mat{\cg RG}ab$. For an injective homomorphism
$f\colon R\to O$ into a domain, $\rho_U(i\,f_*D)=\rho_U(iD)$ for every $U$. For a homomorphism
$\phi\colon R\to S$ into a domain, $\rho_U(i\,\phi_*D)\le\rho_U(iD)$. For a homomorphism
$\phi\colon R\to k$ into a field, the rank over $k$ of $\reg$ of the image of $D_U$ under $\phi$ is at
most $\rank_{\Frac R}\reg((iD)_U)$.
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:triangular}
\begin{enumerate}[label=(\alph*)]
\item Let $k$ be a field, $W$ a $k$-vector space of finite dimension $n$, $L\in\N$, and
$(s_\iota)_{\iota\in I}$ endomorphisms of $W$ such that every product of $L$ of them is zero. There is
a basis $b_0,\dots,b_{n-1}$ of $W$ such that the coordinate at $b_l$ of $s_\iota(b_j)$ is zero whenever
$l\le j$.
\item Let $\Delta$ be a division ring, $M$ a finite-dimensional $\Delta$-module, $Y$ and $M'$
$\Delta$-modules, $N\in\N$, and $f\colon M^N\to Y$, $\pi_0,\dots,\pi_{N-1}\colon Y\to M'$ and
$S\colon M\to M'$ linear maps such that $\pi_l(f(x))=0$ whenever $x_i=0$ for all $i\le l$, and
$\pi_l(f(x))=S(m)$ if $x$ has the single nonzero coordinate $m$ at $l$. Then
$N\dim\im S\le\dim\im f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induct on $n$. If $W=0$, there is nothing to prove. Otherwise choose a longest product of the
operators which is nonzero, allowing the empty product; it exists since every product of length at
least $L$ is zero, and if $L=0$ the hypothesis already forces $W=0$. Its image contains a nonzero
vector $w$, and $s_\iota(w)=0$ for every $\iota$ by maximality. Apply induction to the induced
operators on $W/kw$, lift the basis obtained there and place $w$ last. (b) Choose $m_1,\dots,m_r\in M$
with $S(m_1),\dots,S(m_r)$ a basis of $\im S$, and let $v_{l,t}$ be the value of $f$ at the vector with
the single nonzero coordinate $m_t$ at $l$. If $\sum_{l,t}c_{l,t}v_{l,t}=0$ and $c_{l',t}=0$ for all
$l'<l$ and all $t$, applying $\pi_l$ gives $\sum_tc_{l,t}S(m_t)=0$, so $c_{l,t}=0$ for all $t$. Hence the
$Nr$ vectors $v_{l,t}$ are independent in $\im f$.
\end{proof}

\subsection{Transfer and complete coefficients}

\begin{theorem}\label{thm:D}
For a domain $R$ and a compact group $G$ consider the following three assertions.
\begin{enumerate}[label=(\roman*)]
\item There is a Sylvester matrix rank $\sigma$ on $\Lam R$ such that for all $a,c$ and every
$A\in\Mat{\Lam R}ac$ the number $\sigma(A)$ is a natural number, $\rho_U(A)\to\sigma(A)$ along the net,
$\rho_U(A)\le\sigma(A)$ for every $U$, $\sigma(A)\ge1$ if $A\ne0$, and $\sigma(A)\le\irk_{\Lam R}A$; such
that $\beta_U(A,B)\to b-\sigma(A)-\sigma(B)$ along the net for all $a,b,c$, $A\in\Mat{\Lam R}ab$ and
$B\in\Mat{\Lam R}bc$ with $AB=0$; and such that $\Lam R$ has no zero divisors and
$\sigma(A)=\irk_{\Lam R}A$ for every matrix $A$ with $\irk_{\Lam R}A\le1$.
\item For all $A\in\Mat{\Lam R}ab$ and $B\in\Mat{\Lam R}bc$ with $AB=0$ there is $j\in\N$ with
$\beta_U(A,B)\to j$ along the net.
\item For every ring $T$ in the fourth universe, every $d>0$, every homomorphism
$\phi\colon T\to\Mat{\Lam R}dd$, all $a,b$ and every $P\in\Mat Tab$ there is $j\in\N$ with
$\rho_U(\blk_\phi P)/d\to j/d$ along the net.
\end{enumerate}
In \textup{(1)} to \textup{(3)}, let $G$ be a compact group that has a separating chain.
\begin{enumerate}[label=(\arabic*)]
\item Let $p$ be a prime. If $\Hyp(G,k)$ holds for every field $k$ of characteristic $p$, then
\textup{(i)} to \textup{(iii)} hold for every Noetherian domain $R$ in which $p$ is not a unit.
\item If $k$ is a field with $\Hyp(G,k)$, then \textup{(i)} to \textup{(iii)} hold for every domain $R$
that has an injective homomorphism into $k$.
\item Let $R$ be a discrete valuation ring with residue field $\kappa$ such that $\Hyp(G,\kappa)$ holds.
Then \textup{(i)} to \textup{(iii)} hold for $R$ and for every domain $S$ that has an injective
homomorphism into $R$. Let $\pi\in R$ be irreducible, and take $s=\pi$ in the congruence ranks, image
lengths and elementary exponent multisets of \cref{def:congruence} in \cref{sec:smith}. For all $a,c$
and every $M\in\Mat{\cg RG}ac$ there is exactly one finite multiset $e$ of natural numbers such that
$\rho_U(iM)\to\card e$ along the net, $c_h(M,U)\to\expC eh$ along the net for every $h\in\N$, and there
is a family $(E_U)_U$, with $E_U$ an elementary exponent multiset of $\reg(M_U)$ for every $U$, such that
for every $h\in\N$, along the net,
\[
\frac{\toNat\ell_h(M,U)}{q_U}\to\expL eh,\qquad
\frac{\mult{E_U}h}{q_U}\to\mult eh,\qquad
\frac{\expT{E_U}h}{q_U}\to\expT eh;
\]
moreover $c_1(M,U)\to\irk_{\cg\kappa G}\bar M$ along the net, where $\bar M$ is the image of $M$ under
the residue map.
\item Let $p$ be a prime and $G$ a compact Hausdorff pro-$p$ group such that $\Hyp(G,k)$ holds for every
field $k$ of characteristic $p$ in the first universe. For every Noetherian domain $R$ in the first
universe in which $p$ is not a unit and every matrix $A$ over $\Lam R$ there is $d\in\N$ with
$\rho_{U_n}(A)\to d$ for every separating chain $(U_n)$ of $G$ and $\rho_U(A)\le d$ for every $U$. If $G$
is moreover countably based, then for every Noetherian local domain $R$ in the first universe whose
residue field has characteristic $p$ and every matrix $A$ over $\Lam R$ there is $d\in\N$ with
$\rho_U(A)\to d$ along the net and $d=\lub_U\rho_U(A)$.
\end{enumerate}
\end{theorem}

\begin{definition}\label{def:rank-package}
Let $R$ be a domain, $G$ a compact group, $H$ a subgroup of $G$ and $q\in\N$. Then $\Rpk(G,R,H,q)$ is
the conjunction of three assertions (1) to (3), namely assertions (i) to (iii) of \cref{thm:D} with
these changes: in (i), $\sigma(A)=d/q$ for some $d\in\N$ in place of $\sigma(A)\in\N$, the bound
$\rho_U(A)\le\sigma(A)$ only for $U\subseteq H$, $\sigma(A)\ge1/q$ if $A\ne0$, and the last clause only
if $q=1$; the limit in (ii) is $j/q$ and that in (iii) is $j/(dq)$.
\end{definition}

The proof of \cref{thm:D} is completed in \cref{sec:smith}. Each clause of \cref{thm:E} is quantified separately.

\begin{theorem}\label{thm:E}
Let $p$ be a prime, $G$ a pro-$p$ group and $g$ a convergent free basis of $G$ indexed by a set $X$.
For $x\in X$ let $X_x\in\Ser RX$ be the series with coefficient $1$ at the word $x$ of length one and
$0$ elsewhere, and let $K=\Frac R$ when $R$ is a domain.
\begin{enumerate}[label=(\arabic*)]
\item Let $R$ be a commutative ring and $I$ an ideal with $p1_R\in I$ such that $R$ is complete and
separated in the $I$-adic topology. There is a ring isomorphism $e\colon\cg RG\to\Ser RX$ with
$e(s1)=\cst s$ for every $s\in R$ and $e([g_x])=1+X_x$ for every $x\in X$.
\item Let $R$ be a Noetherian local domain, complete and separated for its maximal ideal, with residue
field of characteristic $p$. There is a ring isomorphism $e$ as in \textup{(1)} such that for all $a,c$
and every $A\in\Mat{\Lam R}ac$ there are $s\in R\setminus\{0\}$ and $D\in\Mat{\cg RG}ac$ with $sA=iD$,
and such that for every such pair $s,D$ the matrix $F\in\Mat{\Ser KX}ac$ obtained from $e(D)$ by mapping
the coefficients into $K$ satisfies, with $d=\irk_{\Ser KX}F$: the inner rank of $F$ is attained on
finite subalphabets at $d$, $\Net(A,d)$ and $\Bnd(A,d)$.
\item Let $R$ be a principal ideal domain that is local, complete and separated for its maximal ideal,
with residue field of characteristic $p$. For all $a,c$, every $D\in\Mat{\cg RG}ac$ satisfies
$\Net(iD,\irk_{\cg RG}D)$ and $\Bnd(iD,\irk_{\cg RG}D)$, and every $A\in\Mat{\Lam R}ac$ satisfies
$\Net(A,\irk_{\Lam R}A)$ and $\Bnd(A,\irk_{\Lam R}A)$.
\item Under the hypotheses of \textup{(3)}, $\cg RG$ is a Sylvester domain.
\item Let $R$ be a Noetherian domain in which $p1_R$ is not a unit and $A\in\Mat{\Lam R}ac$. There are
a principal ideal domain $O$ in the universe of $R$ that is local, complete and separated for $\mm_O$,
with residue field of characteristic $p$, and an injective homomorphism $R\to O$; there are $s\in
R\setminus\{0\}$ and $D\in\Mat{\cg RG}ac$ with $sA=iD$; and there is $d\in\N$ with $\Net(A,d)$,
$\Bnd(A,d)$, $d\le\irk_{\Lam R}A$, $d$ the least upper bound of $\{\rho_U(A)\}$, $d=0$ if and only if
$A=0$, and $d=\irk_{\Lam R}A$ if $\irk_{\Lam R}A\le1$, such that $d=\irk_{\cg OG}f_*D$ for every
principal ideal domain $O$ in the fourth universe that is local, complete and separated for $\mm_O$,
with residue field of characteristic $p$, every injective homomorphism $f\colon R\to O$, every $s\in
R\setminus\{0\}$ and every $D\in\Mat{\cg RG}ac$ with $sA=iD$. Moreover there is $d\in\N$ with
$\Net(A,d)$, $d$ the least upper bound of $\{\rho_U(A)\}$, $d\le\min(a,c)$, and $d=1$ if $A\ne0$ and
either $a=1$ or $c=1$. Under the hypotheses of \textup{(3)}, every $A\in\Mat{\Lam R}ac$ and all $s\in
R\setminus\{0\}$ and $D\in\Mat{\cg RG}ac$ with $sA=iD$ satisfy
$\irk_{\Lam R}A=\irk_{\cg RG}D=\irk_{\Lam R}iD$. Under the hypotheses of \textup{(2)}, there is an
isomorphism $e$ as in \textup{(1)} such that for all $a,c$, every $A\in\Mat{\Lam R}ac$, all
$s,s'\in R\setminus\{0\}$ and all $D,D'\in\Mat{\cg RG}ac$ with $sA=iD$ and $s'A=iD'$, the matrices over
$\Ser KX$ obtained from $e(D)$ and $e(D')$ by mapping the coefficients into $K$ have the same inner
rank.
\end{enumerate}
\end{theorem}

Clause (1) is proved in \cref{sec:magnus}, clauses (2) to (5) in \cref{sec:models}.

\section{Comparing finite quotients}\label{sec:finite}


For a finite $p$-group $C$ and a field $k$ of characteristic $p$ the elements $[g]-1$ of $k[C]$ are
jointly nilpotent (\cref{lem:augmentation} in \cref{sec:magnus}), so a basis of $k[C]$ triangularizes
all translations; this compares any action of $C$ with the regular one.

\begin{proposition}\label{prop:model}
Let $p$ be a prime, $k$ a field of characteristic $p$, $D$ a division ring which is a $k$-algebra, $V$
a finite-dimensional $D$-vector space, $C$ a finite $p$-group and $A\in\Mat{k[C]}ac$; scalars of $k$
act through $k\to D$.
\begin{enumerate}[label=(\alph*)]
\item For a monoid homomorphism $\sigma\colon C\to\End_D(V)$ the $D$-linear map
$A_\sigma\colon V^c\to V^a$, $(A_\sigma v)_i=\sum_j\sum_{g\in C}\cf g{A_{ij}}\,\sigma(g)v_j$, satisfies
$\card C\dim_D\im A_\sigma\le\rank_k\reg(A)\dim_DV$.
\item For a ring homomorphism $\psi\colon k[C]\to\End_D(V)$ with $\psi(r1)$ the multiplication by $r$ for $r\in k$,
the map $A_\psi\colon v\mapsto(\sum_j\psi(A_{ij})v_j)_i$ satisfies
$\card C\dim_D\im A_\psi\le\rank_k\reg(A)\dim_DV$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\Delta$ be the action of $A$ through the diagonal action on $V^{c\times C}$,
\[
\Delta(v)(i,x)=\sum_{j<c}\sum_{g\in C}\cf g{A_{ij}}\,\sigma(g)\,v(j,g^{-1}x).
\]
Apply $\sigma(y)^{-1}$ in each source coordinate $y$, then the scalar regular matrix $\reg(A)$ on
$V$-valued vectors, then $\sigma(x)$ in each target coordinate $x$; the resulting map is $\Delta$. As
$\reg(A)$ factors through $k^r$, $r=\rank_k\reg(A)$, we get $\dim_D\im\Delta\le r\dim_DV$. By
\cref{lem:augmentation}(a) and \cref{lem:triangular}(a), $k[C]$ has a basis $\phi_0,\dots,\phi_{n-1}$,
$n=\card C$, with coordinates $\gamma_l$ such that $\gamma_l([g]\phi_j)=\delta_{lj}$ for $l\le j$; in
the coordinates $y\mapsto\sum_l\phi_l\otimes y_l$, $\Delta$ is block triangular with every diagonal
block $A_\sigma$, so $n\dim\im A_\sigma\le\dim\im\Delta$ by \cref{lem:triangular}(b). (b) Take $\sigma(g)=\psi([g])$; then $A_\psi=A_\sigma$, expanding each $A_{ij}$ in the group basis
and using $\psi(r1)=r$.
\end{proof}

\begin{proposition}\label{prop:monotone}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $k$ a field of characteristic $p$, $f\colon C\to C'$ a homomorphism from a
finite $p$-group to a finite group, $A\in\Mat{k[C]}ab$ and $f_*A$ its image in $\Mat{k[C']}ab$. Then
$\card C\rank\reg(f_*A)\le\rank\reg(A)\card{C'}$.
\item Let $p$ be a prime, $R$ a domain of characteristic $p$, $G$ a pro-$p$ group and
$A\in\Mat{\Lam R}ac$. Then $\rho_V(A)\le\rho_U(A)$ for $U\subseteq V$, and $\Net(A,\sup_U\rho_U(A))$.
\item Let $p$ be a prime, $R$ a domain, $k$ a field of characteristic $p$ in the third universe,
$\phi\colon R\to k$ a homomorphism, $G$ a pro-$p$ group, $D\in\Mat{\cg RG}ac$ and $U\subseteq V$. Then
$\rank_k\bigl[\phi(\cf{xy^{-1}}{(D_{ij})_V})\bigr]_{(i,x),(j,y)}/\idx GV\le\rho_U(iD)$, where
$x,y\in Q_V$.
\item Let $R$ be a domain and $G$ a compact group. For every $U$ the functions $A\mapsto\rho_U(A)$ form
a Sylvester matrix rank on $\Lam R$.
\item Let $R$ be a domain and $G$ a compact group. If $A\in\Mat{\Lam R}ab$, $B\in\Mat{\Lam R}bc$ and
$AB=0$, then $\beta_U(A,B)=b-\rho_U(A)-\rho_U(B)$ for every $U$.
\item Let $R$ be a domain and $G$ a compact group. Functions $\sigma\colon\Mat{\Lam R}ab\to\RR$, one
for all $a,b$, with $\Net(A,\sigma(A))$ for every $A$ form a Sylvester matrix rank.
\item Let $p$ be a prime, $R$ a domain of characteristic $p$ and $G$ a pro-$p$ group. For all $a,b,c$,
$A\in\Mat{\Lam R}ab$ and $B\in\Mat{\Lam R}bc$ with $AB=0$ one has $\beta_U(A,B)\le\beta_V(A,B)$
whenever $U\subseteq V$, and $\beta_U(A,B)\to b-\sup_U\rho_U(A)-\sup_U\rho_U(B)$ along the net.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In \cref{prop:model}(a) take $D=k$, $V=k^{C'}$ and $\sigma(g)v(y)=v(f(g)^{-1}y)$; summing
coefficients over the fibres of $f$ identifies $\reg(f_*A)$ with $A_\sigma$. (b) Fraction evaluation
commutes with $K[Q_U]\to K[Q_V]$, so (a) gives the inequality; the ranks are bounded by
\cref{lem:facts}(b) and converge to their supremum. (c) The matrix at $V$ is the pushforward of the
corresponding one at $U$; apply (a) over $k$ and \cref{lem:facts}(c). (d) The regular matrix of the
fraction evaluation is multiplicative, sends $I_a$ to $I_{aq_U}$ and, after permuting indices, keeps
block triangular shape; for a triangular matrix the projection of the image to the second block has
range the second diagonal image and kernel containing the first, equal to it when the off-diagonal
block is zero. (e) $\im\reg(B_U)\subseteq\ker\reg(A_U)$; apply rank-nullity in $K^{bq_U}$. (f) The
axioms are equalities and non-strict inequalities, kept by limits along the nonempty net. (g) Combine
(e) with (b) for $A$ and $B$.
\end{proof}

\begin{lemma}\label{lem:chains}
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be a compact group with a separating chain, $f$ a map from its open normal subgroups to
a set $Y$ and $\mathfrak F$ a filter on $Y$. Then $f(U)\to\mathfrak F$ along the net if and only if
$f(U_n)\to\mathfrak F$ for every separating chain $(U_n)$. In particular $\Chn(A,t)$ is equivalent to
$\Net(A,t)$ for every matrix $A$ over $\Lam R$, $R$ a domain, and $t\in\RR$.
\item A pro-$p$ group with a convergent free basis indexed by $X$ ($p$ prime) has a separating chain if
and only if $X$ is countable.
\item A pro-$p$ group $G$ ($p$ prime) with $\Famc(G)$ has a separating chain.
\item Let $G$ be a compact Hausdorff group and $H\subseteq G$ an open subgroup which is compact. If $H$
has a separating chain, so has $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) One direction is \cref{lem:facts}(a). If $f(U)$ is not eventually in $S\in\mathfrak F$, choose
$V_0\subseteq U_0$ and $V_{n+1}\subseteq V_n\cap U_{n+1}$ with $f(V_n)\notin S$, for a fixed chain
$(U_n)$: a separating chain violating the hypothesis.

(b) Let $g$ be the basis. For every $W$ the images of the $g_x$ generate $Q_W$: the subgroup $C$ they
generate is a finite $p$-group, the universal property, transported to $C$ through a numbering of $C$
by $\nset{\card C}$, gives a homomorphism $G\to C$ with open kernel
sending $g_x$ to $g_xW$ (which is $1$ for all but finitely many $x$), and uniqueness for $Q_W$ identifies its composite with $C\subseteq Q_W$ with
the quotient map. Let $X$ be countable. An open normal $U$ of index $n$ is the kernel of the action
$f_U\colon G\to\mathrm{Sym}(n)$ on $Q_U$ after numbering $Q_U$. If $f_U$ and $f_V$ agree on every $g_x$,
they agree on $G$, as both factor through $Q_{U\cap V}$, which the $g_x$ generate. Since $f_U(g_x)=1$
for all but the finitely many $x$ with $g_x\notin U$, the subgroup $U$ is determined by a finite subset
of $X\times\mathrm{Sym}(n)$, so there are countably many $U$, and $G$ has a separating chain by
\cref{lem:facts}(a). Conversely $g_x\ne1$ for every $x$, as \cref{thm:E}(1) for $R=\Fp$, $I=0$ sends
$[g_x]$ to $1+X_x$; so for a separating chain $(U_n)$, $X=\bigcup_n\{x:g_x\notin U_n\}$ is a countable
union of finite sets.

(c) The first alternative of $\Famc(G)$ is (b). For $f$ as in $\Ext(G)$, $\ker f$ is pro-$p$ with a
chain $(N_n)$ by (b); intersect successively open normals $V_n$ with $V_n\cap\ker f\subseteq N_n$ and
$U_n$ with $\lvert f\rvert_p<1/(n+1)$ on $U_n$. Under $\Vir(G)$, $G$ is topologically finitely
generated; an open normal $U$ of index $n$ is the kernel of the action $G\to\mathrm{Sym}(n)$ on $Q_U$,
which is fixed by the images of a finite topological generating set, so each index has finitely many
$U$, and \cref{lem:facts}(a) gives a chain.

(d) Intersect successively open normals $U_n\subseteq H$ of $G$ with $H\cap U_n$ in the $n$-th term of
the chain of $H$, which exist by the restriction of open normal subgroups to $H$ (\cref{lem:coset}(c)
in \cref{sec:rank}).
\end{proof}

By \cref{lem:chains}(a), every convergence along the net asserted in this paper gives the same limit
along every separating chain; for a free basis, \cref{lem:chains}(b) is the countability condition.

\section{Truncated tests for free series}\label{sec:tests}


This section proves \cref{thm:F}. Its separation lemma, \cref{lem:separating}, is used again in
\cref{sec:direct}. For $A\in\Mat{\Ser kX}ac$ and a ring homomorphism
$\psi\colon\Ser kX\to\Mat kmm$, $\psi[A]\in\Mat k{am}{cm}$ has entry $\psi(A_{ij})_{hl}$ at
$((i,h),(j,l))$.

\begin{theorem}\label{thm:F}
Let $k$ be a field, $X$ a set, $A\in\Mat{\Ser kX}ac$ and $r=\irk A$.
\begin{enumerate}[label=(\arabic*)]
\item For every $m\in\N$ and every ring homomorphism $\psi\colon\Ser kX\to\Mat kmm$,
$\rank_k\psi[A]\le rm$.
\item There is a finite $J\subseteq X$ such that for every real $\varepsilon>0$ there are $m,n\in\N$
and a ring homomorphism $\psi\colon\Ser kX\to\Mat kmm$ with $m>0$, $\psi(\cst s)=sI_m$ for all
$s\in k$, $\psi(f)=0$ for every $f$ with $\cf wf=0$ for all words $w$ on $J$ of length less than
$n$, and $(r-\varepsilon)m<\rank_k\psi[A]$.
\item There is a finite $J\subseteq X$ such that $r$ is the least upper bound of the numbers
$\rank_k\psi[A]/m$ over $m,n\in\N$ and ring homomorphisms $\psi\colon\Ser kX\to\Mat kmm$ with $m>0$,
$\psi(\cst s)=sI_m$ for $s\in k$ and $\psi(f)=0$ whenever $\cf wf=0$ for all words $w$ on $J$ of length
less than $n$, and also the least upper bound of the numbers $\rank_k\psi[A]/m$ over all $m>0$ and all
ring homomorphisms $\psi\colon\Ser kX\to\Mat kmm$.
\end{enumerate}
\end{theorem}

For characteristic zero and finitely many variables, Klep, Vinnikov and
Volčič~\cite[Corollary~5.9]{KVV2020} express the inner rank as the maximum of normalized ranks of
evaluations at generic matrices, and for finitely generated free pro-$p$ groups over $\Fp$,
Jaikin-Zapirain~\cite[Theorem~1.4]{JZ2020} obtains the Sylvester rank as the limit of normalized
ranks in finite quotients. For finitely many variables over a division ring $E$, Jaikin-Zapirain
shows that the embedding of $\Ser E{x_1,\dots,x_d}$ into
$D_{E\langle y_1,\dots,y_d\rangle}((t))$, $x_i\mapsto y_it$, is universal \cite[Theorem~1.3,
p.~4]{JZ2020}, where $D_{E\langle y_1,\dots,y_d\rangle}$ is the universal division ring of fractions
of the free algebra. \Cref{thm:F} uses representations over the given field that read only
truncations.

Clause (3) follows from (1) and (2): take $J$ from (2); by (1) $r$ bounds both sets, and for $y<r$,
(2) with $\varepsilon=r-y$ gives an element of both larger than $y$. Clauses (1) and (2) are proved
in the rest of this section.

\subsection{Tests}

Let $k$ be a field and $X$ a set. A \emph{test} $P$ is a nonzero finite-dimensional $k$-space
$V_P$ with a ring homomorphism $P\colon\Ser kX\to\End_kV_P$, $P(\cst s)=s$ for $s\in k$, and
$L_P\in\N$ such that $P(f)=0$ whenever $\cf wf=0$ for all $\card w<L_P$. The \emph{constant test} is
$f\mapsto\cf\varnothing f$ on $k$ with $L=1$. For $A\in\Mat{\Ser kX}ac$ let $P(A)\colon V_P^c\to
V_P^a$, $(P(A)v)_i=\sum_jP(A_{ij})v_j$, $I_P(A)=\im P(A)$, $m_P=\dim V_P$, $r_P(A)=\dim I_P(A)$,
$\alpha_P(A)=r_P(A)/m_P$, $s(A)=\sup_P\alpha_P(A)$; for a column $y$, $P(y)v=(P(y_i)v)_i$. A test
$Q$ \emph{dominates} $P$ if $\alpha_P(B)\le\alpha_Q(B)$ for every matrix $B$ with $a$ rows. A test
nearly attaining $s(A)$ on $A$ need not be good on the other matrices of an argument; the tensor
product of the next lemma combines it with any given test.

\begin{lemma}\label{lem:common-test}
Let $k$ be a field, $X$ a set and $A\in\Mat{\Ser kX}ac$.
\begin{enumerate}[label=(\alph*)]
\item The constant test is a test. For every test $P$, $0\le\alpha_P(A)\le a$ and
$\alpha_P(A)\le s(A)$; moreover $0\le s(A)$, and every real $t<s(A)$ has $t<\alpha_P(A)$ for some
test $P$.
\item Let $X$ be finite. Tests $P,Q$ have a test $P\otimes Q$ on $V_P\otimes_kV_Q$, letters acting by
$P(x)\otimes1+1\otimes Q(x)$, with $m_Qr_P(B)\le r_{P\otimes Q}(B)$ and
$m_Pr_Q(B)\le r_{P\otimes Q}(B)$ for every matrix $B$; so $P\otimes Q$ dominates $P$ and $Q$. Moreover
$(P\otimes Q)(f)=0$ for every $f$ with $\cf wf=0$ for all words $w$ with $\card w<L_P+L_Q-1$.
\item Let $X$ be finite. For every test $P$ and $n\in\N$ some test of dimension $(1+n)m_P$
dominates $P$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $I_P(A)\subseteq V_P^a$. (b) Products of $L_P+L_Q-1$ of the operators $P(x)\otimes1+1\otimes Q(x)$
vanish by expansion, as each term has at least $L_P$ factors from $P$ or at least $L_Q$ from $Q$, and
\cref{lem:evaluation} (in \cref{sec:magnus}) with the zero ideal gives the test; expanding $f$ into
words gives the last assertion. In a basis
$(b_j)$ triangularizing the $Q(x)$ (\cref{lem:triangular}(a)), expanding into words shows that the
$b_i$-coordinate of $f\cdot(v\otimes b_j)$ is $P(f)v$ for $i=j$ and $0$ for $i<j$; \cref{lem:triangular}(b) gives the first inequality, and the factors exchange. (c) Tensor $P$ with
the test $f\mapsto\cf\varnothing f\cdot1$ on $k^{1+n}$.
\end{proof}

\begin{lemma}\label{lem:separating}
Let $k$ be a field, $D,E,V$ vector spaces over $k$ with $\dim D=d$ and $\dim V$ finite, $t\in\N$, and
$T\colon E\times D\to V$ bilinear with $\dim T(E,y)>d^2+td$ for every $0\ne y\in D$, where
$T(E,y)=\{T(z,y):z\in E\}$. There are $z_1,\dots,z_t\in E$ such that $\sum_bT(z_b,y_b)=0$ with
$y_b\in D$ implies $y_1=\dots=y_t=0$.
\end{lemma}
\begin{proof}
Suppose first that $\dim T(E,y)>d^2$ for every $y\ne0$. Choose $x\in E$ with $\ker T(x,\cdot)$ of
least dimension. If this kernel is zero we are done. Otherwise choose $0\ne y$ in it and a projection
$\pi$ of $V$ onto $W=T(x,D)$. As $\dim\operatorname{Hom}(D,W)\le d^2<\dim T(E,y)$, the map
$z\mapsto T(z,y)$ does not factor through $z\mapsto\pi T(z,\cdot)$, so some $z$ has $\pi T(z,\cdot)=0$ and
$T(z,y)\ne0$. Applying $\pi$ shows $\ker T(x+z,\cdot)\subseteq\ker T(x,\cdot)$, and $y$ lies in the
second kernel but not in the first, against the choice of $x$. Hence some $T(x,\cdot)$ is injective.
For the lemma, suppose $j<t$ elements $z_1,\dots,z_j$ have been chosen such that
$\sum_{b\le j}T(z_b,y_b)=0$ implies $y_1=\dots=y_j=0$. Their joint image $W'$ has dimension at most
$jd$, so the induced form $E\times D\to V/W'$ satisfies $\dim T(E,y)>d^2$ modulo $W'$ for every $y\ne0$,
and the first part gives $z_{j+1}$ with $T(z_{j+1},\cdot)$ injective modulo $W'$. If
$\sum_{b\le j+1}T(z_b,y_b)=0$, then $T(z_{j+1},y_{j+1})\in W'$, so $y_{j+1}=0$ and then
$y_1=\dots=y_j=0$.
\end{proof}

Meshulam and \v{S}emrl \cite[Theorem~2.2, p.~444]{MS2002} show over an arbitrary field that an
$n$-dimensional space $\mathcal S$ of linear maps between two vector spaces with $\dim\mathcal Su\le
n-c$ for every vector $u$ of the source, where $1\le c\le n-1$, contains a nonzero element of rank at
most $n-c$.

\subsection{The proof of the theorem on tests}

Let $s=s(A)$. For columns $u_1,\dots,u_l$ and $d\in k^l$ let $[A,u]$ be $A$ with the $u_j$
appended, $y(d)=\sum_ju_j\cst{d_j}$, $\Dx xy=(\Dx xy_i)_i$ with $\cf w{\Dx xf}=\cf{wx}f$, and
\[
 M=\{y:\alpha_P([A,y])\le s\ \forall P\},\qquad
 M^-=\{y:\cf\varnothing y=0,\ \Dx xy\in M\ \forall x\}.
\]

\emph{Step 1 (upper bound).} With $A=YZ$ of width $r$, $\psi[A]=\psi[Y]\psi[Z]$, so
$\rank\psi[A]\le rm$, for every $m$ including $0$
and every $\psi$. This is (1).

\emph{Step 2 (adjoining columns).} The columns of $A$ lie in $M$, and $M\cst b\subseteq M$ as
$P(y\cst b)=P(y)b$. Since $I_P([A,u])=I_P(A)+\sum_j\im P(u_j)$, adding excesses gives
$\alpha_P(A)\le\alpha_P([A,u])\le s+l(s-\alpha_P(A))$ for $u_j\in M$. For finite $X$, if
$\alpha_P([A,u])>s$, this bound for $P\otimes Q$ with $\alpha_Q(A)>s-(\alpha_P([A,u])-s)/(l+1)$ is
violated; so $\alpha_P([A,u])\le s$.

From now on $X$ is finite until Step 6.

\emph{Step 3 (approximate relation).} Rank gain or relation: let $P$ be a test,
$B\in\Mat{\Ser kX}a{c'}$ with marked columns $j_1,\dots,j_l$, $D=\ker\kappa$ for
$\kappa(d)_i=\sum_r\cf\varnothing{B_{ij_r}}d_r$, and for $z\in E=V_P^X$, $d\in D$ let
$T(z,d)=\bigl(\sum_rd_r\sum_xP(\Dx xB_{ij_r})z(x)\bigr)_i$ modulo $I_P(B)$. For
$z_1,\dots,z_t\in E$, $H_x(e)=\sum_be_bz_b(x)$, the action
\[
 P_z(f)=\begin{pmatrix}P(f)&\sum_xP(\Dx xf)H_x\\0&\cf\varnothing f\,I_t\end{pmatrix}
\]
on $V_P\oplus k^t$ is a test with $L=L_P+1$, by
$\Dx x(fg)=f\,\Dx xg+(\Dx xf)\cst{\cf\varnothing g}$ and $\Dx x\cst s=0$. The vectors
$(w_i+\sum_{b,r}d_{b,r}\sum_xP(\Dx xB_{ij_r})z_b(x),(\kappa(d_b)_i)_b)_i$, with $w\in I_P(B)$ and
arbitrary $d_b\in k^l$, lie in $I_{P_z}(B)$ (images of $(v,0)$ and of $(0,d_{b,r}e_b)$ in column $j_r$).
Suppose that $\sum_bT(z_b,d_b)=0$ with $d_b\in D$ forces $d=0$. If such a vector is zero, its last
coordinates force every $d_b\in D$; passing its first coordinates to $V_P^a/I_P(B)$ gives
$\sum_bT(z_b,d_b)=0$, whence every $d_b=0$ and $w=0$. So the vectors depend injectively on
$(w,d)\in I_P(B)\times(k^l)^t$, and $r_{P_z}(B)\ge r_P(B)+tl$;
since $\dim D\le l$, \cref{lem:separating} gives such $z$ unless some $0\ne d\in D$ has
$\dim T(E,d)\le l^2+tl$, and then $z$ supported at one letter shows that
$y'=\sum_rB_{\cdot j_r}\cst{d_r}$ has $\cf\varnothing{y'}=0$ and $\dim\im P(\Dx xy')\le l^2+tl$
modulo $I_P(B)$ for all $x$.

Let $u_j\in M$, $s<l$, $\varepsilon>0$ and $E_P(\varepsilon)=\{d:\cf\varnothing{y(d)}=0,\
\alpha_P([A,\Dx xy(d)])\le s+\varepsilon\ \forall x\}$; we find $0\ne d\in E_P(\varepsilon)$. Take
$n>(l^2+l)/\varepsilon$, $Q$ with $\alpha_Q(A)>s-(l-s)/(1+n)$, $t=m_{P\otimes Q}$ and $R$ of dimension
$m=t(1+n)$ dominating $P\otimes Q$ (\cref{lem:common-test}). Then
\[
 l^2+tl\le t(l^2+l)\le\varepsilon m,\qquad s(m+t)<r_R(A)+tl .
\]
With $B=[A,u]$, appended columns marked, Step 2 gives $r_{R_z}(B)\le s(m+t)<r_R(B)+tl$ for all $z$,
so the relation alternative holds:
$\dim(I_R(A)+\im R(\Dx xy(d)))\le r_R(B)+l^2+tl\le(s+\varepsilon)m$, which passes to $P$.

\emph{Step 4 (exact relation).} With $u_j\in M$ and $s<l$ we find $d\ne0$ with $y(d)\in M^-$. If $Q$
dominates $P$ and $\delta\le\varepsilon$, then $E_Q(\delta)\subseteq E_P(\varepsilon)$. Choose $R$,
$\eta>0$ with $\dim\spn E_R(\eta)$ least and $0\ne d\in E_R(\eta)$. For every $Q$ and $\delta>0$,
$E_{R\otimes Q}(\min(\eta,\delta))\subseteq E_R(\eta)\cap E_Q(\delta)$ has the same span as
$E_R(\eta)$, so $d\in\spn E_Q(\delta)$. If $\alpha_P(A)>s-\varepsilon$ and $e\in\spn E_P(\varepsilon)$,
then $\alpha_P([A,\Dx xy(e)])\le s+2l\varepsilon$: $e$ is a combination of at most $l$ members $f$ of
$E_P(\varepsilon)$, each adding at most $(s+\varepsilon)m_P-r_P(A)<2\varepsilon m_P$ to $I_P(A)$,
and $e\mapsto\Dx xy(e)$ is linear with $\Dx xy(be)=\Dx xy(e)\cst b$. If now a test
$P$ and $x\in X$ have $\alpha_P([A,\Dx xy(d)])=s+(2l+1)\varepsilon$ with $\varepsilon>0$, take $Q$
with $\alpha_Q(A)>s-\varepsilon$; then $\alpha_{P\otimes Q}(A)>s-\varepsilon$ and
$d\in\spn E_{P\otimes Q}(\varepsilon)$ give
$\alpha_P([A,\Dx xy(d)])\le\alpha_{P\otimes Q}([A,\Dx xy(d)])\le s+2l\varepsilon$, which is absurd.
As $\cf\varnothing{y(d)}=0$, $y(d)\in M^-$.

\emph{Step 5 ($r\le s$).} Let $r>s$, so $r>0$. The generator criterion of~\cite{B0176} states: if a
set $\mathcal T$ of columns is closed under $y\mapsto y\cst b$, each $y\in\mathcal T$ has
$\cf\varnothing y=0$ and all $\Dx xy\in M'$, and every family in $M'$ of length $l>r'$ has $d\ne0$
with $y(d)\in\mathcal T$, then some $Y\in\Mat{\Ser kX}a{l'}$ with $l'\le r'$ has every $y\in M'$ in
$Y\,\Ser kX^{l'}$. For $M'=M$, $\mathcal T=M^-$, $r'=r-1$ the conclusion would factor $A$ through width $r-1$; closure holds as
$\Dx x(y\cst b)=(\Dx xy)\cst b$. So some $u_1,\dots,u_l\in M$ with $l\ge r>s$ have $y(d)\in M^-$
only for $d=0$, against Step 4.

\emph{Step 6 (lower bound).} For finite $X$ and $\varepsilon>0$, Step 5 gives a test $R$ with
$\alpha_R(A)>r-\varepsilon$; let $\psi(f)$ be the matrix of $R(f)$ in a basis, $m=m_R$, $n=L_R$.
Coordinates embed $I_R(A)$ into the column space of $\psi[A]$, so $(r-\varepsilon)m<\rank\psi[A]$. In
general, the series result of~\cite{B0176} gives a finite $J$ with $\irk(A|_J)=\irk A$; apply the
finite case to $A|_J$ for each $\varepsilon$ and compose with restriction, which fixes constants and
keeps the coefficients at words on $J$. This is (2).

The powers of one letter show that the dimension of the tests in Step 6 depends on the matrix and not
only on $r$ and $\varepsilon$; here $X_x^d$ also denotes the $1\times1$ matrix with entry $X_x^d$.

\begin{proposition}\label{prop:letter-tests}
Let $k$ be a field, $X$ a set and $x\in X$.
\begin{enumerate}[label=(\alph*)]
\item For every test $P$ and every $d\in\N$, $r_P(X_x^d)\le m_P-d$.
\item For every $m>0$ there is a test $P$ with $m_P=m$ and $L_P=m$ such that $r_P(X_x^d)=m-d$ for every
$d\in\N$.
\item For every $d\in\N$, $\irk X_x^d=1$.
\item For every $m\in\N$ there is $A\in\Mat{\Ser kX}11$ with $\irk A=1$ and $\alpha_P(A)=0$ for every test
$P$ with $m_P\le m$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $N=P(X_x)$ satisfies $N^{L_P}=0$. The kernels of the powers $N^i$ increase strictly until they
reach $V_P$, so $\dim\ker N^d\ge\min(d,m_P)$ and $\rank N^d\le m_P-d$. (b) Let $P$ act on $k^m$ by
$X_y\mapsto0$ for $y\ne x$ and $X_x\mapsto N$, $(Nz)_i=z_{i+1}$ for $i+1<m$ and $(Nz)_{m-1}=0$; this is a
test with $L_P=m$ by \cref{lem:evaluation}, and $N^d$ has rank $m-d$. (c) $X_x^d\ne0$, as its coefficient
at the word $x\cdots x$ of length $d$ is $1$. (d) Take $A=X_x^m$ and use (a) and (c).
\end{proof}

\section{From truncated words to finite groups}\label{sec:magnus}


The Magnus expansion is the inverse of the substitution of the letters $X_x$ by the elements
$[g_x]-1$, whose long products lie in $I^hR[Q_U]$ at every finite quotient. We first evaluate series
at such families.

\begin{lemma}\label{lem:evaluation}
Let $R$ be a commutative ring, $I$ an ideal, $S$ an $R$-algebra that is complete and separated in the
$I$-adic topology, $X$ a set, $J\subseteq X$ finite and $(y_x)_{x\in X}$ in $S$ with $y_x=0$ for
$x\notin J$, such that for every $h\in\N$ there is $b_h$ with $y_{x_1}\cdots y_{x_n}\in I^hS$ whenever
$n\ge b_h$. Write $y_w=y_{x_1}\cdots y_{x_n}$ for a word $w=x_1\cdots x_n$ and $J^n$ for the words of
length $n$ on $J$. There are a ring homomorphism $\mathrm{ev}_y\colon\Ser RX\to S$ and such numbers
$b_h$ with $\mathrm{ev}_y(\cst r)=r1_S$, $\mathrm{ev}_y(X_x)=y_x$ ($X_x$ as in \cref{thm:E}) and
\[
\mathrm{ev}_y(f)-\textstyle\sum_{n<N}\sum_{w\in J^n}\cf wf\,y_w\in I^hS\qquad
(f\in\Ser RX,\ N\ge b_0+\dots+b_h).
\]
It is unchanged if $J$ is enlarged and depends only on $y$; for a homomorphism of $R$-algebras
$\varphi\colon S\to S'$ into a second such algebra and a family $y'$ as above with
$y'_x=\varphi(y_x)$, $\varphi\circ\mathrm{ev}_y=\mathrm{ev}_{y'}$.
\end{lemma}

\begin{proof}
Let $P_N(f)$ be the displayed sum, $t_n(f)$ its part of length $n$ and $B_h=b_0+\dots+b_h$. As
$P_{N'}(f)-P_N(f)\in I^hS$ for $B_h\le N\le N'$, the partial sums are Cauchy, and $\mathrm{ev}_y(f)$
is their limit, unique by separation. In $P_{2B_h}(fg)=\sum_{j<2B_h}t_j(f)P_{2B_h-j}(g)$ the cutoff
$2B_h-j$ is at least $B_h$ for $j<B_h$, while $t_j(f)\in I^hS$ for $j\ge B_h$, so each summand is
congruent to $t_j(f)\,\mathrm{ev}_y(g)$ modulo $I^hS$ and $\mathrm{ev}_y$ is multiplicative; the
remaining assertions hold for the partial sums and pass to the limit.
\end{proof}

\begin{lemma}\label{lem:augmentation}
Let $p$ be a prime, $k$ a commutative ring, $C$ a finite $p$-group and $g_1,\dots,g_n\in C$.
\begin{enumerate}[label=(\alph*)]
\item If $k$ has characteristic $p$ and $n\ge\card C$, then $([g_1]-1)\cdots([g_n]-1)=0$ in $k[C]$.
\item If $p^h=0$ in $k$ and $n\ge h\card C$, then $([g_1]-1)\cdots([g_n]-1)=0$.
\item Let $R$ be a commutative ring, complete and separated for an ideal $I\ni p1_R$, $G$ a pro-$p$
group and $g$ a convergent free basis of $G$ indexed by $X$. For every $U$, $R[Q_U]$ is complete and
separated for $I$, and $y_x=[g_xU]-1$ with $J=\{x:g_x\notin U\}$ satisfy the hypotheses of
\cref{lem:evaluation} with $b_h=hq_U$. The resulting $\Phi_U\colon\Ser RX\to R[Q_U]$ satisfy
$\Phi_U(\cst r)=r$, $\Phi_U(X_x)=[g_xU]-1$ and $\Phi_U(f)\mapsto\Phi_V(f)$ for $U\subseteq V$, so
that $\Phi(f)=(\Phi_U(f))_U$ is a ring homomorphism $\Phi\colon\Ser RX\to\cg RG$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induct on $\card C$, choosing for $C\ne1$ a central $z$ of order $p$. An element vanishing in
$k[C/\langle z\rangle]$ is a multiple of $[z]-1$, as $[sz^j]-[s]=[s]([z]-1)\sum_{i<j}[z]^i$. By
induction each block of $\card C/p$ factors is such a multiple, and as $[z]-1$ is central the product
is a multiple of $([z]-1)^p=[z^p]-1=0$. (b) If $p$ is a unit, $k=0$; otherwise (a) over $k/pk$ puts
the coefficients of each block of $\card C$ factors in $pk$, and $h$ blocks give coefficients in
$p^hk=0$. (c) Membership in $I^hR[Q_U]$ is coefficientwise; this gives completeness and, with (b)
over $R/I^h$, the bound $hq_U$, while $J$ is finite by convergence. Apply \cref{lem:evaluation}, with
$\varphi\colon R[Q_U]\to R[Q_V]$ for the compatibility.
\end{proof}

Throughout the rest of this section, $p$ is a prime, $G$ a pro-$p$ group with a convergent free basis
$g$ indexed by $X$, and $\Phi_U$, $\Phi$, $y_x=[g_xU]-1$ and $J_U=\{x:g_x\notin U\}$ are as in
\cref{lem:augmentation}(c), with $y_w$ as in \cref{lem:evaluation} and
$P_N(f)=\sum_{n<N}\sum_{w\in J_U^n}\cf wf\,y_w$.

\begin{lemma}\label{lem:detection}
Let $R$ be a commutative ring and $I$ an ideal with $p1_R\in I$ such that $R$ is complete and
separated in the $I$-adic topology. Every $\Phi_U$ is surjective. For all $h,n\in\N$ with $n\ge1$
and every finite $J\subseteq X$ there is $U$ such that every $f\in\Ser RX$ with $\Phi_U(f)=0$ has
$\cf wf\in I^h$ for every word $w$ on $J$ of length less than $n$.
\end{lemma}

\begin{proof}
The subgroup $C$ of $Q_U$ generated by the $g_xU$ is a finite $p$-group; the universal property of
$g$, transported to $C$ through a finite ordinal, and uniqueness for $Q_U$ give $C=Q_U$. As
$g_xU=\Phi_U(1+X_x)$, $c^{-1}=c^{\card{Q_U}-1}$ and $\Phi_U(\cst r)=r$, $\Phi_U$ is onto.

For $h=0$ the second assertion holds trivially, as $I^0=R$; let $h\ge1$. Let $T_B$ be the quotient of $\Ser BJ$ by the two-sided ideal of the series
vanishing on all words of length less than $n$. For $B=\Z/p^h$ it is finite; as $n\ge1$, elements of
constant coefficient $0$ are nilpotent, and $u\mapsto u-1$ maps the units of constant coefficient $1$
bijectively onto an additive group killed by $p^h$, so these units form a finite $p$-group $P$. The
universal property gives $\varphi\colon G\to P$ with open kernel $U$, sending $g_x$ to $1+X_x$ for
$x\in J$ and to $1$ otherwise. Composing with $T_{\Z/p^h}\to T_{R/I^h}$ and adding the central constants
$\cst{\bar r}$ gives a ring map $\psi\colon R[Q_U]\to T_{R/I^h}$ that kills $I^hR[Q_U]$ and sends $y_x$ to $\pi(X_x)$, where $\pi$ restricts to $J$, reduces modulo $I^h$ and
truncates. By \cref{lem:evaluation} with support $J_U\cup J$ and a cutoff $N\ge n$ beyond the level
$h$ cutoff, $\psi\Phi_U(f)$ is the image under $\pi$ of the polynomial
\[
\sum_{l<N}\sum_{w\in(J_U\cup J)^l}\cf wf\,X_w,
\]
$X_w$ the product of the letters of $w$. The terms with a letter outside $J$ vanish upon restriction
to $J$, and $X_w$ has coefficient $1$ at $w$ and $0$ elsewhere, so the image is $\pi(f)$. Hence
$\Phi_U(f)=0$ implies $\pi(f)=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:E}(1)]
For a word $w$, \cref{lem:detection} with $n=\card w+1$ and the letters of $w$ gives $U(h,w)$ such that
$\Phi_{U(h,w)}(f)=0$ implies $\cf wf\in I^h$; so $\Phi$ is injective by separation. Given
$a\in\cg RG$, choose $s_V$ with $\Phi_V(s_V)=a_V$ for every $V$. The detector property applies to
differences of lifts: for $V\subseteq U(h,w)$, compatibility gives $\Phi_{U(h,w)}(s_V-s_{U(h,w)})=0$, so
$\cf w{s_V}\equiv\cf w{s_{U(h,w)}}$ modulo $I^h$. Thus the residues modulo $I^h$ of the coefficients at $w$
of all lifts at refinements of $U(h,w)$ agree; intersecting two detectors, $(\cf
w{s_{U(h,w)}})_h$ is Cauchy, with a limit $L_w$; let $f=(L_w)_w$. For fixed $V$ and $h$
take $V'\subseteq V$ inside $U(h,w)$ for the finitely many words $w$ on $J_V$ below the level $h$
cutoff; then $\Phi_V(f)-a_V=\Phi_V(f-s_{V'})\in I^hR[Q_V]$, and separation gives $\Phi_V(f)=a_V$. Thus
$e=\Phi^{-1}$ is a ring isomorphism, and $\Phi(\cst s)=s1$, $\Phi(1+X_x)=[g_x]$.
\end{proof}

From now on $R$ is a Noetherian local ring, complete and separated for $\mm_R$, with $p1_R\in\mm_R$,
and $I=\mm_R$.

\begin{lemma}\label{lem:reduction}
Let $R$ be as above and $f\in\Ser RX$.
\begin{enumerate}[label=(\alph*)]
\item If $h,N\in\N$ and $N\ge hq_U$, every coefficient of $\Phi_U(f)-P_N(f)$ lies in $p^hR$.
\item If $\pi\colon R\to O$ is a homomorphism into a commutative ring with $\pi(p^h)=0$ and $N\ge hq_U$,
then $\pi_*\Phi_U(f)=\sum_{n<N}\sum_{w\in J_U^n}\pi(\cf wf)\,\bar y_w$, with $\bar y_x=[g_xU]-1\in O[Q_U]$.
\item If $O$ is a Noetherian local ring, complete and separated for $\mm_O$, with $p1_O\in\mm_O$, and
$\iota\colon R\to O$ is a homomorphism, then $\iota_*\Phi_U(f)=\Phi_U(\iota_*f)$, the right side over
$O$.
\item If in \textup{(c)} $R$ and $O$ are domains and $\iota$ is injective, then
$\rho_U(i\Phi(\iota_*F))=\rho_U(i\Phi F)$ for every matrix $F$ over $\Ser RX$, the left side over $O$.
\end{enumerate}
\end{lemma}

\begin{proof}
Over $R/p^hR$ products of $hq_U$ factors $y_x$ vanish by \cref{lem:augmentation}, so with
\cref{lem:evaluation} at level $j$ the coefficients of $\Phi_U(f)-P_N(f)$ lie in $\mm_R^j+p^hR$ for
every $j$, hence in $p^hR$ by the Krull intersection theorem in $R/p^hR$. This gives (a) and (b). For
(c) compare both sides by (b) modulo $\mm_O^h$ for every $h$ and use separation; (d) follows from
(c), as an injection of fraction fields preserves rank.
\end{proof}

For $R$ moreover a domain and $F$ a matrix over $\Ser RX$ let $\lambda_U(F)=\rho_U(i\Phi F)$. A matrix
$B\in\Mat{\End_D(V)}ac$ also denotes the map $V^c\to V^a$, $x\mapsto(\sum_jB_{ij}x_j)_i$.

\begin{lemma}\label{lem:test-lower}
Let $R$ be a domain as above, $k$ a field of characteristic $p$ and $\phi\colon R\to k$ a homomorphism.
\begin{enumerate}[label=(\alph*)]
\item Let $D$ be a division $k$-algebra, $V$ a finite-dimensional $D$-vector space, $n\in\N$, $J\subseteq
X$ finite and $\psi\colon\Ser kX\to\End_D(V)$ a ring homomorphism such that $\psi(\cst r)$ is
multiplication by $r$ for $r\in k$ and $\psi(f)=0$ whenever $\cf wf=0$ for all words $w$ on $J$ of
length less than $n$. Then eventually, for all $a,c$ and $F\in\Mat{\Ser RX}ac$,
$\dim_D\im\psi(\phi_*F)\le\lambda_U(F)\dim_DV$.
\item Let $m,q,n\in\N$, $J\subseteq X$ finite, $\psi\colon\Ser kX\to\Mat kmm$ a ring homomorphism with
$\psi(\cst s)=sI_m$ for $s\in k$ and the vanishing property of \textup{(a)}, $F\in\Mat{\Ser RX}ac$, and
$i,j$ maps from $\nset q$ to the row and column indices of $Y=\blk_\psi(\phi_*F)$ such that
$(Y_{i(s),j(t)})_{s,t<q}$ has nonzero determinant. Then eventually $q\le\lambda_U(F)\,m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:detection} over $k$ with $I=0$, $h=1$ and cutoff $n+1$, and surjectivity,
$\psi=\theta\Phi_W$ for one $W$ and a ring map $\theta$ on $k[Q_W]$ preserving scalars; \cref{lem:reduction}(b)
identifies $\phi$ applied to $(\Phi F)_W$ with $\Phi_W(\phi_*F)$. Apply \cref{prop:model} at $W$ and
\cref{prop:monotone} for $U\subseteq W$. (b) After regrouping coordinates, $Y$ is the matrix of the map
of (a) for $D=k$ and $V=k^m$, so $q\le\rank Y\le\lambda_U(F)\,m$ eventually.
\end{proof}

\section{Free kernels and the section variable}\label{sec:direct}


This section proves the direct case of \cref{thm:B} (\cref{prop:direct}): if a pro-$p$ group $G$ has a
continuous epimorphism onto $\Zp$ whose kernel has a convergent free basis of any cardinality, the inner
rank of a matrix over $\cg kG$ is the supremum of its integral ranks. With a section $t$ and $z=[t(1)]-1$,
a relation at a finite quotient has the form $bz^e$. At a finite quotient the section variable is
nilpotent, so a relation for $bz^e$ does not imply a relation for $b$. We recover the required
estimates for $b$ by using a longer cyclic quotient: Fox derivatives along the free kernel
(\cref{prop:fox,lem:fox-powers}), an induced cocycle estimate (\cref{lem:cocycle}) and the cyclic layers
of $z$ (\cref{lem:cyclic-layer}) remove $z^e$ (\cref{prop:section-removal}), and limits of families
turn approximate relations into exact ones.

\subsection{A section and its Fox derivatives}

\Cref{def:completed} applies verbatim to groups with a topology. For a commutative ring $R$ and such a
group $G$, an $R$-linear map $F\colon\cg RG\to\cg RG$ is \emph{quotient
continuous} if for every $U$ there is $V$ such that $(Fa)_U$ depends only on $a_V$.

\begin{lemma}\label{lem:section}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be a compact Hausdorff pro-$p$ group, $f\colon G\to\Zp$ a continuous homomorphism and
$g\in G$ with $f(g)=1$. There is a continuous homomorphism $t\colon\Zp\to G$ with $f(t(a))=a$ for all
$a\in\Zp$ and $t(1)=g$.
\item Let $G$ be a compact Hausdorff pro-$p$ group. Every subgroup $H$ of $G$ that is compact in the
subspace topology is a pro-$p$ group. For every group $G$ with a topology, subgroup $H$ with the subspace
topology and commutative ring $R$ there is an $R$-algebra homomorphism $\iota\colon\cg RH\to\cg RG$ with
$\iota[h]=[h]$ for all $h\in H$.
\item Let $G$ be a group with a topology and $R$ a commutative ring. Left and right multiplication by a fixed
element, and sums and composites of quotient continuous maps, are quotient continuous; two quotient
continuous $R$-linear maps that agree on every $[g]$ are equal. If $\varphi\colon G\to\cg RG$ is such
that for every $U$ there is $V$ with $\varphi(g)_U=\varphi(h)_U$ whenever $gV=hV$, there is a quotient
continuous $R$-linear map $F$ with $F[g]=\varphi(g)$ for all $g\in G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $H=\overline{\langle g\rangle}$; $f(H)$ is compact and contains $\Z$, so $f|_H$ is onto. If
$x\in H\setminus U$, $f(x)=0$ and $q_U=p^n$, continuity gives $g^j\in xU$ with $p^n\mid j$, so $g^j\in U$
and $x\in U$; hence $f|_H$ is a homeomorphism onto $\Zp$, with inverse $t$. (b) Open normal subgroups of $H$
contain some $H\cap U$, and $H/(H\cap U)$ embeds into $Q_U$; $\iota$ pushes coordinates forward. (c) Define
$F$ at $U$ on the group basis of $R[Q_V]$; every element agrees at $V$ with a combination of group elements.
\end{proof}

In \cref{prop:fox,lem:fox-powers,prop:section-removal}, $p$ is a prime, $R$ is a commutative ring with $p1_R=0$, $G$ is a
compact Hausdorff pro-$p$ group, $Q$ is a group, $f\colon G\to Q$ and $t\colon Q\to G$ are homomorphisms
with $f\circ t=\mathrm{id}$, the kernel $N=\ker f$ is compact, and
$(b_x)_{x\in X}$ is a convergent free basis of $N$. Put $n(h)=t(f(h))^{-1}h\in N$ and $u_x=[b_x]-1$. A
\emph{Fox system} for these data is a family of quotient continuous $R$-linear maps
$P,D_x\colon\cg RG\to\cg RG$ ($x\in X$) with $P[h]=[t(f(h))]$ and $D_x[h]=[t(f(h))]\,\partial_x(n(h))$
for all $h\in G$, where $\partial_x$ is the map obtained from the right quotient in the Magnus
expansion, as constructed in the proof of \cref{prop:fox}(a).

\begin{proposition}\label{prop:fox}
Under these assumptions:
\begin{enumerate}[label=(\alph*)]
\item for each $x\in X$ there is $\partial_x\colon N\to\cg RG$ with $\partial_x(mn)=\partial_x(m)+[m]\partial_x(n)$,
$\partial_x(b_y)=\delta_{xy}$, and for every $U$ some $W\subseteq U$ with
$\partial_x(m)_U=\partial_x(n)_U$ whenever $mW=nW$; and for every $U$ and finite $J\subseteq X$ containing
all $x$ with $b_x\notin U$, $[n]_U=\bigl(1+\sum_{x\in J}\partial_x(n)u_x\bigr)_U$ for $n\in N$;
\item if $t\circ f$ is continuous, a Fox system exists; every Fox system satisfies, for all $a,c\in\cg RG$ and $x,y\in X$,
\begin{gather*}
P(P(a))=P(a),\quad P(ac)=P(a)P(c),\quad P(1)=1,\\
D_x(ac)=D_x(aP(c))+aD_x(c),\quad D_x(P(a))=0,\quad D_x(au_y)=\delta_{xy}a,
\end{gather*}
and $a_U=\bigl(P(a)+\sum_{x\in J}D_x(a)u_x\bigr)_U$ for $U$ and $J$ as in \textup{(a)}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{lem:section}(b) $N$ is pro-$p$, and \cref{thm:E}(1) for $N$ with the ideal $0$ gives
$e_N=\Phi^{-1}\colon\cg RN\to\Ser RX$ (proof of \cref{thm:E}(1)) with $e_N[b_x]=1+X_x$; put $\mu(n)=e_N[n]$, a multiplicative map whose
constant coefficient is $1$. For a series $F$ let $F/x$ be its right quotient,
$\cf w{(F/x)}=\cf{wx}F$; cutting words at their last letter gives
$(FF')/x=(F/x)\,\cf\varnothing{F'}+F\,(F'/x)$ and $(1+X_y)/x=\delta_{xy}$. Put
$\partial_x(n)=\iota\,e_N^{-1}(\mu(n)/x)$ with $\iota$ of \cref{lem:section}(b). The first two
identities follow. The $U$-coordinate of $\partial_x(n)$ is the image of $\Phi_{N\cap U}(\mu(n)/x)$,
with $\Phi$ the substitution of \cref{lem:augmentation}; since $\Phi_{N\cap U}$ sends $X_y$ to $0$ for
$y\notin J$, the identity $F=\cf\varnothing F+\sum_{x\in J}(F/x)X_x$ on words over $J$ gives the
expansion of $[n]_U$. By \cref{lem:augmentation} this coordinate involves only finitely many coefficients
$\cf{wx}{\mu(n)}$, which by \cref{lem:detection} are constant on the cosets of some $N\cap W$,
$W\subseteq U$.

(b) Apply \cref{lem:section}(c) to $\varphi(h)=[t(f(h))]$ with $V=U\cap(t\circ f)^{-1}(U)$, and to
$\varphi(h)=[t(f(h))]\partial_x(n(h))$ with $V=W\cap(t\circ f)^{-1}(W)$, $W$ from (a): if $hV=h'V$, then
$t(f(h))\equiv t(f(h'))$ and $n(h)\equiv n(h')$ modulo $W$. Both sides of each identity are quotient
continuous in each variable, so by \cref{lem:section}(c) it suffices to take $a=[h]$, $c=[h']$; then
idempotence and multiplicativity of $P$ follow from $f\circ t=\mathrm{id}$ and $t\circ f$ being a
homomorphism. Since $n(hm)=n(h)m$ for $m\in N$, part (a) gives $D_x[hm]=D_x[h]+[h]\partial_x(m)$; with
$hh'=h\,t(f(h'))\,n(h')$ this yields $D_x([h][h'])=D_x([h]P[h'])+[h]D_x[h']$. The product law at $a=1$
and idempotence give $D_x(P(a))=D_x(P(a))+D_x(P(a))$. As $b_y\in N$, $P(u_y)=0$, so
$D_x(au_y)=aD_x(u_y)=a\,\partial_x(b_y)=\delta_{xy}a$. Finally $[h]=[t(f(h))][n(h)]$ and the expansion
of $[n(h)]$ in (a) give the expansion of $a_U$.
\end{proof}

Write $[M\,|\,y]$ for the matrix obtained from $M\in\Mat{\cg RG}ac$ by adjoining a column
$y\in\cg RG^a$, and $D_x(y)$, $P(y)$ for the entrywise images. A \emph{section quotient} at
$W$ is an endomorphism $\pi_W$ of $Q_W$ with $\pi_W(hW)=t(f(h))W$ for all $h\in G$.

\begin{lemma}\label{lem:fox-powers}
Assume moreover that $R=k$ is a field of characteristic $p$, and let $(P,D)$ be a Fox system.
\begin{enumerate}[label=(\alph*)]
\item For every $U$ and finite $J\subseteq X$ there is $n_*\in\N$ such that for every $V$ with
$N\cap V=N\cap U$, all $x\in J$, $j\in Q$, $m\in\N$ and $a\in\cg kG$, with $z_j=[t(j)]-1$,
\[
D_x\bigl(az_j^{p^{n_*}m}\bigr)_V=\bigl(D_x(a)\,z_j^{p^{n_*}m}\bigr)_V .
\]
\item Let $Q=\Zp$, $t$ continuous and $g=t(1)$. The image of every section quotient $\pi_W$ is the
cyclic group generated by $gW$.
\item Let $Q=\Zp$, $t$ and $t\circ f$ continuous and $g=t(1)$. For every $V$, finite $J\subseteq X$ and $n_0\in\N$
there are $n\ge n_0$ and $B\subseteq V$ such that for every $m_0$ there are $m\ge m_0$,
$W\subseteq U\subseteq B$ and a section quotient $\pi_W$ with the following properties: $\pi_W(Q_W)$ has
$p^{n+m}$ elements; $N\cap U=N\cap V$; $a_W=c_W$ implies $D_x(a)_U=D_x(c)_U$ for $x\in J$;
$q_U=p^mq_B$; and the kernel of $Q_U\to Q_B$ is generated by $\tau=g^{p^n}U$, which is central in
$Q_U$ with $\tau^{p^m}=1$.
\item If $t\circ f$ is continuous, then for every open normal subgroup $K$ of $G$ there is a section
quotient at $W=K\cap(t\circ f)^{-1}(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the proof of \cref{prop:fox}(a), $\partial_x(n)_V$ is the image in $k[Q_V]$ of $\Phi_{N\cap V}(\mu(n)/x)$,
which depends on $V$ only through $N\cap V$; so \cref{lem:detection} and induction on $J$ give $W\subseteq U$
with $\partial_x(m)_V=\partial_x(n)_V$ for all $x\in J$, all $V$ with $N\cap V=N\cap U$ and all $m,n\in N$
with $mW=nW$, in particular for $m=s^{-1}ns$, $s\in W$. Let $q_W=p^{n_*}$ and $s=t(j^{p^{n_*}})=t(j)^{p^{n_*}}\in W$. Commutators
of $s$ with $m\in N$ lie in $N\cap U=N\cap V$, so the images of $N$ and $s$ commute in $Q_V$. Since $n(hs)=s^{-1}n(h)s$,
\[
D_x([h][s])_V=[t(f(h))s]_V\,\partial_x(s^{-1}n(h)s)_V=[t(f(h))]_V\,\partial_x(n(h))_V\,[s]_V
=(D_x[h]\,[s])_V,
\]
so by quotient continuity $D_x(a[s])_V=(D_x(a)[s])_V$. In characteristic $p$,
$z_j^{p^{n_*}}=[s]-1$, and induction on $m$ gives the claim.

(b) For $a\in\Zp$ choose $j\in\Z$ close to $a$; by continuity of $t$, $t(a)W=t(j)W=g^jW$. Conversely
$\pi_W(gW)=gW$ because $f(g)=1$.

(c) By the argument of (a) with $V$ in place of $U$, and \cref{lem:section}(c), there is $L_0\subseteq V$ such that
for $K\subseteq L_0$, $W=K\cap(t\circ f)^{-1}(K)$ and $U=V\cap(t\circ f)^{-1}(K)$, $a_W=c_W$ implies
$D_x(a)_U=D_x(c)_U$ for $x\in J$, since then $t(f(h))\equiv t(f(h'))$ modulo $U$ and $n(h)\equiv n(h')$
modulo $K$. As $f(g^{p^m})=p^m\neq0$, the orders of $g$ in the quotients are unbounded; take
$L\subseteq L_0$ with $gL$ of order $p^n$, $n\ge n_0$, put $B=V\cap(t\circ f)^{-1}(L)$, and for $m_0$ take
$K\subseteq L$ with $gK$ of order $p^{n+m}$, $m\ge m_0$. Then $N\cap U=N\cap V$, and $t(a)\in U$ if and only
if $t(a)\in K$, so $g$ has order $p^{n+m}$ modulo $U$ and modulo $W$, and (b) gives
$\card{\pi_W(Q_W)}=p^{n+m}$ for the section quotient $\pi_W$ of (d). For $h\in B$, $hU=t(f(h))U=g^jU$ by (b), with $p^n\mid j$ as $t(f(h))\in L$, and
$g^{p^n}\in B$; so the kernel of $Q_U\to Q_B$ is $\langle\tau\rangle$, of order $p^m$, and $q_U=p^mq_B$.
Elements of $V$ are central modulo $U$, since their commutators lie in $V$ and have trivial image under
$t\circ f$.

(d) As $f\circ t$ is the identity, the continuous endomorphism $t\circ f$ maps the open normal subgroup
$W=K\cap(t\circ f)^{-1}(K)$ into itself and so induces $\pi_W$.
\end{proof}

\subsection{Removing a power of the section variable}

For a field $k$, a finite group $F$, a representation $\rho$ of $F$ on a $k$-vector space $V$ and
$A\in\Mat{k[F]}ab$, let $A_\rho\colon V^b\to V^a$ be $(A_\rho v)_i=\sum_j\sum_{h\in F}\cf h{A_{ij}}\rho(h)v_j$.
For a homomorphism $\pi\colon F\to Q$ to a finite group, $F$ acts on $k^Q$ by translation,
$(h\varphi)(j)=\varphi(\pi(h)^{-1}j)$, and $A_\pi$ denotes the corresponding map on $(k^Q)^b$.

\begin{lemma}\label{lem:cocycle}
Let $p$ be a prime, $k$ a field of characteristic $p$, $F_0$ a finite $p$-group, $\pi\colon F_0\to Q'$ a homomorphism
to a finite group, $\rho$ a representation of $F_0$ on a finite-dimensional $k$-vector space $V'$, $E$ a
$k$-vector space and $e\mapsto c_e$ a linear map from $E$ to the functions $F_0\times Q'\to V'$ with
\[
c_e(hh',j)=c_e(h,\pi(h')j)+\rho(h)c_e(h',j)\qquad(e\in E,\ h,h'\in F_0,\ j\in Q').
\]
Let $A\in\Mat{k[F_0]}ab$, $D'$ a finite-dimensional $k$-vector space and $P_0\colon D'\to(k^{Q'})^b$
linear, and for $e\in E$ and $d\in D'$ let $T(e,d)\in V'^a$ be given by
\[
T(e,d)_i=\sum_{\nu<b}\sum_{h\in F_0}\cf h{A_{i\nu}}\sum_{j\in Q'}(P_0d)_\nu(j)\,c_e(h,j).
\]
Write $w=\rank\reg A$, $o=\card{F_0}$, $q=\card{Q'}$, $l'=\dim D'$, $v=\dim V'$, $Y=\im A_\rho$,
$\beta=\dim Y$, and $\delta(d)$ for the dimension of the image of $E\to V'^a/Y$, $e\mapsto T(e,d)+Y$. If
$wq<ol'$, there is $d\neq0$ in $D'$ with $A_\pi P_0d=0$ and
\[
(ol'-wq)\,\delta(d)\le(wv-o\beta)\,l'.
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} Let $s\in\N$ with $w(v+sq)<o(\beta+sl')$; we show that some $d\neq0$ has $A_\pi P_0d=0$
and $\delta(d)\le l'^2+sl'$. For $e_1,\dots,e_s\in E$ the formula
\[
h\cdot(v',\varphi)=\Bigl(\rho(h)v'+\sum_{i\le s}\sum_{j\in Q'}\varphi_i(j)\,c_{e_i}(h,j),\
\bigl(\varphi_i(\pi(h)^{-1}\,\cdot\,)\bigr)_{i\le s}\Bigr)
\]
defines a representation of $F_0$ on $V'\oplus(k^{Q'})^s$, by the cocycle identity. By
\cref{prop:model} the image of $A$ in this representation has dimension at most $w(v+sq)/o$, and it
contains $\bigl(y+\sum_iT(e_i,d_i),(A_\pi P_0d_i)_i\bigr)$ for all $y\in Y$ and $d_i\in D'$. If every
$d\neq0$ in $\ker A_\pi P_0$ had $\delta(d)>l'^2+sl'$, \cref{lem:separating} would give
$e_1,\dots,e_s$ for which $\sum_iT(e_i,d_i)\in Y$ with all $d_i\in\ker A_\pi P_0$ forces all $d_i=0$; then
$(y,(d_i)_i)\mapsto\bigl(y+\sum_iT(e_i,d_i),(A_\pi P_0d_i)_i\bigr)$ would embed $Y\oplus D'^s$ in that
image, so $\beta+sl'\le w(v+sq)/o$, a contradiction.

\emph{Step 2.} Let $n,m\in\N$ with $w(nv+mq)<o(n\beta+ml')$, and put $s_0=l'^2+1$. Replace $\rho$ by the
direct sum of $s_0n$ copies of $\rho$ on $V'^{s_0n}$ and the parameter space $E$ by $E^{s_0n}$, acting
coordinatewise, with $(e_i)_i\mapsto(c_{e_i})_i$. The image of $A$ in this representation has dimension
at least $s_0n\beta$, and for every $d$ the dimension corresponding to $\delta(d)$ is at least
$s_0n\,\delta(d)$. Hence the hypothesis of Step 1 holds for the new data with $s=s_0m$, and Step 1 gives
$d\neq0$ with $A_\pi P_0d=0$ and $s_0n\,\delta(d)\le l'^2+s_0ml'$; as $s_0>l'^2$, this gives
$n\,\delta(d)\le ml'$.

\emph{Step 3.} Put $x_0=ol'-wq>0$, $y_0=wv-o\beta$, $n=(l'+1)x_0$ and $m=(l'+1)y_0+1$. Then
$ny_0<mx_0$, which gives $w(nv+mq)<o(n\beta+ml')$, and Step 2 gives $d\neq0$ with $A_\pi P_0d=0$ and
\[
(l'+1)\,x_0\,\delta(d)\le\bigl((l'+1)y_0+1\bigr)\,l' .
\]
If $x_0\delta(d)\ge y_0l'+1$, the left side would be at least $(l'+1)y_0l'+l'+1$, more than the right
side; hence $x_0\delta(d)\le y_0l'$.
\end{proof}

\begin{lemma}\label{lem:cyclic-layer}
Let $p$ be a prime, $k$ a field of characteristic $p$, $f\colon C\to H$ a surjective homomorphism of finite groups and
$g\in C$ with $\ker f\subseteq\langle g\rangle$, $g^{p^m}=1$ and $\card C=p^m\card H$. Let
$a,s',n'\in\N$ with $s'+n'+1=p^m$, and let $X',Y'',W'\subseteq k[C]^a$ be subspaces such that
$X'\subseteq W'$, $W'$ is stable under right multiplication of the entries by every element of $k[C]$,
and $Y''([g]-1)^{s'}\subseteq W'$. Then, bars denoting images in $k[H]^a$ under $f$ applied to the
entries,
\[
(n'+1)\dim\bar Y''+s'\dim\bar X'\le\dim W'.
\]
\end{lemma}

\begin{proof}
Let $Z$ be right multiplication of the entries by $[g]-1$. In characteristic $p$,
$([g]-1)^{p^m}=[g^{p^m}]-1=0$, so $Z^{p^m}=0$. The kernel of the projection $k[C]^a\to k[H]^a$ is
$\im Z$: if $c,c'\in C$ have $f(c)=f(c')$, then $c=c'g^i$ for some $i$ and $[c]-[c']$ is a right
multiple of $[g^i]-1$, hence of $[g]-1$. So $k[C]^a/\im Z\cong k[H]^a$, of dimension $a\card H$. For each
$j<p^m$, $Z^j$ induces a surjection of $k[C]^a/\im Z$ onto $\im Z^j/\im Z^{j+1}$; the dimensions of these
$p^m$ quotients add up to $a\card C=p^ma\card H$, so every surjection is an isomorphism, and for every
subspace $S$ the image of $Z^jS$ in $\im Z^j/\im Z^{j+1}$ has dimension $\dim\bar S$. Put
$W'_j=W'\cap\im Z^j$; then $\dim W'=\sum_{j<p^m}\dim W'_j/W'_{j+1}$, and $W'_j/W'_{j+1}$ embeds in
$\im Z^j/\im Z^{j+1}$. Its image contains that of $Z^jX'\subseteq W'$ for $j<s'$, by right stability,
and that of $Z^jY''=Z^{j-s'}(Z^{s'}Y'')\subseteq W'$ for $s'\le j<p^m$. Summing over $j$ gives the
inequality.
\end{proof}

\begin{proposition}\label{prop:section-removal}
Assume the data fixed before \cref{prop:fox}, with $Q=\Zp$, $R=k$ a field of characteristic $p$ and $t$ and $t\circ f$ continuous; let
$(P,D)$ be a Fox system, $g=t(1)$ and $z=[g]-1$. Let $V$ be an open normal subgroup, $a,c,l\in\N$,
$M\in\Mat{\cg kG}ac$, $L\colon k^l\to k^c$ linear, $J\subseteq X$ finite and $r\in\RR$ with $0\le r<l$,
$\rho_U(iM)\le r$ for every $U$, and for every $\eta>0$ some $U$ with $r-\eta\le\rho_U(iM)$. For every
$\varepsilon>0$ there are $k_0\in\N$ and $w_0,\dots,w_{k_0}\in k^l$ with $w_0\neq0$ such that the column
$y=Mb$, $b=\sum_{m=0}^{k_0}L(w_m)z^m$, satisfies $P(y)_V=0$ and
$\rho_V\bigl(i[M\,|\,D_x(y)]\bigr)\le r+\varepsilon$ for every $x\in J$.
\end{proposition}

\begin{proof}
\emph{Step 1 (induced cocycles).} Let $W\subseteq U$, $\pi_W$ a section quotient with image $Q'$,
$\lambda\colon Q'\to\Zp$ with $t(\lambda(j))W=j$, $P_0\colon E'\to(k^{Q'})^c$ linear on a
finite-dimensional $E'$, and $J$ finite with $D_x(a)_U=D_x(c)_U$ whenever $a_W=c_W$, $x\in J$. Let $Q_W$
act on $k[Q_U]$ by left multiplication, $Y'$ be the image of $M_W$ on $k[Q_U]^c$, $w=\rank\reg(M_W)$,
$o=q_W$ and $q=\card{Q'}$. If $wq<o\dim E'$, there are $e\neq0$ with $(M_W)_{\pi_W}P_0e=0$ and a subspace
$T\subseteq k[Q_U]^a/Y'$ with $(o\dim E'-wq)\dim T\le(wq_U-o\dim Y')\dim E'$ containing the class of
$(D_x(y_iu)_Uv)_i$, $y_i=\sum_jM_{ij}\sum_{j'\in Q'}(P_0e)_j(j')[t(\lambda(j'))]$, for all $x\in J$,
$u=P(u)$ and $v\in k[Q_U]$. Apply \cref{lem:cocycle} with $F_0=Q_W$, $\rho$ the left multiplication on
$V'=k[Q_U]$, $A=M_W$, $D'=E'$ and $E$ the space of cocycles $\xi\colon\ker\pi_W\to k[Q_U]$,
$\xi(mm')=\xi(m)+m\xi(m')$, each inducing
\[
c_\xi(h,j)=j_h\,\xi(j_h^{-1}hj),\qquad j_h=\pi_W(h)j .
\]
By \cref{prop:fox}(b), $d(h)=D_x([\hat h]u)_U$, for any lift $\hat h$ of $h\in Q_W$, is well defined and
satisfies $d(hh')=d(h\pi_W(h'))+h\,d(h')$, and $d$ vanishes on $Q'$ as $D_x\circ P=0$. On $\ker\pi_W$, put
$\xi_v(m)=d(m)v$. The identity for $d$, together with $d|_{Q'}=0$, makes this a cocycle. Writing
$hj=j_h(j_h^{-1}hj)$ gives $c_{\xi_v}(h,j)=d(hj)v$. Linearity and the factorization of $D_x(\,\cdot\,)_U$
through $W$ now identify $T(\xi_v,e)$ with the class of the asserted column.

\emph{Step 2 (choice of levels).} Choose $a_0$ with $p^{a_0}>l/(l-r)$ and put $\gamma=p^{-a_0}$,
$\alpha=(1-\gamma)l>r$, $C_0=(\alpha/(\alpha-r)+1)/\gamma$ and $\eta=\varepsilon/C_0$. For $m\ge a_0$ the
numbers $s=(p^{a_0}-1)p^{m-a_0}$ and $i_0=p^{m-a_0}-1$ satisfy $s+i_0+1=p^m$, $p^nsl=p^{n+m}\alpha$ for
every $n$, and $i_0+1=\gamma p^m$. Take $V'$ with $\rho_{V'}(iM)\ge r-\eta$; let $q_V=p^{n_0}$. Let
$n_*$ be given by \cref{lem:fox-powers}(a) for $V\cap V'$ and $J$, and apply \cref{lem:fox-powers}(c) to
$V\cap V'$, $J$ and $\max(n_0,n_*)$, obtaining $n$, $B$, and for $m_0=a_0$ also $m$, $W\subseteq U$,
$\pi_W$ and $\tau$. Put $\nu=p^ns$, $q=p^{n+m}$, $o=q_W$, $u=q_U$, $B_0=q_B$, and let $r_W,d_U,b_B$ be the
ranks of $\reg(M_W),\reg(M_U),\reg(M_B)$. By \cref{prop:monotone},
$r-\eta\le b_B/B_0\le d_U/u\le r_W/o\le r$, so $r_Wq<o\nu l$ as $\nu l=q\alpha$ and $\alpha>r$.

Apply Step 1 with $E'=(k^l)^\nu$ and $P_0(d)$ the coefficient vector in $k[Q']^c$ of
$\sum_{j<\nu}L(d_j)(gW-1)^j$. It gives $d\neq0$ with $(M_W)_{\pi_W}P_0d=0$ and $T$ with $\dim T=\delta$ and
\[
(o\nu l-r_Wq)\,\delta\le(r_Wu-od_U)\,\nu l .
\]
Let $e$ count the initial zero coefficients of $d$ and $w_m=d_{e+m}$, so that $w_0\neq0$, $k_0+1+e=\nu$ and
$\sum_jL(d_j)z^j=bz^e$; the column $y'$ of Step 1 agrees with $yz^e$ modulo $W$. Take
$u'=z^{p^ns-e}$, with $P(u')=u'$ as $P(z)=z$. Since $N\cap U=N\cap(V\cap V')$ and $n\ge n_*$,
\cref{lem:fox-powers}(a) and characteristic $p$ give
\[
D_x(y'u')_U=\bigl(D_x(y)\,z^{p^ns}\bigr)_U=D_x(y)_U\,(\tau-1)^s .
\]
Fix $x\in J$; the same $d$ and the same subspace $T$ serve for every $x\in J$. Let $X'=\{(M_U)v\}$ be the
column space of $M_U$, so $\dim X'=d_U$ and $X'$ is the space $Y'$ of Step 1; by Step 1 the classes of
$D_x(y)_U(\tau-1)^sv$, $v\in k[Q_U]$, modulo $X'$ lie in $T$. Put
\[
Y''=X'+D_x(y)_U\,k[Q_U],\qquad W'=X'+Y''(\tau-1)^s .
\]
As $\tau$ is central, $W'$ is stable under right multiplication, $Y''(\tau-1)^s\subseteq W'$, and
$W'/X'$ is spanned by classes in $T$, so $\dim W'\le\delta+d_U$. \Cref{lem:cyclic-layer} for
$Q_U\to Q_B$, the element $\tau$, $s'=s$ and $n'=i_0$ gives
\[
(i_0+1)\,y_B+s\,b_B\le\delta+d_U ,
\]
where $y_B$ is the rank of $\reg([M\,|\,D_x(y)]_B)$, since the images of the column spaces at $U$ are the
column spaces at $B$.

Now $o\nu l-r_Wq\ge oq(\alpha-r)$ and $r_Wu-od_U\le o\eta u$, so the inequality for $\delta$ above gives
\[
\delta\le\frac{\alpha}{\alpha-r}\,\eta u .
\]
With $d_U\le ru$, $b_B\ge(r-\eta)B_0$ and $u=(s+i_0+1)B_0$, the layer inequality gives
\[
(i_0+1)(y_B-rB_0)\le\delta+d_U-sb_B-(i_0+1)rB_0\le\Bigl(\frac\alpha{\alpha-r}+1\Bigr)\eta u ,
\]
and division by $i_0+1=\gamma u/B_0$ gives $y_B/B_0\le r+C_0\eta=r+\varepsilon$. By \cref{prop:monotone},
$\rho_V(i[M\,|\,D_x(y)])\le y_B/B_0$.

\emph{Step 3 (section vanishing).} Let $\sigma\colon\cg kG\to k[Q']$ be evaluation at $W$ followed by
$\pi_W$. The relation $(M_W)_{\pi_W}P_0d=0$ says $\sigma(y')=\sigma(y)(gW-1)^e=0$. In $k[Q']$, cyclic of
order $q$ generated by $gW$ by \cref{lem:fox-powers}(b), the powers $(gW-1)^j$, $j<q$, form a basis by a
triangular change from the group basis and $(gW-1)^q=0$; hence $\sigma(y)$ is a multiple of
$(gW-1)^{p^{n_0}}$, because $e+p^{n_0}\le\nu+p^n\le q$. Since $P(y)_W$ is the image of $\sigma(y)$ under
$k[Q']\subseteq k[Q_W]$, and $(gV-1)^{p^{n_0}}=g^{p^{n_0}}V-1=0$, we get $P(y)_V=0$.
\end{proof}

\subsection{Exact relations over a field}

\begin{proposition}\label{prop:direct}
Let $p$ be a prime, $G$ a compact Hausdorff pro-$p$ group, $f\colon G\to\Zp$ a continuous surjective
homomorphism, $(b_x)_{x\in X}$ a convergent free basis of $\ker f$ indexed by a set $X$, and $k$ a field
of characteristic $p$. Then $\irk_{\cg kG}M=\sup_U\rho_U(iM)$ for all $a,c$ and every
$M\in\Mat{\cg kG}ac$; $\Hyp(G,k)$ holds; and $\cg kG$ is a Sylvester domain such that for all $a,c$ and
every $A\in\Mat{\cg kG}ac$, $\rho_U(iA)\to\irk_{\cg kG}A$ along the net and $\rho_U(iA)\le\irk_{\cg kG}A$
for every $U$.
\end{proposition}

\begin{proof}
Fix $M$; $r=\sup_U\rho_U(iM)\in[0,\irk M]$ by \cref{lem:facts}(b), as $i$ maps factorizations. Let $P_M$ be the set of columns $y$ with $\rho_U(i[M\,|\,y])\le r$ for all $U$, the
\emph{augmentation span} the $k$-span of the $y([h]-1)$ with $y\in P_M$, $h\in G$, and $K_M$ the set of
columns whose evaluation at each $U$ is that of an element of the augmentation span. For a filter on a set
$I$ let $Z\subseteq k^I$ be the subspace of eventually zero families. A family outside $Z$ can be
separated from $Z$ by a linear form $\varphi$ on $k^I$ vanishing on $Z$, by choosing a basis of $k^I/Z$.
For a finite-dimensional space $W'$ and a family $(w_i)_{i\in I}$ in $W'$ there is a unique $v\in W'$ with
$\lambda(v)=\varphi((\lambda(w_i))_i)$ for every linear form $\lambda$ on $W'$; it does not depend on a
choice of basis of $W'$, the construction commutes with linear maps, and if the family is eventually
contained in a subspace $L\subseteq W'$, then $v\in L$, by applying the linear forms vanishing on $L$. The
\emph{limit} of $(a_i)_{i\in I}$ in $\cg kG$ is the element whose evaluation at $U$ is this vector for
$w_i=(a_i)_U$; limits are linear, commute with quotient continuous maps and vanish on families eventually
zero at each $U$. Choose $g$ with
$f(g)=1$, $z=[g]-1$, a section $t$ through $g$ (\cref{lem:section}(a)) and a Fox system
(\cref{prop:fox}(b)); $\ker f$ is closed, hence compact.

\emph{Step 1 (projected augmentation span).} $P_M$ contains the columns of $M$ and is stable under right
multiplication; adjoining $y_1,\dots,y_l\in P_M$ to $M$ gives $M'$ with $\rho_U(iM')\le r$; and if $r<l$,
some $d\in k^l\setminus\{0\}$ has $\sum_jd_jy_j\in K_M$. At $U$ the column space of $[M\,|\,y]$ is that of
$M$ plus the right span of $y_U$. If $\rho_U(iM')=r+(l+1)\varepsilon$ with $\varepsilon>0$, take $V=U\cap U'$
with $\rho_{U'}(iM)\ge r-\varepsilon$; each $y_j$ adds at most $\varepsilon q_V$ at $V$, and
\cref{prop:monotone} gives $\rho_U(iM')\le r+l\varepsilon$. For the relation let $I$ consist of the triples
$(J,V,n)$ with $J\subseteq X$ finite, directed by inclusion, reverse inclusion and size, and apply
\cref{prop:section-removal} (note $\rho_U(iM')\ge\rho_U(iM)$) to $M'$, the inclusion $L$ of the last $l$ coordinates, $J$, $V$ and
$\varepsilon=1/(n+1)$. This gives $v_i=M'b_i$ with $d_i=w^{(i)}_0\neq0$ and $v_i-\sum_jd_{ij}y_j$ in the
augmentation span, as $y_jz^m=(y_jz^{m-1})([g]-1)$. Choose $j$ with $(d_{ij})_i$ not eventually zero,
$\varphi$ with $\varphi((d_{ij})_i)\neq0$, $c_j=\varphi((d_{ij})_i)$ and $\bar v$ the limit of $(v_i)$.
Then $\bar v-\sum_jc_jy_j\in K_M$, and $P(\bar v)=0$ as $P(v_i)_U=0$ once $V_i\subseteq U$. If $\rho_V(i[M\,|\,D_x(\bar v)])=r+(2\delta+1)\eta'$ with
$\eta'>0$ and $\delta=\dim k[Q_V]^a$, let $U=V\cap U'$ with $\rho_{U'}(iM)\ge r-\eta'$. Eventually
$\rho_U(i[M\,|\,D_x(v_i)])\le r+\eta'$, and as $D_x(\bar v)_V$ is the limit of the $D_x(v_i)_V$, it lies in
the span of the evaluations at $V$ of the columns $D_x(v_i)$ of such a tail, so it is a combination of the
evaluations at $V$ of at most $\delta$ columns from the tail on which the asserted inequality at $U$ holds; the same combination $z'$ has $z'_V=D_x(\bar v)_V$ and
$\rho_U(i[M\,|\,z'])\le\rho_U(iM)+2\delta\eta'$, as $r+\eta'\le\rho_U(iM)+2\eta'$, and \cref{prop:monotone} gives
$\rho_V(i[M\,|\,D_x(\bar v)])\le r+2\delta\eta'$, a contradiction. Hence $D_x(\bar v)\in P_M$, and
\cref{prop:fox}(b) gives $\bar v_U=(\sum_{x\in J}D_x(\bar v)u_x)_U$, so $\bar v\in K_M$ and
$\sum_jc_jy_j\in K_M$.

\emph{Step 2 (the factorization).} By Step 1 a family in $P_M$ independent modulo $K_M$ has length at most
$r$; take one of maximal length $l_0$ as the columns of $A$, so that every $y\in P_M$ is congruent modulo
$K_M$ to a combination of them. For fixed $U$, descending induction on the number of factors gives
$y_U\prod_i([h_i]-1)\in\im A_U$ for $y\in P_M$: with $q_U$ factors the product vanishes by
\cref{lem:augmentation}, and the error term in $K_M$ adds one factor. With no factor, each column
$M_j\in P_M$ has $(M_j)_U=(A\xi_U)_U$ for some $\xi_U$. Choose $\varphi$ vanishing on families eventually
zero along the net with $\varphi(1)=s_0\neq0$; since $(A\xi_{U'}-M_j)_U=0$ for $U'\subseteq U$, the limit
$\bar\xi$ of $(\xi_U)$ satisfies $A\bar\xi=s_0M_j$. Thus $M=AY$ for a matrix $Y$ over $\cg kG$, and $\irk M\le l_0\le r\le\irk M$.

\emph{Step 3 (limits).} By \cref{prop:monotone} and \cref{lem:facts}(a), $\rho_U(iM)$ converges to its supremum $\irk M$ along the
net and along every separating chain, giving $\Hyp(G,k)$ and the limits; $\cg kG\neq0$ by evaluation at $G$. If $PQ=0$ with middle size $m$, then
$0\le\beta_U(iP,iQ)=m-\rho_U(iP)-\rho_U(iQ)$, and the limit gives $\irk P+\irk Q\le m$.
\end{proof}

\section{Restricting a factorization to an open subgroup}\label{sec:tensor}


In the virtual case of \cref{thm:B}, with $H$ open of index $q$ and $\Ext(H)$, let $b$ be the inner rank
over $\cg kH$ of a coset restriction (defined below) of a matrix $A$ over $\cg kG$. The proof of
\cref{thm:B} gets $b\le q\irk A$ from \cref{lem:coset} (in \cref{sec:rank}) and \cref{prop:direct}; the inequality
$q\irk A\le b$ asks for a factorization of $A$ of width $b/q$, while only one of width $b$ over $\cg kH$ is
given. \Cref{sec:split} obtains it from one inner inverse $L_UDL_U=L_U$ over $k[Q_U]$. This section
supplies $L$ (\cref{prop:presentation}) and the complexes that produce $D$ (\cref{prop:tensor-induction}).

Fix an enumeration of $G/H$ by $\nset q$ and let $r_i$ be the chosen representative of the $i$-th class.
For $U\subseteq H$
write $\bar x$ for the image of $x$ in $Q_U$. For $A\in\Mat{\cg kG}ac$, a matrix
$B\in\Mat{\cg kH}{aq}{cq}$, with row $(\alpha,i)$ in position $\alpha q+i$ and column $(\beta,j)$ in
position $\beta q+j$, is a \emph{coset restriction} of $A$ if $B_{H\cap U}=\Cos(A_U)$ for every open normal $U\subseteq H$ of
$G$, where for $Y\in\Mat{k[Q_U]}ac$ the matrix $\Cos(Y)\in\Mat{k[H/(H\cap U)]}{aq}{cq}$ has
$\cf{\bar h}{\Cos(Y)_{(\alpha,i),(\beta,j)}}=\cf{\bar r_i\bar h\bar r_j^{-1}}{Y_{\alpha\beta}}$; $\Cos$ is
multiplicative. This is the restriction of \cref{lem:coset}. For a matrix $M$ with $bq$ columns and $j<q$, $M^{(j)}$ is the matrix of
its columns $(\beta,j)$, $\beta<b$, the \emph{distinguished columns}.

\begin{proposition}\label{prop:presentation}
Let $k$ be a field and $a,b,c\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $\operatorname{char}k=p$, and $G$ a pro-$p$ group with a separating chain and
$\Hyp(G,k)$. For $A\in\Mat{\cg kG}ac$ and $r=\irk A$ there are $P\in\Mat{\cg kG}ar$ and $Q\in\Mat{\cg kG}rc$
with $A=PQ$ such that $X\mapsto PX$ is injective on $\Mat{\cg kG}rn$ for every $n$ and every
$T\in\Mat{\cg kG}ar$ with $A=TV$ for some $V$ is $T=PF$ for some $F\in\Mat{\cg kG}rr$.
\end{enumerate}
In \textup{(b)} to \textup{(d)} let $G$ be a compact group with a separating chain, $H$ an open subgroup,
compact in the subspace topology, of index $q$, enumerated with representatives as above, and $j<q$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $P\in\Mat{\cg kH}{aq}b$ there are $T\in\Mat{\cg kG}ab$ and a coset restriction $M$ of $T$ with $M^{(j)}=P$.
\item Assume $\Hyp(H,k)$. Let $A\in\Mat{\cg kG}ac$ with a coset restriction $B$, and $T\in\Mat{\cg kG}ab$ with a coset restriction $E$; let
$P=E^{(j)}$ and $Q\in\Mat{\cg kH}b{cq}$ with $B=PQ$ and $\irk B=b$, and assume that every
$L\in\Mat{\cg kH}{aq}b$ with $B=LV$ for some $V$ is $L=PF$ for some $F$. Then $E=PM$ for some
$M\in\Mat{\cg kH}b{bq}$.
\item Let $P\in\Mat{\cg kH}{aq}b$ with $X\mapsto PX$ injective on $\Mat{\cg kH}bn$ for every $n$,
$M\in\Mat{\cg kH}b{bq}$ and $T\in\Mat{\cg kG}ab$ such that $PM$ is a coset restriction of $T$ and $P=(PM)^{(j)}$. There are
$L\in\Mat{\cg kG}b{bq}$, a coset restriction $N$ of $L$, $J\in\Mat{\cg kH}{bq^2}{bq}$ and $I\in\Mat{\cg kH}{bq}b$ with
\[
MI=1,\qquad MN=0,\qquad NJ=1-IM .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (maximal left factor).} We prove (a). If $XY=0$ with middle size $m$, then
$0\le\beta_{U_n}(iX,iY)=m-\rho_{U_n}(iX)-\rho_{U_n}(iY)$ (\cref{prop:monotone}(e)) tends to
$m-\irk X-\irk Y$ by $\Hyp(G,k)$, so $\cg kG$ is a Sylvester domain. Fix a term $U$ of the chain with
$\rho_U(iA)>r-1$ and a factorization $A=PQ$ of width $r$ maximizing $\rank\reg(P_U)$. Injectivity follows
from the zero-product inequality, as $\irk P\ge r$. If $A=TV$, the zero product
$(P\;T)\left(\begin{smallmatrix}Q\\-V\end{smallmatrix}\right)=0$, whose right factor has inner rank at least
$r$, gives $P=LE$ and $T=LF$ with $L$ of width $r$. By maximality $\reg(L_UE_U)$ and $\reg(L_U)$ have the
same column space. For every standard basis vector $e_j$ of the free module $k[Q_U]^r$, $L_Ue_j$ belongs
to the image of $L_UE_U$; choose a preimage as the $j$-th column of $X$. Then $L_UE_UX=L_U$, and the image
of $1-E_UX$ is contained in the kernel of $L_U$, whose dimension is less than $q_U$ because
$\rank\reg(L_U)\ge\rank\reg(P_U)>(r-1)q_U$; so $\reg(1-E_UX)$ has rank below $q_U$ and
\cref{prop:monotone} kills its augmentation. Thus the augmentation of $E$ has a right inverse,
\cref{prop:monotone} gives $\reg(E_W)$ full rank at every $W$, and the compatible inverses give $E^{-1}$, so
$T=PE^{-1}F$.

\emph{Step 2 (coset columns).} We prove (b). For $U\subseteq H$, $(i,\bar h)\mapsto\bar r_i\bar h$ is a bijection
onto $Q_U$, so $y\in k[Q_U]$ is determined by its coset entries in column $j$ (coefficient
$\cf{\bar r_i\bar h\bar r_j^{-1}}y$ at $\bar h$), and every family occurs. For $z_0,\dots,z_{q-1}\in\cg kH$ the
elements $y_U$ with entries $(z_i)_{H\cap U}$ are compatible by uniqueness, and with $y_{U\cap U_n}$ for a
chain term $U_n\subseteq H$ they define $x\in\cg kG$; row by row this gives $T$. As $G$ is Hausdorff (the terms of the chain meet in $1$), \cref{lem:coset}
gives a coset restriction $M$ of $T$; $M^{(j)}$ and $P$ agree at every $H\cap U$, and these levels are
cofinal in $H$ (\cref{lem:facts}(a)).

\emph{Step 3 (the distinguished column space).} We prove (c). Let $U\subseteq H$ and $V=H\cap U$. The matrices $\reg(B_V)$ and $\reg(E_V)$ are $\reg(A_U)$ and $\reg(T_U)$
with rows and columns reindexed by the bijection of Step 2. Let $\mathcal W$ be the column space of
$\reg(B_V)$ and $\mathcal M\supseteq\mathcal W$ that of $\reg(P_V)$, of dimension at most $b\card{H/V}$. Right
translations of the $Q_U$-coordinate permute the columns of $\reg(A_U)$ and preserve $\mathcal W$. Let $\mathcal L_i$ be the translate of $\mathcal M$ by $\bar r_i^{-1}$. Every column of
$\reg(E_V)$ lies in some $\mathcal L_i$: for the column at $(\beta,x)$ write $x^{-1}\bar r_j=\bar r_i\bar h$;
translating the distinguished column at $(\beta,j)$, $\bar h^{-1}$ by $\bar r_i^{-1}$ gives the column at
$\bar r_j\bar h^{-1}\bar r_i^{-1}=x$. Adding the $q$ spaces $\mathcal L_i\supseteq\mathcal W$ one at a time,
\[
\dim\sum_i\mathcal L_i+q\dim\mathcal W\le\dim\mathcal W+qb\card{H/V},
\qquad\text{so}\qquad
\rho_V(iE)+q\rho_V(iB)\le\rho_V(iB)+qb .
\]
The subgroups $H\cap U_n$ form a separating chain of $H$, and eventually $U_n\subseteq H$
(\cref{lem:facts}(a)). By $\Hyp(H,k)$ the limit gives $\irk E+qb\le b+qb$. Conversely, a factorization
$E=L'R'$ of width $\irk E$ gives $B=L'(R'^{(j)}Q)$, so $b\le\irk E$. Hence $E=L'R'$ with $L'$ of width
$b$, the assumption gives $L'=PF$, and $E=P(FR')$.

\emph{Step 4 (relations).} We prove (d). Let $I=1^{(j)}$ and $J=1^{(j)}$ (identity matrices of sizes $bq$, $bq^2$). Then $P(MI)=(PM)^{(j)}=P$, so $MI=1$ by injectivity. Applying (b) to $1-IM$ gives
$L$ and a coset restriction $N$ of $L$ with $NJ=N^{(j)}=1-IM$. As $\Cos$ is multiplicative, $PMN$ is a
coset restriction of $TL$, and
$(PMN)^{(j)}=PM(1-IM)=0$. A coset restriction with vanishing distinguished columns vanishes: at $U\subseteq H$
the distinguished column of the coset matrix determines $(TL)_U$ by Step 2, so $(TL)_U=0$, hence
$(PMN)_{H\cap U}=0$, and these levels are cofinal. Thus $P(MN)=0$ and $MN=0$.
\end{proof}

For the rest of the section let $p$ be a prime, $k$ a field of characteristic $p$ and $n=p-1$. Let $G$ be a
compact Hausdorff group and $H$ a subgroup of finite index $q$, compact and pro-$p$ in the subspace
topology, with representatives $r_i$ as above, and put $c(g,i)=r_i^{-1}gr_{g^{-1}i}\in H$, where $g^{-1}i$
is the coset $g^{-1}r_iH$. Let $f\colon H\to\Zp$ be a homomorphism whose kernel $N$ is compact and has a
convergent free basis $(b_x)_{x\in X}$, let $t\colon\Zp\to H$ be a homomorphism with $f\circ t=\mathrm{id}$, and let $P$ and $\Dx x$ ($x\in X$) be
a Fox system for these data (the definition before \cref{prop:fox}); put
$u_x=[b_x]-1$ and $z=[t(1)]-1$ in $\cg kH$. Evaluations are at open normal subgroups of $H$.

A \emph{presentation} $\mathfrak p=(U,V,I,J)$ consists of open normal subgroups $V\subseteq U$ of $H$ and finite
sets $I\subseteq J\subseteq X$ such that $b_x\in U$ for $x\notin I$, $b_x\in V$ for $x\notin J$, and
$\Dx i(a)_U=\Dx i(c)_U$ whenever $i\in I$ and $a_V=c_V$. With $B=k[H/U]$ it gives the $B$-linear maps
\[
d\colon B\oplus B^I\to B,\ d(a,y)=az_U+\sum_{i\in I}y_i(u_i)_U,\qquad
e\colon B^J\to B\oplus B^I,\ e(c)=\Bigl(\sum_{j\in J}c_j(u_j)_U,\ \bigl(-\sum_{j\in J}c_j\Dx i(u_jz)_U\bigr)_{i\in I}\Bigr).
\]
A presentation $\mathfrak q=(U',V',I',J')$ \emph{refines} $\mathfrak p$ if $U'\subseteq U$, $I\subseteq I'$ and
$J\subseteq J'$; then $f_0\colon k[H/U']\to B$ is the projection, $f_1$ and $f_2$ apply $f_0$ to the coordinates
indexed by $I$ and $J$ (and to the first coordinate of $B\oplus B^I$) and forget the others, and
$\alpha(x)=\varepsilon(x)1$ with $\varepsilon$ the sum of the coefficients. The \emph{expanded space} and its operator are
\[
E_{\mathfrak p}=B\oplus(B\oplus B^I)^n\oplus B^J,\qquad
\partial(x,y_0,\dots,y_{n-1},w)=(dy_0,y_1,\dots,y_{n-1},ew,0),
\]
with the summands in degrees $0,1,\dots,n,p$, the left action of $H$ through $H/U$ and
$\varepsilon_0(x,y,w)=\varepsilon(x)$. Let $T_{\mathfrak p}=\bigotimes_{G/H}E_{\mathfrak p}$ over $k$, with
\begin{gather*}
\Delta=\sum_{i\in G/H}\partial_{(i)},\qquad
\mathrm{pr}_m=\sum_{\sum_im_i=m}\ \bigotimes_{i\in G/H}\mathrm{pr}^{(m_i)},\\
\varepsilon\Bigl(\bigotimes_ix_i\Bigr)=\prod_i\varepsilon_0(x_i),\qquad
g\bigotimes_ix_i=\bigotimes_ic(g,i)x_{g^{-1}i}\quad(g\in G),
\end{gather*}
where $\partial_{(i)}$ is $\partial$ acting in the factor $i$ and $\mathrm{pr}^{(m_i)}$ is the projection of
$E_{\mathfrak p}$ onto degree $m_i$. For a refinement let
\[
\phi=f_0\oplus f_1^n\oplus f_2,\qquad\hat\alpha=\alpha\oplus0\oplus0,\qquad
F=\bigotimes\phi\colon T_{\mathfrak q}\to T_{\mathfrak p}.
\]

\begin{proposition}\label{prop:tensor-induction}
In this setting let $\mathfrak p$ be a presentation.
\begin{enumerate}[label=(\alph*)]
\item $\Delta^p=0$, $\mathrm{pr}_m^2=\mathrm{pr}_m$, $\mathrm{pr}_m=0$ for $m>qp$,
$\mathrm{pr}_m\Delta^a=\Delta^a\mathrm{pr}_{m+a}$, $\Delta\,\mathrm{pr}_0=0$, $\varepsilon\Delta=0$ if $t$ is continuous, and every
$c\in k$ is $\varepsilon(x)$ for some $x=\mathrm{pr}_0x$. The action of $G$ is a representation commuting with
$\Delta$ and every $\mathrm{pr}_m$ and preserving $\varepsilon$, trivial on $U_0$ if $U_0\subseteq H$ is an open
normal subgroup of $G$ with $U=H\cap U_0$. For a refinement, $F$ commutes with $\Delta$, every $\mathrm{pr}_m$ and
the action, and $\varepsilon F=\varepsilon$.
\item Let $G$ be pro-$p$ and $t$, $t\circ f$ continuous. For every open normal subgroup $U_0$ of $G$ there are an open normal subgroup
$V_0\subseteq U_0$ of $G$ and a refinement $\mathfrak q$ of $\mathfrak p$ with first subgroup $H\cap V_0$ such that
$Fx\in\Delta^{p-a}(T_{\mathfrak p})$ for all $m\in\N$, $1\le a\le n$ and $x\in T_{\mathfrak q}$ with
$\mathrm{pr}_mx=x$, $\Delta^ax=0$, and $\varepsilon(x)=0$ if $m=0$.
\item Let $G$ be pro-$p$ and $U_0\subseteq H$ an open normal subgroup of $G$ with $U=H\cap U_0$ such that
$g^p\in U_0$ implies $g\in H$. Then $T_{\mathfrak p}$ has a finite $k$-basis that every element of $Q_{U_0}$ maps
into itself, and only $1\in Q_{U_0}$ fixes a basis element.
\item For this clause let $G$ be any torsion-free compact Hausdorff group with a separating chain, $H$ any
open subgroup of $G$ and $l>0$. There is an open normal subgroup $U_0\subseteq H$ of $G$ such that $g^l\in U_0$
implies $g\in H$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (Fox complexes).} For every presentation $de=0$; for all open $U$ and finite $I,J$ there is a
presentation with first subgroup $U$ and sets containing $I,J$. If $t$ and $t\circ f$ are continuous, then
$\im d$ is the kernel of $\varepsilon$, and for
every set $\mathcal S$ of open normal subgroups of $H$ containing a member inside each open normal subgroup there
is a refinement $\mathfrak q\in\mathcal S$ of $\mathfrak p$ (meaning $U'\in\mathcal S$) with
$f_1(\ker d_{\mathfrak q})\subseteq\im e_{\mathfrak p}$ and $f_2(\ker e_{\mathfrak q})=0$. Lift coordinates to
$\cg kH$; then $d$ and $e$ are the evaluations of $\delta(a,y)=az+\sum y_iu_i$ and of
$c\mapsto(s,-\Dx i(sz))$ with $s=\sum c_ju_j$, by the product rule of \cref{prop:fox} and $P(u_j)=0$. The
expansion of \cref{prop:fox} at $U$ gives $sz=P(sz)+\sum_{i\in I}\Dx i(sz)u_i$ with $P(sz)=P(s)P(z)=0$, so
$de=0$. Clearly $\varepsilon d=0$. If $\varepsilon(x_U)=0$, then $P(x)_U=(az)_U$ for some $a$, because
$[t(f(h))]$ is congruent modulo $U$ to $[t(1)]^m=1+\sum_{l<m}[t(1)]^lz$ for some $m\ge0$; the expansion
then exhibits $x_U=d(a,(\Dx i x)_i)$. Presentations exist since $\Dx i$ is quotient-continuous and only
finitely many $b_x$ lie outside a given subgroup.

For the refinement we first find an open normal $L\subseteq V$ such that $P(c)=0$ and $(az+c)_L=0$
imply $P(a)_V=0$. With $g=t(1)$, \cref{lem:fox-powers}(b),(c) give a section quotient $\pi_L$ at some
$L\subseteq V$ whose image $Q'$ is cyclic of order $p^m$, generated by $gL$, with $p^m>\idx HV$. Let
$\sigma$ be evaluation at $L$ followed by $\pi_L$, so that $\sigma\circ P=\sigma$. Applying $\sigma$ to the
relation gives $\sigma(a)(gL-1)=0$, since $\sigma(c)=\sigma(P(c))=0$. In the cyclic group algebra $k[Q']$
the annihilator of $gL-1$ is generated by $(gL-1)^{p^m-1}$, which vanishes at $V$ because
$(gV-1)^{\idx HV}=g^{\idx HV}V-1=0$. As $P(a)_L$ is the image of $\sigma(a)$ under
$k[Q']\subseteq k[Q_L]$, $P(a)_V=0$. Choose $M\subseteq U$ through which $\Dx j$, $j\in J$, factor to $U$, and
$\mathfrak q\in\mathcal S$ with $U'\subseteq L\cap M$ and $I\subseteq I'$, $J\subseteq J'$. If
$\delta(a,y)_{U'}=0$, then $P(a)_V=0$ since $P(\sum y_iu_i)=0$; the expansion at $V$ over $J$ gives
$a_V=(\sum_{j\in J}\Dx j(a)u_j)_V$, and differentiating $\delta(a,y)$ by $\Dx i$, $i\in I$, at $U$ gives
$y_{i,U}=-\Dx i(az)_U=-\Dx i(\sum_j\Dx j(a)u_jz)_U$. Thus $f_1$ of the cycle is $e_{\mathfrak p}((\Dx ja)_j)$.
If $(\sum_{J'}c_ju_j)_{U'}=0$, applying $\Dx j$ gives $c_{j,U}=0$ for $j\in J$.

\emph{Step 2 (homotopy).} For every refinement $\mathfrak q$ of $\mathfrak p$, with $B'=k[H/U']$,
the coordinate projections commute with both boundary maps: the omitted $I'\setminus I$ coordinates have
vanishing $u_i$ at $U$, and for $j\in J'\setminus J$, $u_j$ vanishes at $V$, so $\Dx i(u_jz)_U=0$ for
$i\in I$. Hence $d_{\mathfrak p}f_1=f_0d_{\mathfrak q}=(f_0-\alpha)d_{\mathfrak q}$, as $\varepsilon d=0$,
and $e_{\mathfrak p}f_2=f_1e_{\mathfrak q}$. Now let $\mathfrak q$ be as in Step 1. We find $k$-linear maps $s\colon B'\to B\oplus B^I$ and
$l\colon B'\oplus B'^{I'}\to B^J$ with
\[
d_{\mathfrak p}s=f_0-\alpha,\qquad sd_{\mathfrak q}+e_{\mathfrak p}l=f_1,\qquad le_{\mathfrak q}=f_2 .
\]
By Step 1, $\im(f_0-\alpha)\subseteq\ker\varepsilon=\im d_{\mathfrak p}$, $f_1(\ker d_{\mathfrak q})\subseteq
\im e_{\mathfrak p}$ and $\ker e_{\mathfrak q}\subseteq\ker f_2$. First extend the factorization of $f_2$
through $e_{\mathfrak q}$ to $l_0$, and lift $f_0-\alpha$ through $d_{\mathfrak p}$ to $s_0$. The defect
$b=f_1-s_0d_{\mathfrak q}-e_{\mathfrak p}l_0$ vanishes on $\im e_{\mathfrak q}$, has image in
$\ker d_{\mathfrak p}$, and maps $\ker d_{\mathfrak q}$ into $\im e_{\mathfrak p}$. Lift its restriction to
$\ker d_{\mathfrak q}$ through $e_{\mathfrak p}$ to a map vanishing where $b$ vanishes, in particular on
$\im e_{\mathfrak q}$, extend it to $v$ on $B'\oplus B'^{I'}$ and put $l=l_0+v$; then $le_{\mathfrak q}=f_2$.
The remaining defect $b-e_{\mathfrak p}v$ vanishes on $\ker d_{\mathfrak q}$, so it equals
$c\,d_{\mathfrak q}$ for a map $c$ on $\im d_{\mathfrak q}$ with values in $\ker d_{\mathfrak p}$; extend $c$
by zero on a complement of $\im d_{\mathfrak q}$ in $B'$ and put $s=s_0+c$. The three identities follow.

\emph{Step 3 (expanded tensor powers).} With $s,l$ as in Step 2 let
$\eta(x,y,w)=(0,(0,\dots,0,sx),l(y_0))$, a map $E_{\mathfrak q}\to E_{\mathfrak p}$, and for maps
$h\colon E_{\mathfrak q}\to E_{\mathfrak p}$ put $C(h)=\partial_{\mathfrak p}h-h\partial_{\mathfrak q}$. In
characteristic $p$, $(1+X)^{p-1}=\sum_{j=0}^{p-1}(-X)^j$ (multiply both sides by $1+X$ and use
$(1+X)^p=1+X^p$); hence $(-1)^j\binom{p-1}j=1$ in $k$ for $0\le j\le p-1$, so
$C^n(h)=\sum_{j=0}^n\partial_{\mathfrak p}^{n-j}h\,\partial_{\mathfrak q}^j$, and evaluating the terms gives
\[
C^n(\eta)(x,y,w)=\bigl(d_{\mathfrak p}sx,\ (e_{\mathfrak p}ly_i+sd_{\mathfrak q}y_i)_i,\ le_{\mathfrak q}w\bigr)
=(\phi-\hat\alpha)(x,y,w).
\]
Both $\phi$ and $\hat\alpha$ commute with $\partial$, by Step 2 and $\varepsilon d=0$. Writing $\bigotimes\phi-\bigotimes\hat\alpha$ as the sum
over the factors of tensor products with $\phi-\hat\alpha$ in one factor, $\phi$ before and $\hat\alpha$ after
it, and using that the commutator with $\Delta$ acts only on the distinguished factor, one obtains
$\bigotimes\phi-\bigotimes\hat\alpha=C_\Delta^n(\mu)$ for a linear $\mu$. By induction on $n$, if
$\Delta^{r+1}x=0$ then $C_\Delta^n(\mu)x\in\im\Delta^{n-r}$. Hence $\Delta^{r+1}x=0$ and $(\bigotimes\hat\alpha)x=0$
imply $Fx\in\im\Delta^{n-r}$, over any finite set of factors.

\emph{Conclusion.} (a) As $\partial^p$ factors through $de=0$ and the summands of $\Delta$ commute,
$\Delta^p=0$ in characteristic $p$. As $\partial$ lowers degree by one, kills degree $0$ and degrees are at
most $p$, the identities for $\mathrm{pr}_m$ follow; $\varepsilon\Delta=0$ by Step 1, and
$\varepsilon(\bigotimes(1,0,0))=1$. By $c(gh,i)=c(g,i)c(h,g^{-1}i)$ the action is a representation; it
commutes with $\partial$, degrees, $\varepsilon_0$ and $\phi$. For a refinement, $\phi$ commutes with
$\partial$ by Step 2 and preserves degrees and $\varepsilon_0$, so $F$ commutes with $\Delta$ and every
$\mathrm{pr}_m$, and $\varepsilon F=\varepsilon$. For $g\in U_0$, $g$ fixes every coset and
$c(g,i)=r_i^{-1}gr_i\in U$.

(b) Every open normal subgroup of $H$ contains $H\cap W$ for an open normal $W$ of $G$, so
$\mathcal S=\{H\cap V_0:V_0\subseteq U_0\}$ is admissible in Step 1, and Steps 2 and 3 apply to the refinement it gives. Put $r=a-1$. Since
$\hat\alpha=\varepsilon_0(\cdot)(1,0,0)$, $\varepsilon(x)=0$ gives $(\bigotimes\hat\alpha)x=0$, and for $m>0$ every
family of degrees with sum $m$ has a positive entry, killed by $\hat\alpha$.

(c) Tensor a $B$-basis $(\lambda_\beta)$ of $E_{\mathfrak p}$: the elements $\bigotimes_i\bar h_i\lambda_{\beta_i}$
form a basis, and $g$ sends it to $\bigotimes_ic(g,i)\bar h_{g^{-1}i}\lambda_{\beta_{g^{-1}i}}$. Let $g$ fix it;
$g^{p^e}\in U_0$ for some $e$, as $G$ is pro-$p$. Inducting on $e$, applied to $g^p$, gives $g^p\in U_0$, so
$g\in H$ fixes the coset $H$, and the factor there gives $c(g,H)=r_H^{-1}gr_H\in U$, so $g\in U_0$.

(d) The set $\{g^l:g\notin H\}$ is compact, hence closed, and omits $1$ by torsion freedom. Its complement
meets $H$ in an open neighbourhood of $1$ containing a term $U_0$ of the chain (\cref{lem:facts}(a)), and
$U_0$ has the property.
\end{proof}

\section{Splitting the row image and descending inner rank}\label{sec:split}


This section completes the proof of \cref{thm:B}. Throughout, $p$ is a prime, $k$ a field of
characteristic $p$, $G$ a pro-$p$ group, $H$ a compact open subgroup with $\Ext(H)$, $q=\idx GH$, and
$e$ a bijection from $\nset q$ onto $G/H$. Matrices now act on rows from the right: the
\emph{row image} of $T\in\Mat Sab$ is the left $S$-module $\{xT:x\in S^a\}$.

For finite groups $C,D$, a group homomorphism $f\colon D\to C$ and $r_0,\dots,r_{q-1}\in C$ with $(j,h)\mapsto r_jf(h)$
bijective onto $C$, the \emph{coset matrix} of
$T\in\Mat{k[C]}ab$ is $\Cos(T)\in\Mat{k[D]}{aq}{bq}$ with
$\cf h{\Cos(T)_{(\alpha,i),(\beta,j)}}=\cf{r_if(h)r_j^{-1}}{T_{\alpha\beta}}$, the pair $(\alpha,i)$
standing for $q\alpha+i$; $\Cos$ is multiplicative and unital. For $U\subseteq H$, with
$f\colon H/(H\cap U)\to Q_U$ induced by inclusion and $r_i$ the image of the chosen representative of $e(i)$,
the coset restrictions of $A$ (\cref{sec:tensor}) are the $B$ with $B_{H\cap U}=\Cos(A_U)$ for every
$U\subseteq H$, and we write $B\in\Cos(A)$ for them. The same definition applies to a commutative ring
$R$ in place of $k$, a compact group $G$, a compact open subgroup $H$ and a bijection $e$ from $\nset q$
onto $G/H$.

\begin{lemma}\label{lem:coset-rank}
Let $R$ be a commutative ring, $G$ a compact group, $H$ an open subgroup that is compact, $q=\idx GH$,
$e$ a bijection from $\nset q$ onto $G/H$ and $A\in\Mat{\cg RG}ac$.
\begin{enumerate}[label=(\alph*)]
\item If $G$ has a separating chain, $A$ has a coset restriction.
\item Let $R$ be a domain and $B$ a coset restriction of $A$. Then $\rho_U(iA)=\rho_{H\cap U}(iB)/q$ for
every $U\subseteq H$.
\item Let $R$ be a domain with $\Hyp(H,R)$ and $B$ a coset restriction of $A$. Then $\Chn(iA,\irk B/q)$;
if moreover $G$ has a separating chain, then $\irk B\le q\irk A$.
\item Let $R$ be a domain with $\Hyp(H,R)$, and let $G$ have a separating chain. Then $\Hyp(G,R)$ holds
if and only if $q\irk M\le\irk N$ for all $m,n$, every $M\in\Mat{\cg RG}mn$ and every coset restriction
$N$ of $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A compact group with a separating chain is Hausdorff, and the entries of \cref{lem:coset}(a) form
$B$. (b) The two regular matrices differ by permutations and $q_U=q\idx H{H\cap U}$. (c) A chain
$(U_n)$ of $G$ gives the chain $(H\cap U_n)$ of $H$, and eventually $U_n\subseteq H$ by
\cref{lem:facts}(a); combine (b) with $\Chn(iB,\irk B)$, and bound the limit by $\irk A$ with
\cref{lem:facts}(b). (d) Compare the limits $\irk M$ and $\irk N/q$ of (c) along a chain; conversely,
(a) and (c) give a coset restriction $N$ of $M$ with $\irk N=q\irk M$ and $\Chn(iM,\irk M)$.
\end{proof}

An \emph{augmented complex} $X$ of left $S$-modules is a sequence of modules $X_j$, $j\in\N$, with
maps $d_j\colon X_{j+1}\to X_j$ and $d_jd_{j+1}=0$; its cycles are $Z_0=X_0$ and
$Z_{j+1}=\ker d_j$. A \emph{transition} $X\to Y$ is a family of maps $f_j\colon X_j\to Y_j$ with
$f_jd_j=d_jf_{j+1}$ and $f_0$ bijective; it \emph{vanishes} if $f_j(Z_j)\subseteq d_j(Y_{j+1})$ for
every $j$.

\begin{proposition}\label{prop:splitting}
\begin{enumerate}[label=(\arabic*)]
\item Let $G$ be topologically finitely generated and torsion-free, $U\subseteq H$ with $x\in H$
whenever $x\in G$ and $x^p\in U$, and $S=k[Q_U]$. Let $T\in\Mat{\cg kG}ac$, let $N$ be a coset
restriction of $T$ and $J\in\Mat{\cg kH}{cq}{aq}$ with $NJN=N$. There are a set $I$, augmented
complexes $F_l$ of left $S$-modules for $l\in I$ (the set and the modules in the larger universe of
$k$ and $G$), an index $i\in I$ and $n\in\N$ such that every $F_l$ receives a vanishing transition
from some $F_{l'}$, all terms $X_{j+1}$ of $F_i$ are injective, $d_j=0$ on $F_i$ for $j\ge n$, and
the term $X_0$ of $F_i$ is isomorphic to the row image of $T_U$.
\item Let $S'$ be a ring, $T'\in\Mat{S'}ab$, and $I$, $(F_l)$, $i$, $n$ have the four properties of
\textup{(1)} for left $S'$-modules in the universe of $S'$ and $T'$ in place of $T_U$. Then
$T'J'T'=T'$ for some $J'\in\Mat{S'}ba$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (row lifting).} Let $\pi\colon C\to Q$ be a surjective homomorphism of finite groups,
$f,r$ as in the definition of $\Cos$ with $\ker\pi\subseteq f(D)$, and $\rho$ a representation of $C$
on $V$. For $T\in\Mat{k[C]}ab$ and $x\in(V^Q)^a$ put
\[
(xT)_j(q')=\sum_{i<a}\sum_{g\in C}\cf g{T_{ij}}\,\rho(g^{-1})\,x_i(\pi(g)q').
\]
Then $x(TT')=(xT)T'$, and right shifts of the argument make the image $Y_V(T)$ a left $k[Q]$-module;
for $\pi=\mathrm{id}$ and $V=k$ with the trivial representation, $x\mapsto(q'\mapsto\cf{q'^{-1}}x)$ maps the
row image of $T$ onto $Y_k(T)$. If $\Cos(T)J\Cos(T)=\Cos(T)$ and $y=wT$ takes values in a $\rho$-stable $M$, then $y=xT$
with values in $M$: the coordinates $x^\flat_{(i,j)}(h)=\rho(r_j)^{-1}x_i(\pi(r_j)h)$, $h\in\pi f(D)$,
determine $x$ bijectively, as $(j,h)\mapsto\pi(r_j)h$ is bijective onto $Q$, and keep values in $M$
both ways; substituting $g=r_lf(h')r_j^{-1}$ gives $(xT)^\flat=x^\flat\Cos(T)$ for $\pi f$ and $\rho f$.
Take $x^\flat=y^\flat J$; then $(xT)^\flat=w^\flat\Cos(T)J\Cos(T)=w^\flat\Cos(T)=y^\flat$.

\emph{Step 2 (row complexes).} Fix a section of $H\to\Zp$ with Fox derivatives
(\cref{lem:section,prop:fox}). Let $I$ be the set of pairs $l=(W,\mathfrak p)$ of an open normal
$W\subseteq U$ of $G$ and a presentation $\mathfrak p$ at $H\cap W$ (\cref{prop:tensor-induction}), and
$i=(U,\mathfrak p_0)$ for a presentation $\mathfrak p_0$ at $H\cap U$. At $l$, $Q_W$ acts on the tensor
space $V_l=T_{\mathfrak p}$ of \cref{prop:tensor-induction}, commuting with its degree projections
$\mathrm{pr}_m$, its differential $\Delta$, $\Delta^p=0$, and its augmentation $\epsilon$ (written
$\varepsilon$ in \cref{sec:tensor}), onto $k$ on $\mathrm{pr}_0V_l$. With Step 1 for $Q_W\to Q_U$ and $T_W$ these
act coordinatewise on $Y_{V_l}(T_W)$, $\epsilon$ with values in $Y_k(T_U)$. Put $\varepsilon_0=1$, $\varepsilon_{j+1}=p-\varepsilon_j$, $\delta_0=0$,
$\delta_{j+1}=\delta_j+\varepsilon_j$, and let $F_l$ have $X_0=Y_k(T_U)$, $X_{j+1}$ the image of
$\mathrm{pr}_{\delta_j}$, $d_0=\epsilon$ and $d_{j+1}=\Delta^{\varepsilon_j}$, so that $d_jd_{j+1}=0$
by $\epsilon\Delta=0$ and $\varepsilon_j+\varepsilon_{j+1}=p$. By Step 1, $X_0$ is the row image of
$T_U$, and $d_j=0$ for $j$ at least the degree bound plus one.

By \cref{prop:tensor-induction} each $l$ has a finer $l'$ and an equivariant $\phi\colon V_{l'}\to
V_l$ commuting with $\mathrm{pr}_m,\Delta,\epsilon$, with $\phi(v)\in\im\Delta^{p-a}$ whenever
$\mathrm{pr}_mv=v$, $\Delta^av=0$, $0<a<p$, and $\epsilon(v)=0$ if $m=0$; coordinatewise it gives a
transition $F_{l'}\to F_l$. If the values of $y\in Y_{V_{l'}}(T_{W'})$ have these properties for $m$
and $a$, they lie in
\[
M=\im\mathrm{pr}_m\cap\ker\Delta^a,\quad\text{intersected with }\ker\epsilon\text{ when }m=0 .
\]
This subspace is stable under $Q_{W'}$, and the transition maps it into $\im\Delta^{p-a}$. Moreover
$NJN=N$ at $H\cap W'$ gives $\Cos(T_{W'})J\Cos(T_{W'})=\Cos(T_{W'})$;
Step 1 gives $y=xT_{W'}$ with values in $M$, and choosing $\Delta^{p-a}v_{iq'}=\phi(x_i(q'))$,
naturality gives $\phi(y)=\Delta^{p-a}(vT_W)$. Hence the transition vanishes: on $X_0$ as $d_0$ is
onto (the input coordinates of a representative of $y\in Y_k(T_U)$ can be lifted one at a time to degree
zero before applying $T_W$, since $\epsilon$ maps $\mathrm{pr}_0V_l$ onto $k$), on $X_1$ with $a=p-1$ ($\Delta$ kills degree $0$), and on $X_{j+2}$ with $a=\varepsilon_j$, projecting preimages to the
right degree by $\mathrm{pr}_m\Delta^a=\Delta^a\mathrm{pr}_{m+a}$.

Let $(b_\alpha)$ be the basis of $V_i$ freely permuted by $Q_U$ (\cref{prop:tensor-induction}), and
$p_{q'}$ the projection onto the span of the $b_\alpha$ with $c_\alpha=q'$, for an equivariant
$\alpha\mapsto c_\alpha\in Q_U$; then $\sum_{q'}p_{q'}=1$ and $p_{gq'}\rho(g)=\rho(g)p_{q'}$. The endomorphism $(Py)(q')=p_{q'}y(q')$ preserves $Y_{V_i}(T_U)$ and
satisfies $\sum_g gPg^{-1}=1$. If $\psi$ is a module map from a left ideal of $S$ to $Y_{V_i}(T_U)$,
extend $P\psi$ $k$-linearly to $\lambda$ on $S$; then $s\mapsto\sum_gg\lambda(g^{-1}s)$ is an
$S$-linear extension of $\psi$, so $Y_{V_i}(T_U)$ is injective by Baer's criterion, and so are its
retracts $X_{j+1}$.

(2) By descending induction on $j\le n$ there are $l$, a transition $f\colon F_l\to F_i$ and
$s\colon X_j(F_l)\to X_{j+1}(F_i)$ with $d_js=f_j$ on cycles: for $j=n$ take a vanishing $f$ and $s=0$. Given $l,f,s$ for $j+1$, the map
$f_{j+1}-d_{j+1}s$ vanishes on $\ker d_j$, hence factors through $d_j(X_{j+1}(F_l))$; extend the result to
$X_j(F_l)$ by injectivity of $X_{j+1}(F_i)$ and precompose with a vanishing transition $g\colon F_{l'}\to
F_l$. On a cycle $z$, $g_j(z)=d_j(w)$ and the composite gives
$d_j(f_{j+1}(w)-d_{j+1}s(w))=f_jd_j(w)$. At $j=0$, composing with $f_0^{-1}$ gives a section $\sigma$ of
$d_0$ on $X_0(F_i)$. Transported to the row image of $T'$, extended to $S'^b$ by injectivity of $X_1(F_i)$ and composed
with $d_0$, it gives a retraction of $S'^b$ onto the row image; it lifts through $x\mapsto xT'$ to some
$x\mapsto xJ'$, as $S'^b$ is free, and $T'J'T'=T'$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
Under the first alternative all assertions but the last are \cref{prop:direct}. Assume $\Vir(G)$ and choose an open $H$ with $\Ext(H)$;
it is pro-$p$, so the first alternative and \cref{lem:facts}(a) give $\Hyp(H,k)$, and
$G$ has a separating chain (\cref{lem:chains}). By \cref{lem:coset-rank}(d) it suffices to show $q\irk A\le b=\irk B$ for all $a,c$, every
$A\in\Mat{\cg kG}ac$ and every coset restriction $B$ of $A$.

By \cref{prop:presentation}(a) for $H$, $B=PQ$ with
$P\in\Mat{\cg kH}{aq}b$ such that $X\mapsto PX$ is injective and every width-$b$ left factor of $B$ is
$PF$. By \cref{prop:tensor-induction} there is $U\subseteq H$ with $x\in H$ whenever $x^p\in U$. By
\cref{prop:presentation}(b)--(d) there are $T\in\Mat{\cg kG}ab$ with a coset restriction $PM$, and $I$, $L$, a
coset restriction $N$ of $L$ and $J$ with $MI=1$, $MN=0$ and $NJ=1-IM$; hence $NJN=N$.
Applying \cref{prop:splitting}(1) to $L,N,J$ and then \cref{prop:splitting}(2) gives $D$ over
$S=k[Q_U]$ with $L_UDL_U=L_U$. Put $V=H\cap U$ and evaluate $M,I,J$ at $V$, so that $\Cos(L_U)=N_V$.

\emph{Idempotents.} An idempotent $E\in\Mat{k[C]}bb$, $C$ a finite $p$-group, is $YZ$ with
$ZY=1_m$: comparing $E$ and $1-E$ with \cref{prop:monotone} for $C\to1$ gives $\rank\reg E=m\card C$,
$m$ the augmentation rank; a submatrix with invertible augmentation is a unit (\cref{prop:monotone}),
giving $L'ER'=1_m$; then $\im\reg(ER')=\im\reg E$, so $ER'L'E=E$; take $Y=ER'$, $Z=L'E$.

For $E=1-L_UD\in\Mat Sbb$: $MN=0$ gives $M\Cos(E)=M$; $ZE=Z$ and $EL_U=0$ give $ZL_U=0$, so
$\Cos(Z)N_V=0$ and $\Cos(Z)IM=\Cos(Z)$. Hence $M\Cos(Y)\cdot\Cos(Z)I=MI=1$ and
$\Cos(Z)I\cdot M\Cos(Y)=\Cos(ZY)=1$; a left invertible matrix has at least as many rows as columns
(regular ranks), so $mq=b$.

Lift $Y$ to $\widehat Y$ over $\cg kG$, let $R$ be a coset restriction of $\widehat Y$, $D'=T\widehat Y$
and $J'=MR$. Then $PJ'$ is a coset restriction of $D'$ and $J'_V=M\Cos(Y)$ has the right inverse
$\Cos(Z)I$; lifting it to $W'$, every evaluation of $J'W'$ has augmentation $1$, so is a unit
(\cref{prop:monotone}), $J'W'$ is a unit, and $J'L''=1$ for some $L''$. Now $B=PJ'(L''Q)$. With $j$ the index of the coset $H$,
\cref{prop:presentation}(b) gives $X\in\Mat{\cg kG}mc$ and $X'\in\Cos(X)$ with $X'^{(j)}=(L''Q)^{(j)}$.
Then $PJ'X'\in\Cos(D'X)$ and $(PJ'X')^{(j)}=B^{(j)}$; since $(i,\bar h)\mapsto\bar r_i\bar h$ is a
bijection onto $Q_U$, an element of $k[Q_U]$ is determined by its coset entries in column $j$, so $A_U=(D'X)_U$ for all
$U\subseteq H$, hence $A=D'X$ by a separating chain, and $q\irk A\le qm=b$.

Therefore $\Hyp(G,k)$ holds, $\Net(iA,\irk A)$ follows by \cref{lem:chains} and $\Bnd(iA,\irk A)$ by
\cref{lem:facts}(b). Evaluation gives $\cg kG\ne0$, and for $XY=0$ with middle size $n$,
$0\le\beta_U(iX,iY)\to n-\irk X-\irk Y$ (\cref{prop:monotone}(e)), so $\cg kG$ is a Sylvester
domain. Finally, in both alternatives, for a field $L'$ of characteristic $p$ in the fourth universe and
$\phi\colon k\to L'$ as in \cref{thm:B} (with $L'$ for $L$), $\rho_U(i\,\phi_*A)=\rho_U(iA)$ (\cref{lem:facts}(c)), so the net limits $\irk\phi_*A$ (the above over
the target field) and $\irk A$ coincide.
\end{proof}

\section{Lifting a rank threshold}\label{sec:lift}


Let $R$ be a local principal ideal domain with $\mm_R=(\pi)$ and $D$ a matrix over $\cg RG$ with
$\rho_U(iD)>N$. Some square submatrix of $\reg(D_U)$ of size greater than $Nq_U$ has nonzero determinant, but
it may be divisible by $\pi$. Bordering $D$ by a lifted factorization of its reduction removes a factor
$\pi$ and raises the inner rank of the reduction at a bounded cost in every representation.

For a ring $S$, a commutative ring $R$, a finite set $\iota$, a homomorphism $\phi\colon S\to\Mat
R\iota\iota$ and $A\in\Mat Sac$, $\blk_\phi A$ has the entry $\phi(A_{ij})_{xy}$ at row $(i,x)$ and column
$(j,y)$. For a finite set $\alpha$ and maps $\mathbf i\colon\alpha\to\nset a\times\iota$,
$\mathbf j\colon\alpha\to\nset c\times\iota$, $(\blk_\phi A)_{\mathbf i,\mathbf j}$ is the
$\alpha\times\alpha$ matrix with entries $(\blk_\phi A)_{\mathbf i(x),\mathbf j(y)}$.

\begin{lemma}\label{lem:border}
Let $S$ be a ring, $s\in S$, $a,c,r\in\N$, $D,F\in\Mat Sac$, $P\in\Mat Sar$ and $Q\in\Mat Src$ with
$F_{ij}=sD_{ij}+(PQ)_{ij}$ for all $i,j$, and put
\[
E=\begin{pmatrix}D&P\\-Q&sI_r\end{pmatrix}\in\Mat S{a+r}{c+r}.
\]
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a domain, $\iota$ a finite set, $\phi\colon S\to\Mat R\iota\iota$ a homomorphism with
$\phi(s)=tI$ and $t\ne0$, $\alpha$ a finite set with $\card\alpha\ge r\card\iota$, and $\mathbf i,\mathbf j$
maps from $\alpha$ as above. Let $\mathbf i',\mathbf j'$ extend $\mathbf i,\mathbf j$ to
$\alpha\sqcup(\nset r\times\iota)$ by $(l,x)\mapsto(a+l,x)$ and $(l,x)\mapsto(c+l,x)$. Then
$\det(\blk_\phi F)_{\mathbf i,\mathbf j}=t^{\card\alpha-r\card\iota}\det(\blk_\phi E)_{\mathbf i',\mathbf j'}$;
in particular $t\det(\blk_\phi E)_{\mathbf i',\mathbf j'}$ divides $\det(\blk_\phi F)_{\mathbf i,\mathbf j}$
in $R$ if $\card\alpha>r\card\iota$.
\item Let $L$ be a field, $\iota$ a finite set and $\psi\colon S\to\Mat L\iota\iota$ a homomorphism with
$\psi(s)=uI$ and $u\ne0$. Then $\rank\blk_\psi E=\rank\blk_\psi F+r\card\iota$.
\end{enumerate}
\end{lemma}

\begin{proof}
With $\Phi=\blk_\phi$ and the border indices last,
$\Phi E=\left(\begin{smallmatrix}\Phi D&\Phi P\\-\Phi Q&tI\end{smallmatrix}\right)$ and
$\Phi F=t\,\Phi D+\Phi P\,\Phi Q$. (a) Let $D'=(\Phi D)_{\mathbf i,\mathbf j}$, $P'$ the rows $\mathbf i$
of $\Phi P$, $Q'$ the columns $\mathbf j$ of $\Phi Q$, $q=\card\alpha$, $n=r\card\iota$. Then
\[
\begin{pmatrix}tI_q&-P'\\0&I_n\end{pmatrix}(\Phi E)_{\mathbf i',\mathbf j'}
=\begin{pmatrix}tI_q&-P'\\0&I_n\end{pmatrix}\begin{pmatrix}D'&P'\\-Q'&tI_n\end{pmatrix}
=\begin{pmatrix}(\Phi F)_{\mathbf i,\mathbf j}&0\\-Q'&tI_n\end{pmatrix},
\]
so $t^q\det(\Phi E)_{\mathbf i',\mathbf j'}=t^n\det(\Phi F)_{\mathbf i,\mathbf j}$; cancel $t^n$ in
the domain $R$. (b) The same left factor with $u$ and $\Psi P$,
$\Psi=\blk_\psi$, is invertible and turns $\Psi E$ into $N=\left(\begin{smallmatrix}\Psi F&0\\-\Psi Q&uI
\end{smallmatrix}\right)=\left(\begin{smallmatrix}A'&0\\0&I\end{smallmatrix}\right)
\left(\begin{smallmatrix}B'&0\\-\Psi Q&uI\end{smallmatrix}\right)$, where $\Psi F=A'B'$ through
$\rank\Psi F$ columns; this gives ``$\le$''. Conversely, a vector $(v,w)$ in the kernel of $N$ has $v$ in
the kernel of $\Psi F$ and $w=u^{-1}(\Psi Q)v$, so the kernel of $N$ has dimension at most that of
$\Psi F$, and $\rank N\ge\rank\Psi F+r\card\iota$.
\end{proof}

\begin{proposition}\label{prop:lifting}
Let $\theta\colon S\to T$ be a surjective homomorphism of rings and $s\in S$ such that every $y\in S$ with
$\theta(y)=0$ is $sy'$ for some $y'\in S$.
\begin{enumerate}[label=(\alph*)]
\item For every $F\in\Mat Sac$ there are $D\in\Mat Sac$, $P\in\Mat Sar$ and $Q\in\Mat Src$ with
$r=\irk_T(\theta F)$ and $F_{ij}=sD_{ij}+(PQ)_{ij}$ for all $i,j$.
\item Let $R$ be a domain, $\iota$ a finite set, $\phi\colon S\to\Mat R\iota\iota$ a homomorphism with
$\phi(s)=tI$, $t\ne0$, $h,N\in\N$, $F\in\Mat Sac$, $\alpha$ a finite set in the universe of $\iota$ and
$\mathbf i,\mathbf j$ maps from $\alpha$ with $N\card\iota<\card\alpha$ such that $t^h\nmid
\det(\blk_\phi F)_{\mathbf i,\mathbf j}$. Fix a universe. There are $d\in\N$ and $B\in\Mat S{a+d}{c+d}$
with $N+d<\irk_T(\theta B)$ and $\rank\blk_\psi B\le\rank\blk_\psi F+d\card\beta$ for every field $L$ in
the universe of $R$, every finite set $\beta$ in the fixed universe and every homomorphism
$\psi\colon S\to\Mat L\beta\beta$ with $\psi(s)=uI$, $u\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The inner rank is attained, $\theta F=\bar P\bar Q$. Lift $\bar P,\bar Q$
entrywise to $P,Q$; then $\theta(F_{ij}-(PQ)_{ij})=0$, so $F_{ij}-(PQ)_{ij}=sD_{ij}$.

(b) Induct on $h$, for all $a,c,N,F,\alpha,\mathbf i,\mathbf j$. For $h=0$, $t^0=1$ divides every
determinant. Let $h\ge1$. If $N<\irk_T(\theta F)$, take $d=0$, $B=F$. Otherwise (a) gives
$r=\irk_T(\theta F)\le N$ and $D,P,Q$; let $E$ be as in \cref{lem:border}. As
$r\card\iota\le N\card\iota<\card\alpha$, \cref{lem:border}(a) shows $t^{h-1}\nmid\det(\blk_\phi
E)_{\mathbf i',\mathbf j'}$, and the new index set has $\card\alpha+r\card\iota>(N+r)\card\iota$
elements. The induction hypothesis for $E$, threshold $N+r$ and exponent $h-1$ gives $d'$ and
$B\in\Mat S{a+r+d'}{c+r+d'}$ with $N+r+d'<\irk_T(\theta B)$ and, by \cref{lem:border}(b),
$\rank\blk_\psi B\le\rank\blk_\psi E+d'\card\beta\le\rank\blk_\psi F+(r+d')\card\beta$. Take $d=r+d'$.
\end{proof}

\begin{proposition}\label{prop:representations}
Let $\theta\colon S\to T$ and $s$ be as in \cref{prop:lifting}. Let $R$ be a discrete valuation ring with
residue field $\kappa$, $K=\Frac R$ and $\pi\in R$ irreducible. Let $\mathfrak F$ be a filter on a set $I$ with
$\emptyset\notin\mathfrak F$, and for $i\in I$ let $m_i>0$ and $\phi_i\colon S\to\Mat R{m_i}{m_i}$,
$\psi_i\colon T\to\Mat\kappa{m_i}{m_i}$ be homomorphisms with $\phi_i(s)=\pi I$ such that $\phi_i(x)$
reduces to $\psi_i(\theta(x))$ for every $x\in S$. Suppose that $\rank_\kappa\blk_{\psi_i}Y/m_i\to\irk_TY$
along $\mathfrak F$ for all $a,c$ and $Y\in\Mat Tac$. Then for all $a,c$ and $F\in\Mat Sac$ there is $d\in\N$ such
that $\rank_K\blk_{\phi_i}F/m_i\to d$ along $\mathfrak F$ and $d$ is the least upper bound of these numbers.
\end{proposition}

\begin{proof}
Let $f(i)=\rank_K\blk_{\phi_i}F/m_i\in[0,a]$ and $d\in\N$ least with $f\le d$. If
$d=0$, $f=0$. For $d>0$ and $y<d$ we show that eventually $y<f(i)$. By minimality some $i_0$ has $f(i_0)>N=d-1$, so a
square submatrix of $\blk_{\phi_{i_0}}F$ of size $Nm_{i_0}+1$ has determinant $v\pi^n\ne0$ in $R$, $v$ a
unit, not divisible by $\pi^{n+1}$. \Cref{prop:lifting}(b) with $t=\pi$ gives $d'$ and $B$ with
$N+d'<\irk_T(\theta B)$ and, for the composite of $\phi_i$ with $R\to K$,
$\rank_K\blk_{\phi_i}B\le\rank_K\blk_{\phi_i}F+d'm_i$ for all $i$. As $y+d'<N+1+d'\le\irk_T(\theta B)$,
eventually $y+d'<\rank_\kappa\blk_{\psi_i}(\theta B)/m_i$. The reduction $\blk_{\psi_i}(\theta B)$ of
$\blk_{\phi_i}B$ has rank at most that over $K$, as nonzero minors lift. Hence eventually
$(y+d')m_i<\rank_K\blk_{\phi_i}F+d'm_i$, that is, $y<f(i)$. As $f\le d$, $f\to d$; as $\mathfrak F$ is proper, upper bounds
of $f$ bound $d$.
\end{proof}

\begin{lemma}\label{lem:residue-lifts}
Let $R$ be a local ring with residue field $\kappa$, $s\in R$ an element dividing every element of
$\mm_R$, and $G$ a compact group.
\begin{enumerate}[label=(\alph*)]
\item Let $s\in\mm_R$, $U\subseteq V$, $x\in\kappa[Q_U]$ and $y\in R[Q_V]$ such that the image of $x$ in
$\kappa[Q_V]$ is the reduction of $y$. There is $z\in R[Q_U]$ with reduction $x$ and image $y$.
\item If $s\in\mm_R$ and $G$ has a separating chain, the coefficient map $\cg RG\to\cg\kappa G$ is
surjective.
\item If $R$ is a domain and $s\ne0$, every element of $\cg RG$ with residue image $0$ is $sy$ for some
$y\in\cg RG$.
\end{enumerate}
\end{lemma}

\begin{proof}
At a finite quotient lift coefficients, and divide an element reducing to $0$ coefficientwise by $s$.
(a) Lift $x$ to $w$; the image of $w$ minus $y$ is $se$, $e$ lifts to $e'\in R[Q_U]$, and $z=w-se'$ corrects
the lift. (b) Starting at $U_0$ of a chain, (a) gives lifts $z_n$ of
$x_{U_n}$ with $z_{n+1}\mapsto z_n$; push $z_n$ to every $U\supseteq U_n$ (\cref{lem:facts}(a)), a
common later term showing independence and compatibility. (c) Divide each $x_U$ by $s$; cancelling
$s\ne0$ makes the quotients compatible.
\end{proof}

\begin{proposition}\label{prop:residual}
Let $G$ be a compact group and $R$ a local principal ideal domain with $\mm_R\ne0$ and residue field
$\kappa$. If $\Hyp(G,\kappa)$ holds, then $\Lim(G,R)$ holds.
\end{proposition}

\begin{proof}
By \cref{lem:facts}(b) we may treat $iM$, $M$ over $\cg RG$. Let $\mm_R=(\pi)$, so $\pi\ne0$,
and let $d\in\N$ be least with $\Bnd(iM,d)$, which exists by \cref{lem:facts}(b). If $G$ has no
separating chain, $\Chn(iM,d)$ holds vacuously. Otherwise fix a separating chain $(U_n)$; as in the
proof of \cref{prop:representations} it remains, for $d>0$ and $y<d$, to show eventually
$y<\rho_{U_n}(iM)$, given $U$ with $\rho_U(iM)>N=d-1$. The homomorphism $\phi_U\colon x\mapsto\reg(x_U)$
into $\Mat R{Q_U}{Q_U}$ has $\phi_U(\pi)=\pi I$, and $\reg((iM)_U)$ is the image of $\blk_{\phi_U}M$ over
$K=\Frac R$, so a square submatrix of size greater than $Nq_U$ has nonzero determinant in $R$; as
$\bigcap_h\mm_R^h=0$, some $\pi^h$ does not divide it. By \cref{lem:residue-lifts}(b),(c) for this chain,
\cref{prop:lifting}(b) applies to the residue map $\theta$; it gives $d'$ and $B$ with
$N+d'<\irk(\theta B)$ and, for $x\mapsto\reg((ix)_V)$ over $K$, $\rho_V(iB)\le\rho_V(iM)+d'$ for all $V$.
By $\Hyp(G,\kappa)$ and \cref{lem:facts}(c), eventually
$y+d'<\rho_{U_n}(i\,\theta B)\le\rho_{U_n}(iB)\le\rho_{U_n}(iM)+d'$.
\end{proof}

The Stacks Project~\cite[Lemma~10.119.13, Tag~00PH]{Stacks00PH} states that a Noetherian local domain
other than a field is dominated by a discrete valuation ring with prescribed finitely generated fraction
field extension.

\begin{proposition}\label{prop:principal}
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a Noetherian domain and $x\in R$ a nonzero nonunit. There are a local principal ideal
domain $O$ in the universe of $R$, complete and separated for its maximal ideal, and an injective
homomorphism $f\colon R\to O$ with $f(x)\in\mm_O$ and $\mm_O\ne0$.
\item Let $p\in\N$ and let $R$ be a Noetherian local domain with $p1_R\in\mm_R$. There are a local principal
ideal domain $O$ in the universe of $R$, complete and separated for its maximal ideal, and an injective
homomorphism $f\colon R\to O$ with $p1_O\in\mm_O$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $T$ be the localization of $R$ at a prime minimal over $(x)$ inside a maximal ideal, $K=\Frac R$,
and $W$ a valuation ring of $K$ dominating $T$, with valuation $v$; then $\xi=v(x)<1$, as $x\in\mm_T\subseteq\mm_W$. As $\mm_T$ is
minimal over $xT$, the ring $T/xT$ has finite length $\ell$, and every $a\in T\setminus\{0\}$ has
$x^k\in aT$ for some $k$, so $v(a)\ge\xi^k$. Distinct values $s>\xi^n$ of elements of $T$ give a strictly
increasing chain of ideals $\{t\in T:v(t)\le s\}$ containing $x^nT$, so there are at most $n\ell$ of
them. Let $F$ be a finite set of nonzero elements of $T$ whose values are pairwise unrelated by
$v(a)\xi^i=v(b)\xi^j$ with $i,j\in\N$, and choose $N$ with $v(a)>\xi^N$ for every $a\in F$. For every
$m$ the values $v(ax^j)=v(a)\xi^j$ with $a\in F$ and $j<m$ are distinct, attained in $T$ and greater than
$\xi^{N+m}$, so $\card F\,m\le(N+m)\ell$; hence $\card F\le\ell$, and a finite set $\mathcal R$ of such elements relates every
nonzero element of $K$ to one of them. For a nonzero ideal $J$ of $W$ and $0\ne z\in J$, the values in
$[v(z),1]$ of elements of $W$ therefore lie in a finite set, and an element $y_0\in J$ whose value is the
largest of those values attained on $J$ has $v(j)\le v(y_0)$, so $j\in y_0W$, for every $j\in J$. So $W$ is
a local principal ideal domain with $\mm_W\ne0$. Its completion $O$ at $\mm_W=(\pi)$ contains $W$ by separation, every nonzero
element of $O$ is a power of $\pi\ne0$ times a unit, and $f(x)\ne0$ lies in $\mm_O$. (b) Take $\Frac R$
if $p1_R=0$, otherwise (a) for $x=p1_R$.
\end{proof}

\begin{proof}[Proof of the rank clauses of \cref{thm:D}]
In (1) to (3), (i) to (iii) together are $\Rpk(G,R,G,1)$, so by \cref{prop:net-limits}(b) it suffices
that every $A$ over $\Lam R$ has $d\in\N$ with
$\Net(A,d)$ and $\Bnd(A,d)$, and by \cref{lem:chains}(a) $\Chn(A,d)$ may replace $\Net(A,d)$. This
property descends along injective homomorphisms of domains by \cref{lem:facts}(b),(c). (2) For $sA=iM$
over $k$, $\Hyp(G,k)$ gives $\Chn(iM,\irk M)$, and $\rho_U(iM)\le\irk M$ by \cref{lem:facts}(b); descend
to $R$. (3) Apply \cref{prop:residual} and descend to $S$. (1) Let $O=\Frac R$ if $p1_R=0$ and otherwise
the ring of \cref{prop:principal}(a) for $x=p1_R$, so that $R$ embeds into $O$ and $p1_O\in\mm_O$. If
$p1_O\ne0$, then $\mm_O\ne0$, the residue field of $O$ has characteristic $p$, and \cref{prop:residual}
applies to $O$. If $p1_O=0$, a clearing mapped into $\cg kG$, $k=\Frac O$, gives $C$ with
$\rho_U(iC)=\rho_U(A)$, and $\Hyp(G,k)$ and \cref{lem:facts}(b) give $\Chn(iC,\irk C)$ and
$\Bnd(iC,\irk C)$. Descend to $R$.

(4) Let first $R$ be a Noetherian local domain whose residue field has characteristic $p$, so
$p1_R\in\mm_R$, and let $A$ be a matrix over $\Lam R$. A clearing of $A$ mapped into the ring $O$ of
\cref{prop:principal}(b) gives $B$ over $\cg OG$ with $\rho_U(iB)=\rho_U(A)$ (\cref{lem:facts}(b),(c)). If
$p1_O\ne0$, apply \cref{prop:residual}. If $p1_O=0$, pass to $C$ over $\cg kG$, $k=\Frac O$. If $G$ has
a separating chain $(U_n)$, $\Hyp(G,k)$ gives $\Chn(iC,d)$ with $d=\irk C$, and as eventually
$U_n\subseteq U$, \cref{prop:monotone}(b) gives $\rho_U(iC)\le\rho_{U_n}(iC)\to d$. Without a chain,
$d=\irk_{\Lam R}A$ satisfies $\Chn(A,d)$ vacuously and $\Bnd(A,d)$ by \cref{lem:facts}(b). This proves
$\Lim(G,R)$. For a Noetherian domain $R$ in which $p$ is not a unit, let $S=\Frac R$ if $p1_R=0$ and
otherwise the ring of \cref{prop:principal}(a) for $x=p1_R$; $S$ is a Noetherian local domain whose
residue field has characteristic $p$, and $R$ embeds into $S$. Then $\Lim(G,S)$ holds, and
\cref{lem:facts}(b),(c) carry $\Chn$ and $\Bnd$ from a clearing mapped into $\cg SG$ back to $A$.
Finally let $G$ be countably based, so that it has a separating chain by \cref{lem:facts}(a), and let
$R$ be local as above. For $d$ with $\Chn(A,d)$ and $\Bnd(A,d)$, \cref{lem:chains}(a) gives $\Net(A,d)$,
and every upper bound of the numbers $\rho_U(A)$ bounds their limit $d$ along the nonempty net.
\end{proof}

\section{Coefficient models and free groups}\label{sec:models}


This section proves \cref{thm:E}(2) to (5). For a complete local principal ideal domain $R$, a test
from \cref{thm:F} for a full matrix over $K=\Frac R$ has matrices over $K$, while \cref{lem:test-lower}
needs matrices over $R$ or a residue field. The orbit of the coordinate vectors under the words below
the cutoff spans an $R$-lattice preserved by every series, and in a basis of it the test is integral
(Step~4 below). We keep $\Phi_U$, $\Phi$, $P_N$ and $\lambda_U$ of \cref{sec:magnus}; for a domain $R$
and a series matrix $F$ over $R$, $F_K$ is its image over $K=\Frac R$.

\begin{proposition}\label{prop:upper}
Let $p$ be a prime, $G$ a pro-$p$ group with a convergent free basis indexed by $X$, $R$ a domain,
$K=\Frac R$ and $F\in\Mat{\Ser RX}ac$.
\begin{enumerate}[label=(\alph*)]
\item If $R$ is complete and separated for an ideal $I$ with $p1_R\in I$, and $p1_R=0$, then
$\rho_U(i\Phi F)\le\irk F_K$ for every $U$, with $\Phi$ formed for $I$.
\item[] In \textup{(b)} and \textup{(c)} assume in addition that $R$ is Noetherian and local, complete
and separated for $\mm_R$, with $p1_R\in\mm_R$.
\item If $p1_R\ne0$, then $\lambda_U(F)\le\irk F_K$ for every $U$.
\item There are a principal ideal domain $O$ in the universe of $R$ that is local, complete and separated for
$\mm_O$, with $p1_O\in\mm_O$, and $M\in\Mat{\Ser OX}ac$ with $\irk M=\irk F_K$ and
$\lambda^O_U(M)=\lambda_U(F)$ for every $U$, where $\lambda^O_U$ is formed over $O$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Products of $q_U$ elements $y_x$ vanish (\cref{lem:augmentation}(a)), so the image of $(i\Phi F)_U$
in $K[Q_U]$ is $P_{q_U}(F_K)=\Phi_U(F_K)$, with $\Phi_U$ formed over $K$ for $I=0$;
as $\reg$ is multiplicative, a factorization of $F_K$ of width $d=\irk F_K$ factors
$\reg((i\Phi F)_U)$ through $K^{dq_U}$. (b) The proof of \cref{prop:principal}, before
completion, gives a local principal ideal domain $W$ and an injective $\iota\colon R\to W$ with
$\iota(p)\in\mm_W$; by the principal rank and field extension
identities of~\cite{B0176}, $\iota_*F=PQ$ with width $d=\irk F_K$. If
$\reg((\Phi F)_U)$ had rank above $t=dq_U$, some $(t+1)$-minor $\delta$ would be nonzero. Over
$W/p^hW$, the image of the whole regular matrix is $\reg(\Theta P)\reg(\Theta Q)$ by
\cref{lem:reduction}(b), with $\Theta$ the truncated evaluation at the $\bar y_x$, so every minor of
order $t+1$ of it vanishes by the Cauchy--Binet formula. Hence $\iota(\delta)\in p^hW$ for all $h$, and
$\delta=0$ by the Krull intersection theorem in $W$. (c) Take $\iota\colon R\to O$ with
$O=K$ if $p1_R=0$ and from \cref{prop:principal} with $x=p1_R$ otherwise, and $M=\iota_*F$; the two identities
of~\cite{B0176} used in (b) give $\irk M=\irk F_K$, and \cref{lem:reduction}(d) gives $\lambda^O_U(M)=\lambda_U(F)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:E}(2) to (5)]
Let first $R$ be as in \cref{thm:E}(3), $F\in\Mat{\Ser RX}ac$ and $r=\irk F$; then $p1_R\in\mm_R$. We
show $\lambda_U(F)\le r$ and $\lambda_U(F)\to r$. The bound is \cref{prop:upper}, as $\irk F_K=r$ by the
principal rank identity of~\cite{B0176}. Let $s<r$ and $\varepsilon=(r-s)/2$.

\emph{Step 1 (full submatrix).} Some $r\times r$ submatrix $F'$ of $F$ has $\irk F'=r$. Over $K$
choose columns one at a time while one raises the inner rank. If no further column increases the rank
$r'$ of the selected columns, each remaining column belongs to some width-$r'$ left factor of the
selected matrix. The common left factor lemma of~\cite{B0176} for a finite family puts all these columns in one
such factor, so the entire matrix has rank $r'$, and $r'=r$. Do the same for rows on the transpose with
reversed words, and return to $R$ by the principal rank identity. Regular matrices of submatrices are
submatrices, so $\lambda_U(F')\le\lambda_U(F)$.

\emph{Step 2 (scalar case).} For $0\ne f\in\Ser RX$ and $\varepsilon'>0$, eventually
$\lambda_U((f))\ge1-\varepsilon'$. Write $f=\cst\sigma g$ with $\sigma$ generating the ideal of the
coefficients of $f$; the reduction $\bar g$ over the residue field $\kappa$ is nonzero, since otherwise
$\sigma\in\sigma\mm_R$. By \cref{lem:facts}(b), $\lambda_U((f))=\lambda_U((g))$. Let $v$ be a shortest
word with $\cf v{\bar g}\ne0$, $d=\card v$, $J$ its letters, $m>\max\{d,d/\varepsilon'\}$, and
$\psi\colon\Ser\kappa X\to\End_L(L^m)$, over $L=\Frac\kappa[t_{l,x}:l\in\N,x\in X]$, the evaluation of
\cref{lem:evaluation} with $I=0$ at the operators $(X_xz)_l=t_{l,x}z_{l+1}$ for $x\in J$ and $l+1<m$,
and $0$ otherwise; products of $m$ of them vanish. Then
\[
(\psi(\bar g)z)_l=\sum_{0\le n<m-l}H_n(l)z_{l+n},\qquad
H_n(l)=\sum_{w\in J^n}\cf w{\bar g}\prod_{c<n}t_{l+c,w_c};
\]
distinct words give distinct monomials, so $H_n(l)=0$ for $n<d$ and $H_d(l)\ne0$ for $0\le l<m-d$. If
$\psi(\bar g)z=0$ and $z_l=0$ for $l<d$, the equations at $l=j-d$ give $z_j=0$ for $j=m-1,\dots,d$ in
turn. Hence $\dim\im\psi(\bar g)\ge m-d$, and \cref{lem:test-lower}(a) gives eventually
$m-d\le\lambda_U((g))\,m$, while $d<\varepsilon'm$.

\emph{Step 3 (full squares).} Let $n\ge2$, $F''\in\Mat{\Ser RX}nn$ and $\phi\colon R\to k$ a
homomorphism into a field of characteristic $p$ with $\irk\phi_*F''=n$. Step~4 over $k$ at tolerance
$\varepsilon$ gives data as in \cref{lem:test-lower}(b) with $(n-\varepsilon)m<q$, so eventually
$\lambda_U(F'')>n-\varepsilon$. If $p1_R=0$ and $\irk F''=n$, take $\phi\colon R\to K$, as
$\irk F''_K=n$ by the principal rank identity; the case $p1_R\ne0$ is Step~5.

\emph{Step 4 (integral minor).} Let $R$ be a principal ideal domain that is local, complete and
separated for $\mm_R$, with $p1_R\in\mm_R$, let $n\ge2$, $F\in\Mat{\Ser RX}nn$ with $\irk F=n$ and
$\varepsilon>0$ with $R$ a field or $\varepsilon=1$. There are $m,q,l\in\N$, a finite $J\subseteq X$,
a ring homomorphism $\psi\colon\Ser RX\to\Mat Rmm$ with $\psi(\cst s)=sI_m$ for $s\in R$ and $\psi(f)=0$
whenever $\cf wf=0$ for all words $w$ on $J$ of length less than $l$, and maps $i,j$ from $\nset q$ to the
row and column indices of $\blk_\psi F$ with $(n-\varepsilon)m<q$ and
$\det((\blk_\psi F)_{i(s),j(t)})_{s,t<q}\ne0$.

By the principal rank identity and the finite subalphabet theorem of~\cite{B0176} some finite $J$ has
$\irk(F|_J)=n$; composing with restriction, let $X$ be finite. \Cref{thm:F}(2) for $F_K$ gives such
$\psi_K\colon\Ser KX\to\Mat Kmm$ with cutoff $l$ and $(n-\varepsilon)m<q=\rank\blk_{\psi_K}F_K$. Let
$\varphi$ be $\psi_K$ on $\Ser RX$, $M$ the $R$-span of the vectors $\varphi(\delta_w)e_j$, $\card w<l$,
$j<m$, with $\delta_w$ the word $w$ as a series. As $\varphi(f)=\sum_{\card w<l}\cf wf\,\varphi(\delta_w)$,
$M$ contains every $\varphi(f)e_j$, hence $e_j=\varphi(1)e_j$, and
$\varphi(f)\varphi(\delta_w)e_j=\varphi(f\delta_w)e_j$, so $M$ is a full lattice invariant under every
$\varphi(f)$, free of rank $m$ over the principal ideal domain $R$. For $\Gamma$ with a basis of $M$ as
columns, $\varphi(f)\Gamma=\Gamma\theta(f)_K$ defines a ring homomorphism $\theta$ into $\Mat Rmm$ with
the same constants and vanishing, and with $T$ block diagonal with blocks $\Gamma$,
$(\blk_\varphi F)T=T(\blk_\theta F)_K$. So $(\blk_\theta F)_K$ has rank $q$ and a nonzero $q$-minor,
already nonzero over $R$; take $\psi=\theta$.

\emph{Step 5 (integral squares).} If $p1_R\ne0$, $n\ge2$, $F\in\Mat{\Ser RX}nn$ with $\irk F=n$ and
$\varepsilon>0$, then eventually $n-\varepsilon\le\lambda_U(F)$. Step~4 with $\varepsilon=1$ gives $\psi$
and a $q$-minor $\delta\ne0$ of $\blk_\psi F$ with $q>(n-1)m$. For a generator $\pi\ne0$ of $\mm_R$,
$\pi^h\nmid\delta$ for some $h$ as $\bigcap_h\mm_R^h=0$. Reduction to $\Ser\kappa X$, $\kappa$ the residue
field, is onto with kernel $\cst\pi\Ser RX$. \Cref{prop:lifting}(b) with $S=\Ser RX$, $T=\Ser\kappa X$,
$s=\cst\pi$, $\phi=\psi$, $t=\pi$ and $N=n-1$ gives $d$ and $B\in\Mat{\Ser RX}{n+d}{n+d}$ whose residue
image has inner rank $n+d$, as it exceeds $n-1+d$. The rank bound of \cref{prop:lifting}(b) for
$f\mapsto\reg((i\Phi f)_U)$ reads $\lambda_U(B)\le\lambda_U(F)+d$, and Step~3 for $B$ and the residue map
gives eventually $n+d-\varepsilon\le\lambda_U(B)$.

\emph{Conclusion for \textup{(3)} and \textup{(4)}.} By Step~1 it suffices that eventually
$\lambda_U(F')\ge r-\varepsilon$: for $r=0$ trivially, for $r=1$ by Step~2, as $F'=(f)$ with $f\ne0$,
and for $r\ge2$ by Step~3. So $\lambda_U(F)\le\irk F$ and $\lambda_U(F)\to\irk F$ for every
$F\in\Mat{\Ser RX}ac$. For $D=\Phi F$ over $\cg RG$ (\cref{thm:E}(1)), $\irk D=\irk F$ as $\Phi$ is an
isomorphism, so $\rho_U(iD)=\lambda_U(F)$ gives $\Net(iD,\irk D)$ and $\Bnd(iD,\irk D)$. If $sA=iD$ and
$D=\Phi F$, then $F=PQ$ gives $A=(s^{-1}i\Phi P)(i\Phi Q)$, so $\irk A\le\irk F$, and $\rho_U(A)=\lambda_U(F)$
with $\rho_U(A)\le\irk A$ gives $\Net(A,\irk A)$ and $\Bnd(A,\irk A)$. For (4), $\Ser RX$ is a Sylvester
domain by the theorem of~\cite{B0176} for principal ideal domains, and the isomorphism of \cref{thm:E}(1)
preserves inner ranks and nontriviality.

\emph{Proof of \textup{(2)}.} Let $e=\Phi^{-1}$ for $I=\mm_R$, and clear by \cref{lem:facts}(b). For
$sA=iD$ and $F'=e(D)$, $F=F'_K$ and $\rho_U(A)=\lambda_U(F')$. \Cref{prop:upper}(c) and the conclusion
above over $O$ give $\Net(A,d)$, and \cref{prop:upper}(a),(b) give $\Bnd(A,d)$. Restriction maps
factorizations, and the finite subalphabet theorem of~\cite{B0176} gives a finite $J$ with $\irk(F|_J)=d$.

\emph{Proof of \textup{(5)}.} Let $\iota\colon R\to S$ be $R\to K$ if $p1_R=0$ and given by
\cref{prop:principal}(a) with $x=p1_R$ otherwise; this gives the ring $O=S$ and the injective
homomorphism, and the clearing $sA=iD$ exists by \cref{lem:facts}(b). By \cref{lem:facts}(b),(c),
$\rho_U(i\iota_*D)=\rho_U(A)$, and likewise for every $O,f,s,D$ of clause (5); (3) over $S$ gives $\Net(A,d)$
and $\Bnd(A,d)$ for $d=\irk\iota_*D$, and over $O$ the limit $\irk f_*D$ of the same net, unique as open
normal subgroups exist. Hence $d\le\irk A$ by \cref{lem:facts}(b), and $d$ is the least upper bound of the
$\rho_U(A)$. A nonzero entry of $A$ gives one of $\iota_*D$, as $\iota$ is injective coefficientwise, so
$d\ge1$ for $A\ne0$, while $d=0$ for $A=0$; hence also $d=\irk A$ if $\irk A\le1$. As $A=I_aA=AI_c$,
$\irk A\le\min(a,c)$, so $d\le\min(a,c)$, and $d=1$ if $A\ne0$ and ($a=1$ or $c=1$). Under the
hypotheses of (3), every clearing $sA=iD$ has $\irk_{\Lam R}A=\irk_{\cg RG}D=\irk_{\Lam R}iD$, as all three
are limits of one net by (3) and \cref{lem:facts}(b). Under those of (2), for the isomorphism $e$ of (2),
any two clearings $sA=iD$ and $s'A=iD'$ give the same inner rank of the images of $e(D)$ and $e(D')$ over
$\Ser KX$, both being the limit of $\rho_U(A)$ by (2).
\end{proof}

\begin{corollary}\label{cor:coefficients}
Let $p$ be a prime and $G$ a pro-$p$ group.
\begin{enumerate}[label=(\alph*)]
\item Let $G$ have a convergent free basis indexed by a set $X$. Then $\cg{\Zp}G$ is a Sylvester domain
and the assertions on $D$ and $A$ in \cref{thm:E}(3) hold for $R=\Zp$; the same holds for the valuation
ring $\mathcal O_K$ of every nonarchimedean local field $K$ (a locally compact field whose topology is
defined by a nontrivial valuation given up to equivalence, with a compatible uniform structure) whose
residue field has characteristic $p$.
\item Let $R$ be a domain, $k$ a field of characteristic $p$ in the fourth universe and
$\phi\colon R\to k$ a homomorphism. If $D\in\Mat{\cg RG}ac$ and $t\in\RR$ satisfy $\rho_U(iD)\le t$ for
every $U$, there is $l\in\RR$ with $\Net(i\phi_*D,l)$, $l$ the least upper bound of
$\{\rho_U(i\phi_*D)\}$, and $l\le t$. If $R$ is Noetherian, $p1_R$ is not a unit and $G$ has a
convergent free basis indexed by a set $X$, every $A\in\Mat{\Lam R}ac$ has $d\in\N$ with $\Net(A,d)$
and $d$ the least upper bound of $\{\rho_U(A)\}$ such that for every field $k'$ of characteristic $p$ in
the fourth universe, every homomorphism $\phi'\colon R\to k'$, every $s\in R\setminus\{0\}$ and every $D$
with $sA=iD$ there is $l\in\RR$ with $\Net(i\phi'_*D,l)$ and $l\le d$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The rings $\mathcal O_K$ and $\Zp$ are local principal ideal domains, complete and separated for
their maximal ideals, with $p\in p\Zp=\mm_{\Zp}$, so \cref{thm:E}(3),(4) apply. (b) By
\cref{lem:facts}(c), $\rho_U(i\phi_*D)\le\rho_U(iD)\le t$, and by \cref{prop:monotone}(b) over $k$ these
ranks converge to their supremum. For the second assertion take $d$ from \cref{thm:E}(5); a clearing has
$\rho_U(iD)=\rho_U(A)\le d$ by \cref{lem:facts}(b), so the first assertion applies.
\end{proof}

\section{Congruence ranks and elementary divisors}\label{sec:smith}


This section proves \cref{thm:C} and the last assertion of \cref{thm:D}(3). A Smith factor associated
to $s^i$ contributes $h-i$ to the length of the image modulo $s^h$ and $1$ to the congruence rank at
precision $h>i$. The border of a lifted factorization bounds the congruence ranks at precision $h+1$ by
those of the border at precision $h$ from both sides. The limiting congruence ranks lie in $q^{-1}\N$, with $q$ as in \cref{thm:C}, and
stabilize, as the precision increases, at the limiting ordinary rank.

\begin{definition}\label{def:congruence}
Let $R$ be a commutative local ring with residue field $\kappa$, $s\in R$, $G$ a compact group,
$D\in\Mat{\cg RG}ac$ and $h\in\N$. Let $Y=\reg(D_U)$, a matrix over $R$ with $aq_U$ rows and $cq_U$
columns, and for $x\in R^{cq_U}$ let $\bar x\in\kappa^{cq_U}$ be its reduction. The \emph{congruence
rank} is
\[
c_h(D,U)=\frac{cq_U-\dim_\kappa\spn_\kappa\{\bar x: x\in R^{cq_U},\ Yx=s^hy\text{ for some }
y\in R^{aq_U}\}}{q_U},
\]
and $\ell_h(D,U)\in\N\cup\{\infty\}$ is the length over $R$ of the image of
$R^{cq_U}\to R^{aq_U}/s^hR^{aq_U}$, $x\mapsto Yx+s^hR^{aq_U}$; $\toNat$ sends $\infty$ to $0$ and fixes
natural numbers. For a matrix $Y$ over $R$ with rows indexed by a set $I$ and columns by a finite set,
a finite multiset $E$ of natural numbers is an \emph{elementary exponent multiset} of $Y$ if there are
$n\in\N$, a basis $(v_i)_{i\in I}$ of $R^I$, an injective map $f\colon\nset n\to I$, elements
$a_0,\dots,a_{n-1}\in R$ such that $(a_jv_{f(j)})_{j<n}$ is a basis of the image of $Y$, and natural
numbers $d_0,\dots,d_{n-1}$ with $a_j$ associated to $s^{d_j}$ and $E=\{d_0,\dots,d_{n-1}\}$. Thus the
elements of $E$ correspond to the nonzero entries $a_j$ of a Smith form of $Y$; zero entries are not
counted. For a finite multiset $e$ of natural numbers and $h\in\N$, $\mult eh$ is the multiplicity of $h$
in $e$, $\expC eh=\#\{i\in e:i<h\}$, $\expT eh=\#\{i\in e:i\ge h\}$ and $\expL eh=\sum_{i\in e}(h-i)$,
all counted with multiplicity.
\end{definition}

Let $R$ be a local ring with maximal ideal $\mm$ and residue field $\kappa$, $s\in R$, and
$x\mapsto\bar x$ reduction modulo $\mm$. For a matrix $Y$ over $R$ with rows indexed by a set $I$ and
columns by a finite set $J$, and $h\in\N$, the $\bar x$ with $x\in R^J$ and $Yx\in s^hR^I$ form a
subspace $K_h(Y)\subseteq\kappa^J$; put $t_h(Y)=\card J-\dim K_h(Y)$ and let $\ell_h(Y)\in\N\cup\{\infty\}$
be the length of the image of $R^J\to R^I/s^hR^I$. Then $c_h(D,U)=t_h(\reg(D_U))/q_U$ and
$\ell_h(D,U)=\ell_h(\reg(D_U))$.

\begin{lemma}\label{lem:smith-finite}
Let $R$, $s$ and $Y$ be as above, with rows of $Y$ indexed by $I$ and columns by the finite set $J$.
\begin{enumerate}[label=(\arabic*)]
\item $t_0(Y)=0$, and $t_h(Y)\le t_{h'}(Y)$ for $h\le h'$. If $I$ is finite, $s\in\mm$ and every
element of $\mm$ is divisible by $s$, then $t_1(Y)=\rank_\kappa\bar Y$.
\item If $R$ is a domain, $s\ne0$, $s\in\mm$ and every element of $\mm$ is divisible by $s$, then $\ell_h(Y)=\sum_{j=1}^ht_j(Y)$ for every $h\in\N$.
\item Let $R$ be a discrete valuation ring. Every elementary exponent multiset $E$ of $Y$ satisfies
$\card E=\rank_{\Frac R}Y$. If $s$ is irreducible and $I$ is finite, then $Y$ has an elementary exponent
multiset, any two of them are equal, and every such $E$ satisfies
$\ell_h(Y)=\expL Eh$ and $t_h(Y)=\expC Eh$ for every $h\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $h\le h'$ and $Yx\in s^{h'}R^I$, then $Yx\in s^hR^I$, so $K_{h'}(Y)\subseteq K_h(Y)$; vectors over
$\kappa$ lift, so $K_0(Y)=\kappa^J$, and $K_1(Y)=\ker\bar Y$ as $sR^I=\mm R^I$. (2) With
$D_h=\{x:Yx\in s^hR^I\}$, multiplication by $s\ne0$ embeds $R^J/D_h$ into $R^J/D_{h+1}$ with cokernel
$\kappa^J/K_{h+1}(Y)$ by reduction; add lengths. (3) A basis $(a_jv_{f(j)})_j$ of the image remains
independent after passing to the fraction field and spans the image there, so $\card E=\rank_{\Frac R}Y$.
Now let $I$ be finite and $s$ irreducible. Smith normal form over the discrete valuation ring $R$ gives
such a basis, with every nonzero diagonal entry associated to a unique power of $s$. An element
$\sum_jy_ja_jv_{f(j)}$ of the image lies in $s^hR^I$ if and only if $y_j\in\mm^{h-d_j}$ for every $j$, so
the image of $R^J$ in $R^I/s^hR^I$ is the direct sum of the modules $R/\mm^{h-d_j}$ and
$\ell_h(Y)=\sum_j(h-d_j)=\expL Eh$. Taking first differences with (2) and
$\expL E{h+1}=\expL Eh+\expC E{h+1}$ gives $t_h(Y)=\expC Eh$, and second differences give
$\mult Eh=t_{h+1}(Y)-t_h(Y)$, which determines $E$.
\end{proof}

\needspace{10\baselineskip}
\begin{lemma}\label{lem:border-congruence}
Let $R$ be a local domain and $s\in\mm$ with $s\ne0$ such that every element of $\mm$ is divisible by
$s$, and let $h>0$.
\begin{enumerate}[label=(\arabic*)]
\item Let $I,J,K$ be finite sets, $D\in R^{I\times J}$, $P\in R^{I\times K}$, $Q\in R^{K\times J}$,
$F=sD+PQ$, $B=\left(\begin{smallmatrix}D&P\\-Q&sI_K\end{smallmatrix}\right)$, $r=\card K$ and
$t=t_1(F)$. Then
$t_{h+1}(F)+2t\le t_h(B)+r$ and $t_h(B)+t\le t_{h+1}(F)+2r$.
\item Let $G$ be a compact group, $M,D\in\Mat{\cg RG}ac$, $P\in\Mat{\cg RG}ar$ and
$Q\in\Mat{\cg RG}rc$ with $M=sD+PQ$, and
$B=\left(\begin{smallmatrix}D&P\\-Q&sI_r\end{smallmatrix}\right)\in\Mat{\cg RG}{a+r}{c+r}$. For every $U$,
\[
c_{h+1}(M,U)+2c_1(M,U)\le c_h(B,U)+r,\qquad c_h(B,U)+c_1(M,U)\le c_{h+1}(M,U)+2r.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $U'=K_{h+1}(F)$, $V=K_h(B)$, $W=\ker\bar P$, and let $E'\subseteq\kappa^J\times\kappa^K$ be the
subspace of the $(\bar x,\bar b)$ with $Fx+s^hPb\in s^{h+1}R^I$, with projections $X,Y$ to the factors.
As $\bar F=\bar P\bar Q$, $t\le\min(\rank\bar P,\rank\bar Q)$ by \cref{lem:smith-finite}(1), and
$\rank\bar P+\dim W=r$. If $(\bar x,\bar z)\in V$, with $Dx+Pz=s^ha$ and $-Qx+sz=s^hb$, then
$Fx+s^hPb=s^{h+1}a$, so the first projection $L$ of $V$ maps into $\im X$; if moreover $\bar x=0$, then
$\bar P\bar z=0$, so $\ker L$ embeds into $W$. For $v\in R^J$, $x=-s^hv$ and $b=Qv$ give
$Fx+s^hPb=-s^{h+1}Dv$, so $(0,\bar Q\bar v)\in E'$ as $h>0$ and $\rank\bar Q\le\dim\ker X$. If
$(\bar x,\bar b)\in E'$ and $\bar b=0$, then $b\in sR^K$ and $\bar x\in U'$, so $\dim\ker Y\le\dim U'$.
With $\dim\im Y\le r$,
\[
\dim V\le\dim\im X+\dim W=\dim\im Y+\dim\ker Y-\dim\ker X+\dim W\le\dim U'+2r-2t.
\]
Conversely, if $Fx=s^{h+1}y$ then $\bar P\bar Q\bar x=0$, so $\bar Q$ maps $U'$ into $W$; if moreover
$Qx=sz$, cancelling $s$ in $s(Dx+Pz)=Fx$ gives $(\bar x,\bar z)\in V$. Hence
$\dim U'\le\dim W+\dim V\le r-t+\dim V$. Insert $t_{h+1}(F)=\card J-\dim U'$ and
$t_h(B)=\card J+r-\dim V$.

(2) After a permutation of rows and columns, $\reg(B_U)$ is the matrix of (1) for $\reg(D_U)$,
$\reg(P_U)$, $\reg(Q_U)$ and $\card K=rq_U$, and $\reg(M_U)=s\reg(D_U)+\reg(P_U)\reg(Q_U)$, since $\reg$
is multiplicative and sends $s$ to $sI$. Permutations preserve $t_h$; apply (1) and divide by $q_U$.
\end{proof}

We say that $c_h(M,\cdot)$ \emph{tends to $d\in\RR$ along chains} if $c_h(M,U_n)\to d$ for every separating chain $(U_n)$ of $G$.

\begin{proposition}\label{prop:stabilization}
Let $R$ be a local ring, $s\in\mm$ such that every element of $\mm$ is divisible by $s$, let $G$ be a compact group with
$\Hyp(G,\kappa)$, and let $M\in\Mat{\cg RG}ac$.
\begin{enumerate}[label=(\arabic*)]
\item $c_1(M,\cdot)$ tends to $\irk_{\cg\kappa G}\bar M$ along chains.
\item Let $R$ be a domain, $s\ne0$, let $G$ have a separating chain, and let $m\in\N$ with
$\rho_U(iM)\le m$ for every $U$. For every $h\in\N$ there is $d\in\N$ with $d\le m$ such that
$c_h(M,\cdot)$ tends to $d$ along chains.
\item Let $R$ be a Noetherian domain, $s\ne0$, and let $m\in\N$ with $\Chn(iM,m)$ and $\Bnd(iM,m)$. There
is a weakly increasing $d\colon\N\to\N$ with $d_h=m$ for all large $h$ such that $c_h(M,\cdot)$ tends
to $d_h$ along chains for every $h$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As reduction commutes with $\reg$, $c_1(M,U)=\rho_U(i\bar M)$ by \cref{lem:smith-finite}(1); use $\Hyp(G,\kappa)$.

(2) Fix a separating chain and induct on $h$, for all $a,c,M,m$. For $h=0$, $d=0$; for $h=1$, (1) gives
$d=\irk\bar M\le m$ as $\rho_U(i\bar M)\le\rho_U(iM)$ by \cref{lem:facts}(c). Let $h>0$ and
$r=\irk\bar M$. By \cref{lem:residue-lifts}(b),(c), applied with the fixed chain, the residue map
$\cg RG\to\cg\kappa G$ is surjective with kernel $s\cg RG$; so a
factorization of $\bar M$ of width $r$ lifts, and $M=sD+PQ$. For the border $B$ of
\cref{lem:border-congruence}(2), $\rho_U(iB)\le m+r$ by \cref{lem:border}, so by induction
$c_h(B,\cdot)$ tends along chains to some $d'\le m+r$. By \cref{lem:border-congruence}(2),
$c_{h+1}(M,U)$ lies between $c_h(B,U)+c_1(M,U)-2r$ and $c_h(B,U)+r-2c_1(M,U)$, which both tend to
$d'-r$ by (1). Nonnegativity gives $d'\ge r$; take $d=d'-r$.

(3) Without a separating chain $d_h=m$ will do. Otherwise (2) gives $d_h\le m$, weakly increasing by
\cref{lem:smith-finite}(1), so $d=0$ if $m=0$. Let $m>0$ and $N=m-1$. Claim: if $\rho_U(iM)>N$, then $c_l(M,\cdot)$ tends
along chains to some number greater than $N$, for some $l>0$. Indeed $\reg(M_U)$ has a square submatrix of
size greater than $Nq_U$ with determinant $\delta\ne0$, so $s^n\nmid\delta$ for some $n$ by Krull's
intersection theorem. Induct on $n$, for all $a,c,M,N$; the case $n=0$ is impossible since $1\mid\delta$. If $N<\irk\bar M$, take
$l=1$. Otherwise $r=\irk\bar M\le N$; write $M=sD+PQ$ as in (2) and add the $rq_U$ rows and columns of
the border block of $\reg(B_U)$ to the submatrix. Its size exceeds $(N+r)q_U$, and $s$ times its
determinant divides $\delta$ by \cref{lem:border}, as $rq_U$ is less than the old size; so $s^{n-1}$
does not divide its determinant. By induction $c_l(B,\cdot)$ tends to some $d>N+r$, and the squeeze of
(2) gives $c_{l+1}(M,\cdot)\to d-r>N$. Now $\Chn(iM,m)$ gives $U$ with $\rho_U(iM)>N$, so $d_l>m-1$ for
some $l$, and $m\le d_l\le d_h\le m$ for $h\ge l$.
\end{proof}


\begin{proof}[Proof of the last assertion of \cref{thm:D}(3)]
Let $G$ have a separating chain and $\Hyp(G,\kappa)$, let $\pi$ be irreducible, so $\mm=\pi R$ with
$\pi\ne0$, take $s=\pi$, and fix $q>0$. For a matrix $M$ over $\cg RG$ call a finite multiset $e$ a
\emph{limit multiset} of $M$ at $q$ if, along the net, $\rho_U(iM)\to\card e/q$ and
$c_h(M,U)\to\expC eh/q$ for every $h$, and there is a family $(E_U)_U$ of elementary exponent multisets
$E_U$ of $\reg(M_U)$ with $\toNat\ell_h(M,U)/q_U\to\expL eh/q$, $\mult{E_U}h/q_U\to\mult eh/q$ and
$\expT{E_U}h/q_U\to\expT eh/q$ along the net for every $h$. The multiset assertion of \cref{thm:D}(3) is
that every $M$ has exactly one limit multiset at $1$.

\emph{Step 1.} Let $e$ be a finite multiset with $\Chn(iM,\card e/q)$ such that $c_h(M,\cdot)$ tends to
$\expC eh/q$ along chains for every $h$. Choose elementary exponent multisets $E_U$ of $\reg(M_U)$ by
\cref{lem:smith-finite}(3); then $\rho_U(iM)=\card{E_U}/q_U$, $c_h(M,U)=\expC{E_U}h/q_U$ and
$\toNat\ell_h(M,U)=\sum_{j=1}^h\expC{E_U}j$. Along every separating chain
$\toNat\ell_h(M,U)/q_U\to\expL eh/q$, $\mult{E_U}h/q_U=c_{h+1}(M,U)-c_h(M,U)\to\mult eh/q$, and, if all
elements of $e$ are less than $N$, $\expT{E_U}N/q_U=\rho_U(iM)-c_N(M,U)\to0$, as
$\expC Eh+\expT Eh=\card E$.

\emph{Step 2.} Let every $M$ have such an $e$. By \cref{lem:chains}(a), convergence to one limit along
all separating chains is convergence along the net, so $\Net(iM,\card e/q)$ and the congruence, length
and multiplicity limits hold along the net, and subtracting $c_h(M,U)$ from $\rho_U(iM)$ gives
$\expT{E_U}h/q_U\to\expT eh/q$; so $e$ is a limit multiset of $M$ at $q$. Any other limit multiset $f$
has $\expC fh=\expC eh$ for all $h$ by uniqueness of limits and $q>0$, hence
$\mult fi=\expC f{i+1}-\expC fi=\mult ei$.

\emph{Step 3.} For $q=1$, \cref{prop:residual} gives $m$ with $\Chn(iM,m)$ and $\Bnd(iM,m)$, and
\cref{prop:stabilization}(3) gives $d$, with $d_0=0$ as $c_0(M,U)=0$. The multiset $e$ in which $h$ has
multiplicity $d_{h+1}-d_h$ is finite, $\card e=m$ and $\expC eh=d_h$, so Steps 1 and 2 give exactly one
limit multiset at $1$; \cref{prop:stabilization}(1) and \cref{lem:chains}(a) give
$c_1(M,U)\to\irk_{\cg\kappa G}\bar M$ along the net.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}]
In the terms of the preceding proof, the first assertion of \cref{thm:C}(1) is that every $M$ has
exactly one limit multiset $e$ at $q=1$.

(1) A pro-$p$ group $G$ with $\Famc(G)$ has a separating chain by \cref{lem:chains}(c), and $\Hyp(G,k)$
for every field $k$ of characteristic $p$ by \cref{lem:facts}(a) and the net limits of \cref{thm:E}(3)
(for a countable convergent free basis) and of \cref{thm:B} (in the other two cases). So \cref{thm:D}(3)
applies and gives the limit multiset $e$ and $c_1(M,U)\to\irk\bar M$. As $\expC e1=\mult e0$, uniqueness
of limits gives $\mult e0=\irk\bar M$. Let $(E_U)$ be a family as in (1) and $N$ an integer above every
element of $e$, with $N=1$ if $e$ is empty. Split each sum at $N$: below $N$ the finitely many terms
$\mult{E_U}i/q_U$ converge to $\mult ei/q$, and the rest is at most $\lambda\expT{E_U}N/q_U$ in absolute
value for $\lvert f\rvert\le\lambda$, respectively at most $\expT{E_U}N/q_U$ since $\mult ei=0$ for $i\ge N$;
both tend to $\expT eN/q=0$.

(2) A complete discrete valuation ring satisfies the hypotheses of \cref{thm:E}(3), which gives
$\Net(iM,\irk_{\cg RG}M)$; as $\Net(iM,\card e)$ by (1), uniqueness of limits gives $\card e=\irk M$.

(3) As in (1), $H$ has a separating chain and $\Hyp(H,\kappa)$, and then $G$ has one by
\cref{lem:chains}(d). Let $q=\idx GH$ and let $B\in\Mat{\cg RH}{aq}{cq}$ have in row $(\alpha,i)$ and column
$(\beta,j)$ the element $y$ of \cref{lem:coset}(a) in \cref{sec:rank} for $x=M_{\alpha\beta}$ and $r_i,r_j$. For
$U\subseteq H$, $\reg(B_{H\cap U})$ is $\reg(M_U)$ with rows and columns permuted, as
$(r_i\iota_U(h))(r_j\iota_U(h'))^{-1}=r_i\iota_U(hh'^{-1})r_j^{-1}$ and $(i,h)\mapsto r_i\iota_U(h)$ is
a bijection onto $Q_U$; with $q_U=q\idx H{H\cap U}$ this gives $\rho_U(iM)=\rho_{H\cap U}(iB)/q$ and
$c_h(M,U)=c_h(B,H\cap U)/q$. By \cref{prop:residual} over $H$ and Step~3 of the preceding proof there is
a multiset $e'$ with $\Chn(iB,\card{e'})$ such that $c_h(B,\cdot)$ tends to $\expC{e'}h$ along chains of $H$.
For a separating chain $(U_n)$ of $G$, eventually $U_n\subseteq H$, and $(H\cap U_n)$ is a separating
chain of $H$; so $\Chn(iM,\card{e'}/q)$ and $c_h(M,\cdot)$ tends to $\expC{e'}h/q$ along chains. Steps~1
and~2 of the preceding proof, which use only a separating chain of $G$ and $q>0$, show that every $M$ has
exactly one limit multiset at $q$, and the bounded sums and the total variation follow as in (1).
\end{proof}

\section{Restriction, denominators and consequences}\label{sec:rank}


This section compares a matrix over the whole group with its restriction to an open subgroup, proves
\cref{thm:A}, and derives the uniqueness, homology, denominator and torsion consequences.

\subsection{Restriction to an open subgroup}

Let $G$ be a compact Hausdorff group and $H$ a compact open subgroup. For $U\subseteq H$ let
$H\cap U$ be the corresponding open normal subgroup of $H$, $\iota_U\colon H/(H\cap U)\to Q_U$ the
induced map, and $\rho^H$ the normalized rank over $H$; $\Net$, $\Chn$, $\Bnd$ for $H$ refer to its open
normal subgroups.

\begin{lemma}\label{lem:coset}
Let $G$ be a compact Hausdorff group, $H\subseteq G$ an open subgroup which is compact, and $e=\idx GH$.
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a commutative ring, number the left cosets of $H$ by $\nset e$ and let $r_i$ be the
chosen representative of the $i$-th one. For $i,j<e$ and $x\in\cg RG$ there is $y\in\cg RH$ with
$\cf h{y_{H\cap U}}=\cf{r_i\iota_U(h)r_j^{-1}}{x_U}$ for all $U\subseteq H$ and $h\in H/(H\cap U)$.
\item Let $R$ be a domain. For every $A\in\Mat{\cg RG}ac$ there is $P\in\Mat{\cg RH}{ae}{ce}$ with
$\rho_U(iA)=\rho^H_{H\cap U}(iP)/e$ for every $U\subseteq H$.
\item Every open normal subgroup of $H$ contains $H\cap U$ for some open normal subgroup $U\subseteq H$
of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $U\subseteq H$, $(i,h)\mapsto r_i\iota_U(h)$ is a bijection $\nset e\times H/(H\cap U)\to Q_U$,
so the coefficient map $\pi^U_{ij}$ of the display commutes with transition maps. An open normal $W$ of
$H$ is clopen in $G$ and contains $H\cap U_W$ for an open normal $U_W\subseteq H$ of $G$, which proves (c); the images of
$\pi^{U_W}_{ij}(x_{U_W})$ in $R[H/W]$ agree by common refinements and form $y$. (b) Put the element of
(a) for $x=A_{\alpha\beta}$ at $(e\alpha+i,e\beta+j)$. As
$(r_i\iota_U(h))(r_j\iota_U(h'))^{-1}=r_i\iota_U(hh'^{-1})r_j^{-1}$, $\reg(P_{H\cap U})$ is $\reg(A_U)$
with rows and columns permuted, and $q_U=e\,\idx H{H\cap U}$.
\end{proof}

By \cref{lem:coset}(c), $U\mapsto H\cap U$ tends to the bottom, and, applied to $W=H$, eventually
$U\subseteq H$.

\begin{proposition}\label{prop:index-transfer}
Let $R$ be a domain, $G$ a compact Hausdorff group, $H$ a compact open subgroup, $e=\idx GH$ and
$A\in\Mat{\Lam R}ac$.
\begin{enumerate}[label=(\arabic*)]
\item If for every $P\in\Mat{\cg RH}{ae}{ce}$ there is $d\in\N$ with $\Chn(iP,d)$ for $H$, then
$\Chn(A,d/e)$ for some $d\in\N$.
\item The same holds with $\Net$ in place of $\Chn$.
\item Let $p$ be a prime, let $R$ be a Noetherian local domain whose residue field has characteristic
$p$, and let $H$ be pro-$p$ with a convergent free basis indexed by a set $X$. Then there is $d\in\N$ with
$\Net(A,d/e)$ and $\rho_U(A)\le d/e$ for every $U\subseteq H$.
\end{enumerate}
\end{proposition}

\begin{proof}
Clear $sA=iD$ by \cref{lem:facts}(b) and take $P$ from \cref{lem:coset}, so that
$\rho_U(iD)=\rho_{H\cap U}(iP)/e$ for $U\subseteq H$. (1) Without chains $d=0$ serves; a chain $(U_n)$ gives
the chain $(H\cap U_n)$ of $H$, and $U_n\subseteq H$ eventually by \cref{lem:facts}(a). (2) Compose with
$U\mapsto H\cap U$. (3) As $p1_R\in\mm_R$, \cref{thm:E}(5) gives $\Net(iP,d)$ and $\Bnd(iP,d)$ on $H$.
\end{proof}

\begin{corollary}\label{cor:index}
Let $G$ be a pro-$p$ group with $\Vir(G)$, $H$ a compact open subgroup with $\Ext(H)$, $k$ a field of
characteristic $p$ and $q=\idx GH$, with the cosets of $H$ enumerated by $\nset q$ as in \cref{sec:split}. If
$B\in\Mat{\cg kH}{aq}{cq}$ is a coset restriction of $A\in\Mat{\cg kG}ac$, then $\irk B=q\irk A$.
\end{corollary}

\begin{proof}
$G$ has a separating chain (\cref{lem:chains}), and \cref{thm:B}, for $G$ with its second
alternative and for $H$ with its first, and \cref{lem:facts}(a) give $\Hyp(G,k)$ and $\Hyp(H,k)$. Then
$\Chn(iA,\irk A)$ and $\Chn(iA,\irk B/q)$ (\cref{lem:coset-rank}(c)) give $\irk B=q\irk A$.
\end{proof}

\subsection{One rank for all matrices and its consequences}

Say that \emph{integral limits hold} for $(G,R)$, $R$ a domain and $G$ a compact group, if every matrix
$A$ over $\Lam R$ has some $d\in\N$ with $\Net(A,d)$ and $\Bnd(A,d)$.

\begin{proposition}\label{prop:net-limits}
Let $R$ be a domain and $G$ a compact group.
\begin{enumerate}[label=(\alph*)]
\item Let $q>0$ and let $H$ be a subgroup of $G$ that contains an open normal subgroup. If for all $a,c$
every $A\in\Mat{\Lam R}ac$ has $d_A\in\N$ with $\Net(A,d_A/q)$ and $\rho_U(A)\le d_A/q$ for every
$U\subseteq H$, then $\Rpk(G,R,H,q)$ holds.
\item If integral limits hold for $(G,R)$, then $\Rpk(G,R,G,1)$ holds.
\item Let $G$ be Hausdorff and $H$ a compact open subgroup. If integral limits hold for $(H,R)$, then
$\Rpk(G,R,H,\idx GH)$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Put $\sigma(A)=d_A/q$, and let $W\subseteq H$ be open normal. Each $\rho_U$ is a Sylvester matrix rank
by \cref{prop:monotone}(d), so $\sigma$ is one by \cref{prop:monotone}(f). If $A\ne0$ and $sA=iD$, some
$(D_{ij})_V\ne0$, hence $(D_{ij})_U\ne0$ for $U=V\cap W$, and a nonzero coefficient $\cf x{(D_{ij})_U}$ is a
$1\times1$ minor of $\reg((iD)_U)$ at $((i,x),(j,1))$; so $0<\rho_U(A)\le d_A/q$ and $d_A\ge1$.
\Cref{lem:facts}(b) gives $\sigma(A)\le\irk A$. For $AB=0$, \cref{prop:monotone}(e) gives
$\beta_U(A,B)=b-\rho_U(A)-\rho_U(B)\to b-\sigma(A)-\sigma(B)$; as $\beta_U\ge0$, $d_A+d_B\le bq$ and the
limit is $(bq-d_A-d_B)/q$. The limit of $\rho_U(\blk_\phi P)/d$ is $d_{\blk_\phi P}/(dq)$. If $q=1$,
nonzero $x,y$ with $xy=0$ would give $0\le1-\sigma(x)-\sigma(y)\le-1$, and $1\le\sigma(A)\le\irk A\le1$ if
$0<\irk A\le1$, while $\irk A=0$ forces $A=0$. (b) Apply (a) with $H=G$ and $q=1$. (c) Clear $sA=iM$ by
\cref{lem:facts}(b) and take $P$ from \cref{lem:coset}(b), so that $\rho_U(A)=\rho^H_{H\cap U}(iP)/e$ for
$U\subseteq H$, $e=\idx GH$. As $U\mapsto H\cap U$ tends to the bottom, $d$ with $\Net(iP,d)$ and
$\Bnd(iP,d)$ gives $\Net(A,d/e)$ and $\rho_U(A)\le d/e$ for $U\subseteq H$, and $H$ contains an open normal
subgroup of $G$; apply (a) with $q=e$.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}]
\emph{Step 1 (integral nets).} If $G$ is pro-$p$ with $\Fam(G)$, integral limits hold for $(G,R)$. Let
first $R$ be Noetherian. With a convergent free basis, \cref{thm:E}(5) gives them without any chain.
Under $\Ext(G)$ or $\Vir(G)$, $G$ has a separating chain by \cref{lem:chains}(c), \cref{prop:direct},
respectively \cref{thm:B} with \cref{lem:facts}(a), gives $\Hyp(G,k)$ for all fields $k$ of
characteristic $p$, and \cref{thm:D}(1) gives integral limits. If $R$ has characteristic $p$, the field
$K=\Frac R$ is Noetherian and $p1_K=0$ is not a unit, so integral limits hold for $(G,K)$; clearing
denominators, they descend to $(G,R)$ by \cref{lem:facts}(b),(c).

\emph{Step 2.} Case \textup{(1)} of \cref{thm:A} follows from Step~1 and
\cref{prop:net-limits}(b), case \textup{(2)} from Step~1 for $H$ and \cref{prop:net-limits}(c), and
\textup{(3)} is \cref{prop:monotone}(g).
\end{proof}

\begin{corollary}\label{cor:homology}
\begin{enumerate}[label=(\arabic*)]
\item Let $R$ be a domain, $G$ a compact group, $H$ an open subgroup and $q\in\N$ with $\Rpk(G,R,H,q)$.
There is a Sylvester matrix rank $\sigma$ on $\Lam R$ such that for all $a,c$ and every
$A\in\Mat{\Lam R}ac$: $\Net(A,\sigma(A))$ holds, $\sigma(A)$ is the least upper bound of
$\{\rho_U(A):U\subseteq H\}$, and every $t\in\RR$ with $\Net(A,t)$ equals $\sigma(A)$.
\item Let $R$ be a domain, $G$ a compact group, $H$ a subgroup and $q>0$ with $\Rpk(G,R,H,q)$. There is
a family $\sigma$ of real functions on the matrices over $\Lam R$ with $\Net(A,\sigma(A))$ for every $A$,
such that: for $A\in\Mat{\Lam R}ab$ and $B\in\Mat{\Lam R}bc$ with $AB=0$, $\beta_U(A,B)\to
b-\sigma(A)-\sigma(B)$ along the net and $q(b-\sigma(A)-\sigma(B))\in\N$; for every ring $T$ in the
fourth universe, $d>0$, homomorphism $\phi\colon T\to\Mat{\Lam R}dd$ and $P\in\Mat Tab$,
$\rho_U(\blk_\phi P)/d\to\sigma(\blk_\phi P)/d$ along the net and $q\sigma(\blk_\phi P)\in\N$; and if
$q=1$, then $\sigma(A)=1$ for every nonzero $A\in\Mat{\Lam R}ac$ with $a=1$ or $c=1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Clause (1) of $\Rpk(G,R,H,q)$ bounds $\rho_U(A)$ for $U\subseteq H$ by $\sigma(A)$. The clopen $H$
contains an open normal $W$, so a bound $y$ for these values bounds $\rho_U(A)$ for $U\subseteq W$, and
$\sigma(A)\le y$. Limits are unique. (2) Let $\sigma$ be the rank of clause (1) of $\Rpk(G,R,H,q)$. Comparing its limits with
those of clauses (2) and (3) gives $q(b-\sigma(A)-\sigma(B))\in\N$ and $q\sigma(\blk_\phi P)\in\N$. If
$q=1$ and $A\ne0$ has one row or column, $1\le\sigma(A)\le\irk A\le1$.
\end{proof}

\begin{corollary}\label{cor:denominators}
\begin{enumerate}[label=(\arabic*)]
\item Let $R$ be a domain, $G$ a compact group, $F$ a finite group in the fourth universe and
$f\colon F\to G$ an injective homomorphism. Then $\rho_U(Z_f)=1/\card F$ for every $U$ such that the
composite $F\to Q_U$ is injective; for every separating chain $(U_n)$ of $G$ one has
$\rho_{U_n}(Z_f)=1/\card F$ for all large $n$; and $\Chn(Z_f,1/\card F)$ holds. If moreover $p$ is a
prime, $R$ is a Noetherian local domain whose residue field has characteristic $p$, $G$ is Hausdorff and
$G$ has a compact open subgroup that is pro-$p$ and has a convergent free basis indexed by some set, then
$\rho_U(Z_f)=1/\card F$ eventually.
\item Let $p$, $R$, $G$ and $H$ be as in \cref{thm:A}\textup{(2)}, and let $f\colon F\to G$ be an
injective homomorphism from a finite group $F$ in the fourth universe. Then $\card F$ divides $\idx GH$.
\item Let $p\in\N$, $R$ a domain, $G$ a compact Hausdorff group, $H$ a compact open subgroup that is
pro-$p$, and $f\colon F\to G$ an injective homomorphism from a finite group $F$ in the fourth universe.
Then $\rho_U(Z_f)=1/\card F$ eventually, $\Net(Z_f,1/\card F)$ holds, and $\card F$ divides every
$n\in\N$ such that $nt\in\N$ whenever $A\in\Mat{\Lam R}ac$ for some $a,c$ and $\Net(A,t)$.
\item Let $R$ be a domain, $G$ a compact group, $H_1,H_2$ subgroups and $q_1,q_2>0$ with
$\Rpk(G,R,H_1,q_1)$ and $\Rpk(G,R,H_2,q_2)$. There is a family $\sigma$ of real functions on the matrices
over $\Lam R$ with $\Net(A,\sigma(A))$ and $\gcd(q_1,q_2)\sigma(A)\in\N$ for every $A$. If $p$ is a
prime, $R$ is a Noetherian local domain whose residue field has characteristic $p$, $G$ is compact and
Hausdorff, and $H_1,H_2$ are compact open subgroups that are pro-$p$ and have convergent free
bases indexed by sets $X_1,X_2$, then for all $a,c$ every $A\in\Mat{\Lam R}ac$ has $d\in\N$ with
$\Net(A,d/\gcd(\idx G{H_1},\idx G{H_2}))$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Let $L\le Q_U$ be the image of $F$. By injectivity the entry of $\reg((Z_f)_U)$ at $(x,y)$ is $1$ if
$xy^{-1}\in L$, that is, if $x^{-1}L=y^{-1}L$, and $0$ otherwise. This matrix is the incidence matrix of
$x\mapsto x^{-1}L$ times its transpose, and one preimage of each coset gives an identity submatrix, so its
rank is $\idx{Q_U}L=q_U/\card F$. Along a chain each of the finitely many $f(x)\ne1$ eventually leaves
$U_n$ for good. In the net, for a compact open pro-$p$ subgroup $H$, every $U\subseteq H$ excludes
$f(x)\notin H$, and $f(x)\in H\setminus\{1\}$ avoids some open normal $W$ of $H$, hence some $H\cap U$.

(2) Let $q>0$, let $\Rpk(G,R,H,q)$ hold, and let $\rho_U(Z_f)=1/\card F$ eventually along a nontrivial
filter finer than the net. Then the value $\sigma(Z_f)=d/q$ of clause (1) of $\Rpk$ is also the limit
along this filter, so $q=d\card F$. \Cref{thm:A} gives $\Rpk(G,R,H,\idx GH)$, and the exclusion in the
proof of (1), which uses only that $H$ is pro-$p$, gives $\rho_U(Z_f)=1/\card F$ eventually; take the net
as filter.

(3) The exclusion in the proof of (1) gives $\rho_U(Z_f)=1/\card F$ eventually, hence
$\Net(Z_f,1/\card F)$, and the hypothesis on $n$ for $A=Z_f$ gives $n/\card F\in\N$.

(4) With the limits $d_1/q_1=d_2/q_2$ of clause (1) of the two packages and
$\gcd(q_1,q_2)=uq_1+vq_2$, $u,v\in\Z$, the number $\gcd(q_1,q_2)\,d_1/q_1=ud_1+vd_2\ge0$ is an integer.
The second assertion follows in the same way from the limits $d_1/e_1=d_2/e_2$ of
\cref{prop:index-transfer}(3), $e_i=\idx G{H_i}$.
\end{proof}

\begin{corollary}\label{cor:torsion}
Let $G$ be a compact group that has a separating chain and $k$ a field with $\Hyp(G,k)$. Then every
finite group $F$ in the fourth universe with an injective homomorphism $F\to G$ has $\card F=1$, and $G$
is torsion-free.
\end{corollary}

\begin{proof}
\Cref{thm:D}(2) for the identity of $k$ gives $\Rpk(G,k,G,1)$, and the tails of the chain form a
nontrivial filter finer than the net along which $\rho_U(Z_f)=1/\card F$ eventually, by
\cref{cor:denominators}(1) and \cref{lem:facts}(a). The argument at the beginning of the proof of
\cref{cor:denominators}(2) with $q=1$ gives $\card F=1$. For $g^n=1$, $n>0$, take the cyclic subgroup
generated by $g$.
\end{proof}

For a compact group $G$, an injective homomorphism $f\colon R\to O$ of domains and $sA=iD$ with
$s\ne0$, \cref{lem:facts}(b),(c) give $\rho_U(i\,f_*D)=\rho_U(A)$; so if $r$ and $r'$ assign to every
matrix $B$ over $\Lam R$, respectively over $\Lam O$, a number with $\Net(B,r(B))$, respectively
$\Net(B,r'(B))$, then $r(A)=r'(i\,f_*D)$. For inner ranks over fields this is part of \cref{thm:B}.

\begin{corollary}\label{cor:sylvester-bound}
\begin{enumerate}[label=(\arabic*)]
\item Let $S$ be a ring and $\sigma$ a Sylvester matrix rank on $S$. Then $\sigma(A)\le\irk_SA$ for all
$a,b$ and every $A\in\Mat Sab$.
\item Let $p$, $G$ and $k$ be as in \cref{thm:B} and $\sigma$ a Sylvester matrix rank on $\cg kG$. Then for
all $a,c$ and every $M\in\Mat{\cg kG}ac$, $\sigma(M)\le\irk_{\cg kG}M$ and $\rho_U(iM)\to\irk_{\cg kG}M$
along the net.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) With $A=PQ$ through $n=\irk_SA$ columns, $\sigma(A)\le\sigma(P)=\sigma(PI_n)\le\sigma(I_n)=n$.
(2) Combine (1) with \cref{thm:B}.
\end{proof}

\begin{corollary}\label{cor:direct-domains}
Let $p$ be a prime, $R$ a domain of characteristic $p$, $K=\Frac R$ and $\iota\colon R\to K$ the inclusion.
\begin{enumerate}[label=(\arabic*)]
\item Let $G$ be a pro-$p$ group with a continuous surjective homomorphism $G\to\Zp$ whose kernel has a
convergent free basis indexed by some set. Then $\Rpk(G,R,G,1)$ holds, and $\Net(iM,\irk_{\cg KG}\iota_*M)$
for all $a,c$ and every $M\in\Mat{\cg RG}ac$.
\item Let $G$ be a compact Hausdorff group and $H$ a compact open subgroup that is pro-$p$ and has a
continuous surjective homomorphism $H\to\Zp$ whose kernel has a convergent free basis indexed by some
set. Then $\Rpk(G,R,H,\idx GH)$ holds.
\end{enumerate}
\end{corollary}

\begin{proof}
By \cref{thm:B} over $K$ and \cref{lem:facts}(b), integral limits hold for $(G,K)$, with value $\irk N$ on
$iN$; they descend to $(G,R)$ by \cref{lem:facts}(b),(c), which also gives
$\rho_U(iM)=\rho_U(i\,\iota_*M)$. \Cref{prop:net-limits}(b) gives (1). For (2) the same argument on $H$
gives integral limits for $(H,R)$; apply \cref{prop:net-limits}(c).
\end{proof}

\section{Open question}\label{sec:open}

Let $p$, $R$, $G$ and $H$ be as in \cref{thm:A}\textup{(2)}. By \cref{cor:denominators}\textup{(2)}, the
order of every finite subgroup of $G$ divides $\idx GH$; let $l$ be the least common multiple of these
orders.
Does the limit $\sigma$ of the normalized ranks in \cref{thm:A}\textup{(2)} take all its values in
$l^{-1}\N$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered statement, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that contain
them. Each path names the batch of \cite{clarelab2026math} or the Lake project of \cite{li2026math} in
which the declaration is proved: a statement whose proof uses only batch \texttt{B0183} is proved there
or in \texttt{papers/P0065/lean}, a statement whose proof uses batch \texttt{B0188} is proved there or in
\texttt{papers/P0065/lean-elementary}, and the row of a statement that combines declarations of both names
both projects.

The statements quantify over four independent universes: coefficient rings and the fields of
hypotheses lie in the first, groups in the second, index sets of free bases in the third, and auxiliary
rings, fields and finite groups where the statement says, for instance block rings
(\cref{def:rank-package}) and target fields (\cref{thm:B}), in the fourth. The countable index sets of
the free kernels in $\Ext$ (\cref{def:groups}) lie in the smallest universe, while the countable index
set of the first alternative of $\Famc$ lies in the third.

A path such as \texttt{B0183/Statements/Main.lean} denotes the file
\path{batches/B0183/B0183/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0183}, and the names in it are relative to the namespace \texttt{B0183}. A path such as
\texttt{B0188/Statements/Main.lean} denotes the file \path{batches/B0188/B0188/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag
\texttt{B0188}, and the names in it are relative to the namespace \texttt{B0188}. A path such as
\texttt{B0176/Statements/Main.lean} denotes the file \path{batches/B0183/B0176/Statements/Main.lean}
of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, and the names in it are relative to
the namespace \texttt{B0176}. Batch \texttt{B0183} contains in its directory
\texttt{batches/B0183/B0176} unchanged copies of the $44$ files of batch \texttt{B0176} that it
imports, and batch \texttt{B0188} contains in its directories \texttt{batches/B0188/B0176} and
\texttt{batches/B0188/B0183} unchanged copies of the same $44$ files and of the $89$ files of batch
\texttt{B0183} other than \path{Verify.lean} that it imports; declarations of these files are cited
at their places in batch \texttt{B0183}. A path such as \texttt{P0065/Theorems.lean} denotes the file
\path{papers/P0065/lean/P0065/Theorems.lean} of \cite{li2026math}, and the names in it are relative to
the namespace \texttt{P0065}. A path such as \texttt{P0065Elementary/Theorems.lean} denotes the file
\path{papers/P0065/lean-elementary/P0065Elementary/Theorems.lean} of \cite{li2026math}, and the names
in it are relative to the namespace \texttt{P0065Elementary}. The project \texttt{papers/P0065/lean}
requires Mathlib and batch \texttt{B0183}, and the project \texttt{papers/P0065/lean-elementary}
requires Mathlib and batch \texttt{B0188}; both batches specify Lean~4.36.0 and the Mathlib commit
\texttt{fc4f59e5}.

\input{leanmap}

\end{document}